\documentclass[11pt,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[paperwidth=7in,paperheight=10in,inner=.8in,outer=.8in,top=.8in,bottom=.85in]{geometry}
\usepackage{microtype}
\usepackage{booktabs,array,longtable}
\usepackage[colorlinks=true,linkcolor=black,citecolor=blue,urlcolor=blue,bookmarksnumbered]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\newtheorem{convention}[theorem]{Convention}
\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}

\newcommand{\kk}{\Bbbk}

\newcommand{\eps}{\varepsilon}

\newcommand{\im}{\operatorname{im}}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\spn}{\operatorname{span}}

\newcommand{\rk}{\operatorname{rk}}
\newcommand{\GL}{\mathrm{GL}}

\newcommand{\bR}{\underline{\mathrm{R}}}
\newcommand{\PP}{\mathbb P}
\newcommand{\AAA}{\mathbb A}
\newcommand{\FF}{\mathbb F}
\newcommand{\Seg}{\mathrm{Seg}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Hilb}{\operatorname{Hilb}}
\newcommand{\Quot}{\operatorname{Quot}}

\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\soc}{\operatorname{soc}}
\newcommand{\cMBR}{\mathrm{cMBR}}
\newcommand{\HN}{\mathrm{HN}}
\newcommand{\HtwoN}{\mathrm{H2N}}
\newcommand{\APS}{\mathrm{APS}}
\newcommand{\NP}{\mathrm{NP}}
\newcommand{\coNP}{\mathrm{coNP}}
\newcommand{\MA}{\mathrm{MA}}
\newcommand{\Ppoly}{\mathrm{P/poly}}
\newcommand{\cC}{\mathcal C}
\newcommand{\cO}{\mathcal O}
\newcommand{\cP}{\mathcal P}
\newcommand{\cY}{\mathcal Y}

\newcommand{\cK}{\mathcal K}

\title{Minimal border rank of concise tensors is NP-hard\\ in every characteristic:\\ commuting matrices, Hilbert schemes of points, and equations}
\author{David Ganz}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
A concise tensor in $\kk^n\otimes\kk^n\otimes\kk^n$ has border rank at least $n$, and the tensors attaining this bound form a central object of algebraic complexity theory and of the geometry of secant varieties. We prove that deciding whether a concise tensor has minimal border rank is NP-hard over every algebraically closed field. The hardness already holds for $1_A$-generic tensors with an identity slice whose other slices are lifted square-zero block matrices; these tensors satisfy the $A$-Strassen and $A$-End-closed equations, and over the complex numbers all $111$-equations. Equivalently, deciding whether a tuple of commuting square-zero matrices lies in the principal component of the commuting variety is NP-hard. This answers the first remaining question of our earlier paper on the NP-hardness of complex border rank.

The proof rests on an exact criterion valid over every algebraically closed field: the square-zero lift of a space of rectangular matrices has minimal border rank if and only if the space is a Zariski limit of spaces spanned by circuits of rank-one matrices. An exact circuit gives an explicit approximation of degree two over any field containing its entries. A tangent-space obstruction, the collision lemma, certifies no-instances in every characteristic. A not-all-equal $3$-satisfiability gadget, all of whose solutions have coordinates $\pm1$, then gives the reduction without Veronese embeddings, Hilbert-function tests or randomness. Over every finite field other than $\FF_2$ the problem with approximation degree at most a fixed $h\ge2$ is NP-complete. Over the rationals the degree-bounded problem is NP-hard and lies in the class of Hilbert's Nullstellensatz, and so in AM under the generalised Riemann hypothesis. We also give a deterministic reduction from projective feasibility of homogeneous forms, and we explain why no reduction from the affine Nullstellensatz can depend continuously on the input coefficients.

The consequences reach beyond tensors. Membership in the principal component is NP-hard for Quot schemes of points, and membership in the smoothable component is NP-hard for the nested Hilbert scheme $\Hilb^{(n,2n)}$. In contrast, every square-zero pair of commuting matrices, and every square-zero triple in a wide range of formats, lies in the principal component, while generic square-zero quadruples of large balanced format do not. For the Hilbert scheme itself, principality of the module implies smoothability of its idealization, and we show that the converse fails: idealizations of non-principal modules can be smoothable, already in length $14$, and also when the slice space has the rank-one geometry used to certify no-instances. Minimal border rank of binding tensors is equivalent to smoothability of finite algebras, and the rank-one obstruction used for the no-instances is void there. Finally, unless $\coNP\subseteq\MA$, the minimal border rank locus cannot be cut out on concise $1_A$-generic tensors of this class, which over the complex numbers are $111$-abundant, by equations of polynomial circuit size. Unconditionally, for infinitely many $n$ there is an explicit such tensor outside the locus that no equation of the locus of degree below $2^{\Omega(\sqrt n)}$ separates, and no occurrence obstruction of such degree separates the corresponding orbit closures.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Minimal border rank}

Let $\kk$ be a field and $T\in\kk^n\otimes\kk^n\otimes\kk^n$ a tensor. The tensor is \emph{concise} if none of its three flattenings $\kk^{n*}\to\kk^n\otimes\kk^n$ has a kernel, that is, if $T$ does not live in a smaller cube. A concise tensor of this format has border rank at least $n$, because every flattening has rank $n$ and flattening rank is lower semicontinuous. The concise tensors with border rank exactly $n$ are said to have \emph{minimal border rank}. Over an algebraically closed field they form the concise part of the variety
\[
V_n=\overline{\GL_n^{\times3}\cdot\langle n\rangle},\qquad \langle n\rangle=\textstyle\sum_{i=1}^ne_i\otimes e_i\otimes e_i,
\]
the orbit closure of the unit tensor, which is also the $n$-th secant variety of the Segre variety. These tensors are a central object in several areas. They contain the structure tensors of smoothable algebras \cite{BL16} and the tensors of minimal border rank in Strassen's approach to the exponent of matrix multiplication \cite{BCS97}. Through their $1_A$-generic part, they correspond to the principal component of the variety of commuting matrices and of the Quot scheme of points \cite{JLP23,JS21}. Jelisiejew, Landsberg and Pal \cite{JLP23} developed a systematic theory of concise tensors of minimal border rank. They introduced the $111$-equations, classified the minimal border rank tensors in small dimensions, and showed that the known equations stop characterising minimal border rank in dimension seven.

The present paper is about the complexity of deciding minimal border rank, and about what that complexity says in each of these settings.

\subsection{Complexity of border rank}

Tensor rank was shown NP-hard by H\aa stad \cite{Has90}, and it is complete for the existential theory of the underlying field by Schaefer and \v{S}tefankovi\v{c} \cite{SS17} and Shitov \cite{Shi16}. Border rank is harder to handle, because a yes-instance need not have a witness of polynomial size. The question of its complexity was posed explicitly by Bl\"aser, Ikenmeyer, Lysikov, Pandey and Schreyer \cite{BIL+19}. Upper bounds have been obtained recently through approximate polynomial satisfiability. Border rank reduces to $\APS$, and $\APS$ lies in the counting hierarchy by \cite{BSTW26,AHPS26,AGOS26}, building on the theorem of Andrews, Garg and Schost that Hilbert's Nullstellensatz lies in the counting hierarchy \cite{AGS26}. On the lower side, our earlier paper \cite{Gan26a} proved that complex border rank is NP-hard. A sequel \cite{Gan26b} proved hardness of approximation within a constant factor. The reductions of \cite{Gan26a} produce tensors in rectangular formats, or padded tensors in cubic format, which are not concise. The first remaining question of \cite[Section ``Remaining questions'']{Gan26a} asked for the complexity of membership in $V_n$ on the concise part of the cube. Concise tensors are exactly where the structure theory of \cite{JLP23} lives, and where the $1_A$-generic tensors correspond to commuting matrices.

\subsection{Main results}

Throughout, the hard instances have a specific form. Let $M_0=\kk^a$ and $M_1=\kk^b$ with $a+b=n$, and let $\tau=(\tau_1,\dots,\tau_r)$ be linearly independent matrices in $\Hom(M_0,M_1)$ with $r=n-1$. Let $\iota(\tau_k)$ be the $n\times n$ matrix with $\tau_k$ in its lower-left block and zeros elsewhere, so that $\iota(\tau_k)\iota(\tau_l)=0$ for all $k,l$. The tensor
\[
T_\tau=e_0\otimes\mathrm{Id}_n+\sum_{k=1}^re_k\otimes\iota(\tau_k)\in\kk^n\otimes\kk^n\otimes\kk^n
\]
is $1_A$-generic, satisfies the $A$-Strassen and $A$-End-closed equations, and is concise because the $\tau_k$ are linearly independent (Section~\ref{sec:prelim}). It has minimal border rank if and only if the commuting tuple $(\iota(\tau_k))_k$ lies in the principal component, that is, in the closure of the simultaneously diagonalisable tuples. We write $\cMBR_\kk$ for the problem of deciding whether $T_\tau$ has $\kk$-border rank $n$, with border rank over an arbitrary field taken in the algebraic sense of $\eps$-approximations \cite[Ch.~15 and~20]{BCS97}. We write $\cMBR_{\kk,h}$ when the approximation degree is bounded by $h$.

\begin{mainthm}[exact criterion; Theorem~\ref{thm:criterion}, Proposition~\ref{prop:degree2}, Lemma~\ref{lem:collision}]\label{mainthm:criterion}
Let $\kk$ be algebraically closed of any characteristic and let $U_0=\spn(\tau_k)$. Then $T_\tau$ has minimal border rank if and only if $U_0$ lies in the Zariski closure of the set of $r$-dimensional spaces spanned by $r+1$ rank-one matrices any $r$ of which are independent (circuits). If $U_0$ is itself spanned by such a circuit, then $T_\tau$ has an explicit border rank approximation of approximation degree at most two, defined over any field containing the entries of the circuit (over the prime field if the circuit has integer entries). If the rank-one locus of $\PP(U_0)$ consists of at most $r$ reduced points and $r\ge2$, then $T_\tau$ does not have minimal border rank.
\end{mainthm}

The third statement is the \emph{collision lemma}. Its mechanism, that two members of a circuit which collide in the limit produce a tangent vector, already underlies the rank-one point analysis of \cite{Gan26a}. Here it is used at the threshold $r+1$. A version of the criterion in every format, with zero-sum families of rank-one matrices in place of circuits, is Theorem~\ref{thm:zerosum}.

\begin{mainthm}[hardness; Theorems~\ref{thm:main-hard}, \ref{thm:finite-field}, \ref{thm:degree-bounded}, \ref{thm:proj-feas}]\label{mainthm:hard}
\leavevmode
\begin{enumerate}
\item For every algebraically closed field $\kk$, deciding whether a concise $1_A$-generic tensor of the form $T_\tau$, with integer entries, has minimal border rank is NP-hard under deterministic polynomial-time many-one reductions. Equivalently, deciding principal-component membership of tuples of commuting matrices with all pairwise products zero is NP-hard. On the negative instances even the border cactus rank exceeds $n$.
\item For every prime power $q\ne2$ and every fixed $h\ge2$, $\cMBR_{\FF_q,h}$ is NP-complete, and $\cMBR_{\FF_q}$ is NP-hard.
\item For every fixed $h\ge2$, $\cMBR_{\CC,h}$ on rational input is NP-hard and reduces to Hilbert's Nullstellensatz. Hence it lies in $\mathrm{AM}$ under the generalised Riemann hypothesis \cite{Koi96} and in the counting hierarchy unconditionally \cite{AGS26}.
\item Projective feasibility of homogeneous integer forms, given densely, reduces deterministically to $\cMBR_\kk$ for every algebraically closed $\kk$.
\end{enumerate}
\end{mainthm}

The reduction in parts 1 to 3 starts from not-all-equal $3$-satisfiability, written as the quadrics $z_v^2=z_0^2$ and $(\pm z_{v_1}\pm z_{v_2}\pm z_{v_3})^2=z_0^2$. In characteristic $\ne2$, every projective zero of this system, scaled so that $z_0=1$, has all coordinates equal to $\pm1$. This lets the yes-instances be exact circuits, so the proof needs no Veronese embedding, no Hilbert-function test and no randomness. In characteristic $2$ a colouring gadget built from cube roots of unity takes its place. The bridge from quadrics to circuits is a lift lemma (Lemma~\ref{lem:lift}). It replaces a space of matrices by a space spanned by explicit integer rank-one matrices, whose rank-one points are those of the original space together with the new generators, the latter all reduced and isolated.

Section~\ref{sec:class} discusses the exact class. $\cMBR_\CC$ lies between projective feasibility and $\APS$. A reduction from the affine Nullstellensatz cannot map an input format into a single output format continuously in the input coefficients (Proposition~\ref{prop:continuity}), because the yes-set of minimal border rank is closed in each format. A homogeneous gadget with integer coefficients that forces one coordinate to exceed the others by more than the sum of its absolute coefficients always acquires a zero at a coordinate point. On a natural promise class at the flattening threshold, border rank is equivalent in both directions to projective feasibility of quadrics.

\begin{mainthm}[commuting matrices and Quot schemes; Section~\ref{sec:commuting}]\label{mainthm:commuting}
Principal-component membership is NP-hard for commuting tuples of square-zero matrices (Theorem~\ref{mainthm:hard}) and for points of the Quot scheme of points of affine space (Theorem~\ref{thm:quot}). For a bounded number of matrices the picture changes. Every square-zero pair is principal, in every characteristic, and so is every square-zero triple in a wide range of formats (Theorem~\ref{thm:pairs-triples}). A generic square-zero quadruple of format $(a,a)$ with $a\ge6$, or of format $(5,6)$, is not principal (Proposition~\ref{prop:quadruples}). Principal-component membership depends only on the unital algebra generated by the tuple, and it does not pass to direct summands, even when the complementary summand is a trivial module: a non-principal square-zero module can become principal after adding one zero summand.
\end{mainthm}

\begin{mainthm}[Hilbert schemes of points; Section~\ref{sec:hilbert}]\label{mainthm:hilbert}
Let $A(\tau)=(\kk\oplus U)\ltimes M$ be the idealization of the square-zero module $M=M_0\oplus M_1$, a local algebra of length $2n$ with cube-zero maximal ideal.
\begin{enumerate}
\item The pair $(A(\tau),M)$ is a limit of pairs consisting of $\kk^{2n}$ and an $n$-dimensional ideal if and only if $M$ is principal. Hence membership in the smoothable component of the nested Hilbert scheme $\Hilb^{(n,2n)}$ is NP-hard (Theorem~\ref{thm:nested}). If $M$ is principal, $A(\tau)$ is smoothable.
\item The converse fails. A second smoothing mechanism, which exchanges the roles of $U$ and $M_0$ (Theorem~\ref{thm:S}), makes $A(\tau)$ smoothable for an explicit non-principal module with $n=7$, of length $14$ (Theorem~\ref{thm:counterexample14}). It does the same for an infinite family, one for each $n=2m+2\ge8$, whose slice spaces have exactly six rank-one points, all reduced, hence at most $r$ of them (exactly $r-1$ for $n=8$): the configuration that the collision lemma uses to certify non-principality (Theorem~\ref{thm:counterexample-collision}).
\item Minimal border rank of concise binding tensors is many-one equivalent to smoothability of finite algebras (Theorem~\ref{thm:binding-equiv}). On binding tensors that satisfy the $A$-Strassen equations, the rank-one locus of the slice space is positive-dimensional or contains the spectrum of the algebra, so the rank-one obstruction behind the collision lemma cannot certify no-instances there (Corollary~\ref{C:cor:slice-void}).
\end{enumerate}
\end{mainthm}

Theorem~\ref{mainthm:hilbert} leaves open whether smoothability of finite algebras is NP-hard. It shows that the soundness of the reduction $\tau\mapsto A(\tau)$ cannot be deduced from non-principality of $M(\tau)$, nor from the rank-one geometry that certifies the hard no-instances; whether $A(\tau)$ is smoothable on the actual no-instances of the reduction, which are padded, remains open (Section~\ref{sec:open}).

\begin{mainthm}[equations of the minimal border rank locus; Section~\ref{sec:equations}]\label{mainthm:equations}
\leavevmode
\begin{enumerate}
\item If $\coNP\not\subseteq\MA$, then for every polynomial $s$ there are, over every algebraically closed field, infinitely many concise $1_A$-generic tensors $T_\tau\notin V_n$ satisfying the $A$-Strassen and $A$-End-closed equations, and over $\CC$ the $111$-equations, such that every equation of $V_n$ separating $T_\tau$ has circuit size greater than $s(n)$ (Theorem~\ref{thm:barrier-concise}). The same holds for the principal component of commuting tuples.
\item If polynomially many equations, or rank conditions on matrices with affine-linear entries, of polynomial size cut out $V_n$ on these tensors, then $\NP\subseteq\Ppoly$ (Theorem~\ref{thm:no-small-equations}). In particular, over $\CC$, the $111$-equations cannot be completed to a characterisation of minimal border rank on concise $1_A$-generic $111$-abundant tensors by such a family unless the polynomial hierarchy collapses (Corollary~\ref{D:cor:111}). If the family is constructible in polynomial time, the conclusion becomes $\NP\subseteq\mathrm{coRP}$ in characteristic zero and $\mathrm P=\NP$ in positive characteristic.
\item Unconditionally, over $\CC$ and for $n=9025(k+1)(k+2)+2$ with $k\ge4$, there is an explicit binary concise $1_A$-generic tensor $P\notin V_n$ satisfying the $A$-Strassen, $A$-End-closed and $111$-equations. Every equation of $V_n$ that does not vanish at $P$ has degree at least $2^k\ge2^{\sqrt{n-2}/95-2}$ (Theorem~\ref{thm:unconditional-degree}). Consequently no multiplicity or occurrence obstruction of degree below $2^k$ separates the orbit closure of $P$ from $V_n$ (Theorem~\ref{D:thm:gct}).
\end{enumerate}
\end{mainthm}

We also record what does not follow. For fixed explicit sequences such as matrix multiplication tensors or determinant and permanent, the border rank question is a tally language. By Mahaney's theorem it cannot be NP-hard unless $\mathrm P=\NP$, so hardness on a family of instances says nothing about any single explicit sequence. Nor do the results bear on $\omega$, since the hard tensors are module tensors over the smoothable algebra $\kk\oplus N$ with $N^2=0$.

\subsection{Relation to earlier work}

The criterion of Theorem~\ref{mainthm:criterion} builds on two lines of work. One is the slice method of \cite{Gan26a}, which reads border rank from the rank-one geometry of a space of slices. The other is the dictionary of \cite{JLP23} between $1_A$-generic concise tensors and commuting matrices. Bl\"aser and Lysikov \cite{BL16} identified binding tensors of minimal border rank with smoothable algebras. Jelisiejew and \v{S}ivic \cite{JS21} related principal components of commuting matrices, Quot schemes of points and Hilbert schemes of points. Our results on square-zero pairs and triples are consistent with the irreducibility of the variety of commuting pairs (Motzkin and Taussky \cite{MT55}, Gerstenhaber \cite{Ger61}), which in characteristic zero already implies our statement on pairs, and with the known results on commuting triples and quadruples as recalled in \cite[Introduction]{JS21}. Algebra invariance extends \cite[Corollary~4.22]{JS21}, which treats tuples of the same length. Theorem~\ref{mainthm:equations} follows the strategy of Bl\"aser, Ikenmeyer, Lysikov, Pandey and Schreyer \cite[\S8]{BIL+19}, who deduced from NP-hardness that orbit closures with hard membership have no small equations. We apply it to a family of concise tensors on which the classical equations all hold. The barriers of Efremenko, Garg, Oliveira and Wigderson \cite{EGOW17} for rank methods concern lower bounds on border rank far from the minimum. They do not apply at minimal border rank, and the obstruction we find there is complexity-theoretic.

Everything else in this paper is new: the criterion in positive characteristic and over finite fields, the hardness results of Theorem~\ref{mainthm:hard}, all of Theorems~\ref{mainthm:commuting} to~\ref{mainthm:equations} except for the points credited in this subsection (pairs in characteristic zero, algebra invariance for tuples of equal length), and the counterexamples to the converse of the easy direction for smoothability. The equivalence in Theorem~\ref{mainthm:hilbert}(3) is the algorithmic form of the identification of Bl\"aser and Lysikov \cite[Corollaries~3.3 and~3.6]{BL16}, with the reconstruction of the algebra from a binding tensor as in \cite[Proposition~2.3]{JLP23}.

\subsection{Organisation}

Section~\ref{sec:prelim} collects definitions: border rank over arbitrary fields, conciseness and genericity, the principal component, square-zero data, and the complexity conventions. Section~\ref{sec:criterion} proves the exact criterion and its version in every format. Section~\ref{sec:collision} proves the collision lemma. Section~\ref{sec:lift} proves the lift lemma, and Section~\ref{sec:hardness} the hardness theorems. Section~\ref{sec:class} discusses upper bounds and the obstruction to a reduction from the affine Nullstellensatz. Sections~\ref{sec:commuting} and~\ref{sec:hilbert} treat commuting matrices, Quot schemes and Hilbert schemes of points. Section~\ref{sec:equations} treats equations and obstructions, and Section~\ref{sec:open} lists open problems.

All proofs are written out in full. Results of other authors are used with exact references, and where we rely only on the statement of a cited result we say so.
% Section 2 (writer A): preliminaries
\section{Preliminaries}\label{sec:prelim}

\providecommand{\Kb}{\overline{K}}
\providecommand{\cQ}{\mathcal Q}
\providecommand{\Diag}{\mathrm{Diag}}

This section fixes conventions and collects the standard facts that the later sections use. Two of them, the description of border rank by formal curves over an algebraically closed field (Proposition~\ref{A:prop:alg-geo}) and the equivalence between minimal border rank and the principal component for $1_A$-generic tensors (Proposition~\ref{A:prop:mbr-principal}), are classical over $\CC$. We give short proofs that work in every characteristic, because the later sections need them over $\overline{\FF}_p$ and over finite fields.

\subsection{Fields, tensors and slices}\label{A:ssec:tensors}

Throughout, $K$ is a field and $\Kb$ an algebraic closure. Put $\cO=K[[\eps]]$ and $F=K((\eps))$, with the $\eps$-adic valuation $v$. For a vector or matrix $X$ with entries in $\cO$ we write $X(0)$ or $\overline X$ for its reduction modulo $\eps$.

Let $M=K^n$ with standard basis $m_1,\dots,m_n$ and dual basis $m_1^*,\dots,m_n^*$ of $M^*$, and let $e_0,\dots,e_{n-1}$ (or $e_1,\dots,e_n$, according to context) be a basis of a further copy $A=K^n$. We regard tensors in $K^n\otimes K^n\otimes K^n$ as elements of
\[
A\otimes M\otimes M^*=A\otimes\End(M),
\]
the first factor indexing slices. Thus $T=\sum_j e_j\otimes T_j$ with $T_j\in\End(M)$, and $b\otimes c\in M\otimes M^*$ is the operator $m\mapsto c(m)\,b$, written $bc^{\mathsf T}$ in coordinates. A decomposition $T=\sum_{i=1}^s a_i\otimes b_i\otimes c_i$ has slices $T_j=\sum_i e_j^*(a_i)\,b_ic_i^{\mathsf T}$. The \emph{rank} $\rk_K(T)$ is the least such $s$ with $a_i,b_i,c_i$ over $K$.

The three \emph{flattenings} of $T$ are the linear maps $T_A:A^*\to M\otimes M^*$, $T_B:M^*\to A\otimes M^*$ and $T_C:M\to A\otimes M$ obtained by contraction. We write $T(A^*)=\im T_A=\spn(T_j)$ for the slice space, and $T(\alpha)=T_A(\alpha)$ for $\alpha\in A^*$. Following \cite{JLP23}:
\begin{itemize}
\item $T$ is \emph{$A$-concise} if $T_A$ is injective, and \emph{concise} if all three flattenings are injective;
\item $T$ is \emph{$1_A$-generic} if $T(A^*)$ contains an invertible operator; $1_B$- and $1_C$-genericity are defined in the same way using $T(M^*)\subseteq A\otimes M^*$ and $T(M)\subseteq A\otimes M$;
\item $T$ is \emph{$1_*$-generic} if it is at least one of $1_A$-, $1_B$-, $1_C$-generic, \emph{binding} if it is at least two of them, and \emph{$1$-generic} if it is all three.
\end{itemize}
(We follow the terminology of \cite[\S1.1]{JLP23}; note that there ``$1$-generic'' means $1_A$-, $1_B$- and $1_C$-generic. Our tensors $T_\tau$ are $1_A$-generic but, in all cases of interest, neither $1_B$- nor $1_C$-generic; see Lemma~\ref{A:lem:Ttau}.)
If $T$ is $1_A$-generic then it is $B$- and $C$-concise: if $T(\alpha)$ is invertible and $c\in M$ is killed by $T_C$, then $T(\alpha)c=0$, so $c=0$; the same holds on the other side. Rank, the flattenings, conciseness and $1_*$-genericity are unchanged by the action of $\GL(A)\times\GL(M)\times\GL(M^*)$, and conciseness and the ranks of the flattenings do not change under field extension.

\subsection{Border rank}\label{A:ssec:border}

\begin{definition}[algebraic border rank]\label{A:def:alg-border}
Let $T\in K^n\otimes K^n\otimes K^n$ and $s,h\ge 0$. We say that $T$ has \emph{$K$-border rank at most $s$ with approximation degree at most $h$} if there are $a_i(\eps),b_i(\eps),c_i(\eps)\in K[\eps]^n$, $1\le i\le s$, with
\begin{equation}\label{A:eq:approx}
\sum_{i=1}^s a_i(\eps)\otimes b_i(\eps)\otimes c_i(\eps)=\eps^hT+\eps^{h+1}T'(\eps)
\end{equation}
for some $T'(\eps)$ with entries in $K[\eps]$. The \emph{$K$-border rank} $\bR_K(T)$ is the least $s$ for which some $h$ exists, and for $s=\bR_K(T)$ the least such $h$ is the \emph{approximation degree} of $T$.
\end{definition}

This is the definition of Bürgisser, Clausen and Shokrollahi \cite[Ch.~15 and~20]{BCS97}, specialised to three factors. Clearly $\bR_K(T)\le\rk_K(T)$ (take $h=0$) and $\bR_{L}(T)\le\bR_K(T)$ for every extension $L\supseteq K$. If the identity \eqref{A:eq:approx} holds with $a_i,b_i,c_i$ having entries in $\cO$, truncating every power series at degree $h$ produces polynomials for which \eqref{A:eq:approx} still holds, because the coefficients of $\eps^{0},\dots,\eps^h$ on the left only involve coefficients of degree at most $h$. We use this remark without comment.

\begin{lemma}[flattening bound]\label{A:lem:flattening}
If $\bR_K(T)\le s$, then each flattening of $T$ has rank at most $s$. In particular a concise $T\in K^n\otimes K^n\otimes K^n$ has $\bR_K(T)\ge n$.
\end{lemma}

\begin{proof}
Take \eqref{A:eq:approx}. Then $T(\eps):=T+\eps T'(\eps)$ has entries in $K[\eps]$, reduces to $T$ at $\eps=0$, and equals $\eps^{-h}\sum_ia_i\otimes b_i\otimes c_i$ over $K(\eps)$, so each of its flattenings has rank at most $s$ over $K(\eps)$. A $t\times t$ minor of a flattening of $T(\eps)$ is a polynomial in $\eps$ whose value at $\eps=0$ is the corresponding minor of $T$. If $T$ had a nonzero minor of size $t>s$, the polynomial would be nonzero, a contradiction.
\end{proof}

Let now $K$ be algebraically closed. Let
\[
\sigma_s:(K^n)^{3s}\longrightarrow K^n\otimes K^n\otimes K^n,\qquad (a_i,b_i,c_i)_i\longmapsto\sum_{i=1}^s a_i\otimes b_i\otimes c_i,
\]
and let $\widehat{\sigma}_s$ be the Zariski closure of its image. The (geometric) border rank $\bR(T)$ is the least $s$ with $T\in\widehat\sigma_s$. We write
\[
V_n=\widehat{\sigma}_n=\{T\in K^n\otimes K^n\otimes K^n:\ \bR(T)\le n\}.
\]
Let $U_n=\sum_{i=1}^n m_i\otimes m_i\otimes m_i$ be the unit tensor. Every tensor of rank at most $n$ is $(g_1,g_2,g_3)\cdot U_n$ for some $g_i\in\End(K^n)$, and $\GL_n^3$ is dense in $\End(K^n)^3$, so $V_n$ is also the Zariski closure of the orbit $\GL_n^3\cdot U_n$. For $K=\CC$ the Zariski closure of the constructible set $\sigma_n((\CC^n)^{3n})$ coincides with its Euclidean closure (a classical fact, see \cite[I, \S10, Cor.~1]{Mum99}; we use only the statement), so over $\CC$ border rank can equally be defined by Euclidean limits. Nothing below uses the Euclidean topology.

The next two lemmas compare the definitions. The first is elementary and holds for every algebraically closed $K$; the second uses a classical curve-selection lemma.

\begin{lemma}[specialisation]\label{A:lem:spec}
Let $K$ be algebraically closed and let $f_1,\dots,f_p$ and $u_1,\dots,u_q$ be polynomials in $K[y_1,\dots,y_m]$. For a field $L\supseteq K$ let
\[
Y(L)=\{y\in L^m:\ f_1(y)=\dots=f_p(y)=0,\ \ u_j(y)\ne0\text{ for some }j\}.
\]
Let $\varphi:K^m\to K^N$ be a polynomial map with coefficients in $K$, and let $X\subseteq K^N$ be the Zariski closure of $\varphi(Y(K))$.
\begin{enumerate}
\item If $y\in Y(L)$, then $g(\varphi(y))=0$ for every polynomial $g$ vanishing on $X$.
\item If $y\in Y(F)$, $F=K((\eps))$, and $\varphi(y)\in\cO^N$, then $\varphi(y)(0)\in X$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Choose $j$ with $u_j(y)\ne0$. The polynomial $u_j\cdot(g\circ\varphi)$ vanishes at every point of $K^m$ where all $f_i$ vanish. By the Nullstellensatz, $(u_j\cdot g\circ\varphi)^e$ lies in the ideal $(f_1,\dots,f_p)$ of $K[y]$ for some $e\ge1$. Evaluating at $y$ gives $(u_j(y)\,g(\varphi(y)))^e=0$ in $L$.
(2) For $g$ vanishing on $X$, $g(\varphi(y))\in\cO$ is zero by (1), and its reduction modulo $\eps$ is $g(\varphi(y)(0))$ because $g$ has coefficients in $K$. Since $X$ is closed, $\varphi(y)(0)\in X$.
\end{proof}

\begin{lemma}[formal curve selection]\label{A:lem:curve}
In the situation of Lemma~\ref{A:lem:spec}, let $x\in X$. There is $y\in Y(F)$ such that $\varphi(y)\in\cO^N$ and $\varphi(y)(0)=x$.
\end{lemma}

\begin{proof}
This is classical; we recall the argument. Regard $Y$ as the quasi-affine variety with $K$-points $Y(K)$; its $L$-points are then $Y(L)$. The closure of $\varphi(Y)$ is the union of the closures of the images of the irreducible components of $Y$, so we may assume $Y$, and hence $X$, irreducible. By Chevalley's theorem $\varphi(Y)$ contains a nonempty open subset $W$ of $X$. If $\dim X=0$ then $x\in\varphi(Y)$ and a constant point works. Otherwise there is an irreducible curve $C\subseteq X$ through $x$ that meets $W$: by the classical curve lemma \cite[\S6, Lemma]{Mum70}, any two points of an irreducible variety lie on an irreducible curve in it, and we apply it to $x$ and a point of $W$. (We use only the statement of this lemma.) The generic point of $C$ lies in $W\subseteq\varphi(Y)$, so the fibre of $\varphi$ over it is a nonempty scheme of finite type over the function field $K(C)$, and therefore has a point over some finite extension $L$ of $K(C)$. Let $C'$ be the normalisation of $C$ in $L$. It is a curve, finite and surjective over $C$, so some point $x'\in C'$ lies over $x$. The local ring $\cO_{C',x'}$ is a discrete valuation ring with residue field $K$, so its completion is isomorphic to $K[[\eps]]$ by Cohen's structure theorem, and $L\subseteq\operatorname{Frac}\cO_{C',x'}\subseteq K((\eps))$. The $L$-point of the fibre gives $y\in Y(F)$. Its image $\varphi(y)$ is the composite $\Spec F\to C'\to C\subseteq X$, whose coordinates are regular functions at $x'$, hence lie in $\cO$, with value $x$ at the closed point.
\end{proof}

\begin{proposition}[algebraic and geometric border rank]\label{A:prop:alg-geo}
Let $K$ be algebraically closed and $T\in K^n\otimes K^n\otimes K^n$. For every $s$, $\bR_K(T)\le s$ if and only if $T\in\widehat{\sigma}_s$. Consequently $\bR_K(T)=\bR(T)$, and for a field $K$ that is not algebraically closed, $\bR_K(T)\ge\bR_{\Kb}(T)=\bR(T)$.
\end{proposition}

\begin{proof}
Suppose \eqref{A:eq:approx} holds. Apply Lemma~\ref{A:lem:spec}(2) with $Y=(K^n)^{3s}$, $\varphi=\sigma_s$ and the point $y=(\eps^{-h}a_i,b_i,c_i)_i\in F^{3sn}$, whose image $T+\eps T'(\eps)$ lies in $\cO^{n^3}$ and reduces to $T$. Hence $T\in\widehat\sigma_s$.

Conversely, if $T\in\widehat\sigma_s$, Lemma~\ref{A:lem:curve} gives $a_i,b_i,c_i\in F^n$ with $\sum_ia_i\otimes b_i\otimes c_i\in\cO^{n^3}$ reducing to $T$. Choose $N\ge0$ such that $\eps^Na_i,\eps^Nb_i,\eps^Nc_i$ have entries in $\cO$. Then $\sum_i\eps^Na_i\otimes\eps^Nb_i\otimes\eps^Nc_i=\eps^{3N}T+O(\eps^{3N+1})$, and truncation at degree $3N$ gives \eqref{A:eq:approx} with $h=3N$.
\end{proof}

For $K$ not algebraically closed we always use the algebraic definition; in particular $\bR_{\FF_q}(T)$ is defined by approximations with coefficients in $\FF_q[\eps]$. Over a finite field there is no useful topology to replace it.

\subsection{Strassen, End-closed and 111-equations}\label{A:ssec:equations}

Let $K=\CC$ for the moment, as in \cite{JLP23}, and let $T\in A\otimes M\otimes M^*$ be $1_A$-generic with $T(\alpha)$ invertible. Put
\[
E(T)=T(A^*)\,T(\alpha)^{-1}\subseteq\End(M),
\]
an $n$-dimensional space containing $\mathrm{Id}_M$ when $T$ is concise. Its conjugacy class depends only on $T$ up to the choice of $\alpha$. The \emph{$A$-Strassen equations} \cite[\S2.1]{JLP23}, introduced by Strassen, hold at a $1_A$-generic $T$ if and only if $E(T)$ is abelian, and the \emph{$A$-End-closed equations} hold at such a $T$ if and only if $E(T)$ is closed under composition \cite[\S2.1 and (3.13)]{JLP23}. The $B$- and $C$-versions are defined symmetrically. Both conditions are necessary for minimal border rank, because they hold on spaces of simultaneously diagonalisable operators and are closed.

The \emph{111-space} of $T$ is
\[
\bigl(T(A^*)\otimes A\bigr)\cap\bigl(T(M^*)\otimes M\bigr)\cap\bigl(T(M)\otimes M^*\bigr)\subseteq A\otimes M\otimes M^*,
\]
where $T(A^*)\otimes A$ denotes the image of $T(A^*)\otimes A\subseteq(M\otimes M^*)\otimes A$ in $A\otimes M\otimes M^*$ after reordering the factors, and similarly for $T(M^*)\otimes M$ with $T(M^*)\subseteq A\otimes M^*$ and for $T(M)\otimes M^*$ with $T(M)\subseteq A\otimes M$. It contains $T$. A concise $T\in\CC^n\otimes\CC^n\otimes\CC^n$ is \emph{111-abundant} if this space has dimension at least $n$ and \emph{111-sharp} if it has dimension exactly $n$; for concise $T$, 111-abundance is equivalent to the vanishing of the \emph{111-equations} of Buczy\'nska and Buczy\'nski, which hold on all concise tensors of minimal border rank \cite[\S1.1]{JLP23}. We use two results of Jelisiejew, Landsberg and Pal, of which we read the statements and proofs:

\begin{itemize}
\item \cite[Prop.~1.2]{JLP23}: a concise $T$ satisfying the 111-equations satisfies Strassen's equations and the End-closed equations; if $T$ is $1_A$-generic, it satisfies the 111-equations if and only if it satisfies the $A$-Strassen and $A$-End-closed equations.
\item \cite[Prop.~3.2]{JLP23}: a $1_A$-generic $T$ is 111-abundant if and only if $E(T)$ is $n$-dimensional, abelian and End-closed, and then $T$ is concise and 111-sharp.
\end{itemize}

These statements are only used to place our hard instances: all of them are in minimal format and $1_A$-generic, with $E(T)$ of dimension $n$, abelian and closed under composition (Lemma~\ref{A:lem:Ttau}), so over $\CC$ they are 111-sharp and satisfy every equation in this list.

\subsection{The principal component}\label{A:ssec:principal}

Let $K$ be algebraically closed. A tuple $(X_1,\dots,X_r)\in\End(K^n)^r$ is \emph{simultaneously diagonalisable} if there is $g\in\GL_n(K)$ with every $g^{-1}X_ig$ diagonal. The \emph{principal component} is
\[
Z_{r,n}=\overline{\{(X_1,\dots,X_r):\ \text{simultaneously diagonalisable}\}}\subseteq\End(K^n)^r,
\]
the Zariski closure. It is irreducible (the closure of the image of an irreducible variety, see below) and consists of commuting tuples. A commuting tuple is the same as a module of dimension $n$ over $S=K[y_1,\dots,y_r]$, with $y_k$ acting by $X_k$, and we call the tuple or the module \emph{principal} if the tuple lies in $Z_{r,n}$. This is the principal component in the sense of Jelisiejew and \v Sivic \cite[\S3]{JS21}.

$Z_{r,n}$ is the closure of the image of the polynomial map $(g,h,d)\mapsto(g\,\Diag(d_{1k},\dots,d_{nk})\,h)_{k\le r}$ on the closed set $\{gh=\mathrm{Id}\}\subseteq\End(K^n)^2\times K^{nr}$. Lemmas~\ref{A:lem:spec} and \ref{A:lem:curve} therefore give:

\begin{corollary}[formal description of $Z_{r,n}$]\label{A:cor:principal-curve}
Let $K$ be algebraically closed. A tuple $X\in\End(K^n)^r$ lies in $Z_{r,n}$ if and only if there are $X_k(\eps)\in\End(\cO^n)$ with $X_k(0)=X_k$ for all $k$ and $g\in\GL_n(F)$ such that all $g^{-1}X_k(\eps)g$ are diagonal.
\end{corollary}

The following equivalence is well known over $\CC$; see \cite[\S2.1]{JLP23} and the references given there. We include the short proof because we need it in every characteristic.

\begin{proposition}[minimal border rank and the principal component]\label{A:prop:mbr-principal}
Let $K$ be algebraically closed and let $T\in A\otimes M\otimes M^*$, $\dim A=\dim M=n$, be concise and $1_A$-generic. Let $\alpha\in A^*$ with $T(\alpha)$ invertible and let $\mathrm{Id}_M,X_1,\dots,X_{n-1}$ be a basis of $E(T)=T(A^*)T(\alpha)^{-1}$. Then
\[
T\in V_n\iff (X_1,\dots,X_{n-1})\in Z_{n-1,n}.
\]
The right-hand side does not depend on the choice of $\alpha$ or of the basis.
\end{proposition}

\begin{proof}
Let $T'$ be the image of $T$ under $\mathrm{id}_A\otimes\mathrm{id}_M\otimes T(\alpha)^{-\mathsf T}$; its slices are $T_jT(\alpha)^{-1}$, so $T'(A^*)=E(T)$. After a change of basis of $A$ we have $T'=e_0\otimes\mathrm{Id}+\sum_{i=1}^{n-1}e_i\otimes X_i$. Since $V_n$ is stable under $\GL(A)\times\GL(M)\times\GL(M^*)$, $T\in V_n$ if and only if $T'\in V_n$. We prove $T'\in V_n\iff(X_i)\in Z_{n-1,n}$. Since the left side does not involve $\alpha$ or the basis, neither does the right side. So we may assume $T=T'$.

($\Rightarrow$) By Proposition~\ref{A:prop:alg-geo} there is an approximation \eqref{A:eq:approx} with $s=n$. Put $T(\eps)=\eps^{-h}\sum_ia_i\otimes b_i\otimes c_i$, with slices $S_j(\eps)\in\End(\cO^n)$, $S_0(0)=\mathrm{Id}$, $S_i(0)=X_i$. Let $\widehat B,\widehat C\in F^{n\times n}$ have columns $b_i,c_i$ and $\Lambda_j=\Diag(\eps^{-h}e_j^*(a_i))_i$, so that $S_j=\widehat B\Lambda_j\widehat C^{\mathsf T}$. Since $\det S_0\in1+\eps\cO$, the matrix $S_0$ lies in $\GL_n(\cO)$, so $\widehat B$, $\Lambda_0$ and $\widehat C$ are invertible over $F$. Then
\[
X_i(\eps):=S_i(\eps)S_0(\eps)^{-1}=\widehat B\,\Lambda_i\Lambda_0^{-1}\,\widehat B^{-1}\in\End(\cO^n),\qquad X_i(0)=X_i,
\]
and $\widehat B^{-1}X_i(\eps)\widehat B$ is diagonal. Corollary~\ref{A:cor:principal-curve} gives $(X_i)\in Z_{n-1,n}$.

($\Leftarrow$) By Corollary~\ref{A:cor:principal-curve} there are $g\in\GL_n(F)$ and diagonal $D_i=\Diag(d_{i1},\dots,d_{in})$ over $F$ with $X_i(\eps)=gD_ig^{-1}\in\End(\cO^n)$ and $X_i(0)=X_i$. With $g_k$ the columns of $g$ and $h_k^{\mathsf T}$ the rows of $g^{-1}$,
\[
e_0\otimes\mathrm{Id}+\sum_{i}e_i\otimes X_i(\eps)=\sum_{k=1}^n\Bigl(e_0+\sum_i d_{ik}e_i\Bigr)\otimes g_k\otimes h_k
\]
has entries in $\cO$, reduces to $T$, and is $\sigma_n$ of a point of $F^{3n\cdot n}$. Lemma~\ref{A:lem:spec}(2) gives $T\in V_n$.
\end{proof}

\subsection{Square-zero data and the tensor \texorpdfstring{$T_\tau$}{T\_tau}}\label{A:ssec:squarezero}

Fix integers $a,b\ge1$, $n=a+b$, and $M=M_0\oplus M_1$ with $M_0=K^a$ and $M_1=K^b$. For $\varphi\in\Hom(M_0,M_1)$ let $\iota(\varphi)\in\End(M)$ be the operator that maps $M_0$ to $M_1$ by $\varphi$ and kills $M_1$; in block form, with rows and columns ordered $(M_0,M_1)$,
\[
\iota(\varphi)=\begin{pmatrix}0&0\\ \varphi&0\end{pmatrix}.
\]
Let $\kappa:\End(M)\to\Hom(M_0,M_1)$ be the projection to the lower-left block. Then $\kappa\circ\iota=\mathrm{id}$, $\kappa(\mathrm{Id}_M)=0$, and $\iota(\varphi)\iota(\psi)=0$ for all $\varphi,\psi$.

\emph{Square-zero data} consist of $r\ge1$ and a tuple $\tau=(\tau_1,\dots,\tau_r)\in\Hom(M_0,M_1)^r$, equivalently a tensor $\tau=\sum_kf_k\otimes\tau_k\in K^r\otimes\Hom(M_0,M_1)$. The \emph{slice space} is $U_0=\spn(\tau_1,\dots,\tau_r)$. The \emph{square-zero module} $M(\tau)$ is $M$ as a module over $K[y_1,\dots,y_r]$ with $y_k$ acting by $\iota(\tau_k)$. Every commuting tuple whose pairwise products, squares included, all vanish is of this form after a change of basis: take $M_1$ to be the common kernel and $M_0$ a complement.

\begin{definition}\label{A:def:Ttau}
For square-zero data with $\tau_1,\dots,\tau_r$ linearly independent and $n=a+b$, put
\[
T_\tau=e_0\otimes\mathrm{Id}_M+\sum_{k=1}^re_k\otimes\iota(\tau_k)\ \in\ K^{r+1}\otimes M\otimes M^*.
\]
We say $\tau$ is in \emph{minimal format} if $a+b=n=r+1$, so that $T_\tau\in K^n\otimes K^n\otimes K^n$.
\end{definition}

\paragraph{Support and padding.} Often $\tau_k$ is given in $\Hom(K^{N_0},K^{N_1})$ with $N_0\le a$, $N_1\le b$, and is embedded in $\Hom(M_0,M_1)$ by the coordinate inclusion $K^{N_0}\subseteq M_0$ and extension by zero on the remaining coordinates, with values in $K^{N_1}\subseteq M_1$. We call $\tau$ (or $U_0$) \emph{concise} in $\Hom(K^{N_0},K^{N_1})$ if
\[
\textstyle\bigcap_k\ker\tau_k=0\quad\text{and}\quad\sum_k\im\tau_k=K^{N_1}.
\]
Both conditions depend only on $U_0$. Every $\tau$ becomes concise after replacing $K^{N_1}$ by $\sum_k\im\tau_k$ and $K^{N_0}$ by $K^{N_0}/\bigcap_k\ker\tau_k$; this changes neither $U_0$ up to isomorphism nor $T_\tau$ up to the action of $\GL(M)$ (the extra coordinates become padding). We always assume this normalisation when we speak of $N_0,N_1$. In minimal format the padding condition reads
\[
N_0\le a,\qquad N_1\le b,\qquad a+b=r+1,
\]
which can be met if and only if $N_0+N_1\le r+1$. The choice of $(a,b)$ subject to these inequalities does not affect any of our statements (Theorem~\ref{thm:criterion}).

\begin{lemma}\label{A:lem:Ttau}
Let $\tau_1,\dots,\tau_r$ be linearly independent in $\Hom(M_0,M_1)$. Then:
\begin{enumerate}
\item $T_\tau$ is $A$-concise and $1_A$-generic, hence concise; in minimal format it lies in $K^n\otimes K^n\otimes K^n$ and has $\bR_K(T_\tau)\ge n$.
\item $T_\tau(e_0^*)=\mathrm{Id}_M$ and $E(T_\tau)=\spn(\mathrm{Id}_M,\iota(U_0))$. This space is a commutative subalgebra of $\End(M)$, closed under composition, in which every product of two elements of $\iota(U_0)$ vanishes.
\item If $a\ge2$ then $T_\tau$ is not $1_C$-generic, and if $b\ge2$ it is not $1_B$-generic. In particular $T_\tau$ is not binding when $a,b\ge2$.
\item $T_\tau$ is not in the $\GL^3$-orbit of the unit tensor $U_{r+1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The slices $\mathrm{Id}_M,\iota(\tau_1),\dots,\iota(\tau_r)$ are independent: if $\lambda\mathrm{Id}_M+\iota(\varphi)=0$ with $\varphi\in U_0$, then $\lambda\mathrm{Id}_M=-\iota(\varphi)$ squares to zero, so $\lambda=0$, and then $\varphi=0$ because $\iota$ is injective. So $T_A$ is injective. The slice at $e_0^*$ is $\mathrm{Id}_M$, so $T_\tau$ is $1_A$-generic, hence $B$- and $C$-concise (\S\ref{A:ssec:tensors}). The bound $\bR_K\ge n$ is Lemma~\ref{A:lem:flattening}.
(2) The first statement is the definition; $\iota(\varphi)\iota(\psi)=0$ gives the rest.
(3) Contracting the third factor with $m=(m_0,m_1)\in M$ gives the map $A^*\to M$, $\alpha\mapsto\alpha(e_0)m+\sum_k\alpha(e_k)\iota(\tau_k)m$, whose image lies in $Km+(0\oplus U_0m_0)$ and has dimension at most $1+b<n$ if $a\ge2$. Contracting the second factor with $\mu=(\mu_0,\mu_1)\in M^*$ gives image in $K\mu+(U_0^{\mathsf T}\mu_1\oplus0)$, of dimension at most $1+a<n$ if $b\ge2$.
(4) If $T_\tau=(g_1,g_2,g_3)\cdot U_{r+1}$ with $g_i$ invertible, then every slice has the form $g_2Dg_3^{\mathsf T}$ with $D$ diagonal. Writing $\mathrm{Id}_M=g_2D_0g_3^{\mathsf T}$, the matrix $D_0$ is invertible and $g_3^{\mathsf T}=D_0^{-1}g_2^{-1}$, so every element of $E(T_\tau)=T_\tau(A^*)$ equals $g_2DD_0^{-1}g_2^{-1}$ and is diagonalisable. But $\iota(\tau_1)\in E(T_\tau)$ is nonzero and nilpotent.
\end{proof}

By Lemma~\ref{A:lem:Ttau}(2) and \S\ref{A:ssec:equations}, over $\CC$ every $T_\tau$ in minimal format satisfies the $A$-Strassen and $A$-End-closed equations and is 111-sharp \cite[Props.~1.2 and~3.2]{JLP23}. By Proposition~\ref{A:prop:mbr-principal} with $\alpha=e_0^*$,
\begin{equation}\label{A:eq:Ttau-principal}
T_\tau\in V_{r+1}\iff \iota(\tau)=(\iota(\tau_1),\dots,\iota(\tau_r))\in Z_{r,r+1}\qquad\text{(minimal format, $K=\Kb$)}.
\end{equation}

\paragraph{Circuits.} Let $L$ be a field and $N_0,N_1\ge1$. A family $R_0,\dots,R_r\in\Hom(L^{N_0},L^{N_1})$ of rank-one matrices is a \emph{circuit} if it spans an $r$-dimensional space and any $r$ of its members are linearly independent. Equivalently, the space of linear relations $\{c\in L^{r+1}:\sum_kc_kR_k=0\}$ is one-dimensional and spanned by a vector with no zero coordinate. (If the relation space is spanned by $c$ with all $c_k\ne0$, then dropping any $R_k$ leaves $r$ vectors with no relation; conversely, if any $r$ are independent and there are $r+1$ vectors in an $r$-dimensional space, the relation space is one-dimensional and a relation with $c_k=0$ would be a relation among the other $r$.) After rescaling the members we may assume $\sum_kR_k=0$. Let
\[
\cC_{r+1}(L)=\cC_{r+1}(N_0,N_1)(L)\subseteq\Gr(r,\Hom(L^{N_0},L^{N_1}))
\]
be the set of $r$-dimensional subspaces spanned by a circuit. A rank-one matrix over $L$ factors as $\gamma\beta^{\mathsf T}$ with $\gamma\in L^{N_1}$, $\beta\in L^{N_0}$. For $S\in\cC_{r+1}(L)$ spanned by $R_k=\gamma_k\beta_k^{\mathsf T}$, $S$ is concise if and only if the $\beta_k$ span $L^{N_0}$ and the $\gamma_k$ span $L^{N_1}$: a common kernel vector of $S$ is a vector killed by every $\beta_k^{\mathsf T}$, and the images of the members of $S$ span $\spn(\gamma_k)$.

\subsection{Complexity conventions}\label{A:ssec:complexity}

We work in the bit model. Rational numbers are given as pairs of binary integers, elements of $\FF_q$ by a fixed polynomial-time representation, and tensors and matrices by the list of all entries. Reductions are deterministic polynomial-time many-one reductions unless stated otherwise.

For a field $K$, the problem $\cMBR_K$ takes as input square-zero data $\tau$ in minimal format, with entries in $K$ when $K$ is $\QQ$ or a finite field and in the prime field when $K$ is algebraically closed, and asks whether $\bR_K(T_\tau)=n$ in the sense of Definition~\ref{A:def:alg-border}. For algebraically closed $K$ this is the question $T_\tau\in V_n$ by Proposition~\ref{A:prop:alg-geo}, and by \eqref{A:eq:Ttau-principal} it is the question whether the commuting tuple $\iota(\tau)$ is principal. The problem $\cMBR_{K,h}$, for a fixed $h$ or for $h$ given in unary, asks whether $T_\tau$ has $K$-border rank $n$ with approximation degree at most $h$.

$\HN$ is the problem of deciding whether a finite system of polynomials with integer coefficients, given by their lists of monomials and binary coefficients, has a common zero in $\CC^m$. $\HtwoN$ is the projective version: homogeneous integer forms, with degrees written in unary, and the question whether they have a common zero in $\CC^{m+1}\setminus\{0\}$. We write $\HtwoN_{\rm dense}$ for the same problem with each form given densely, by the list of the coefficients of all monomials of its degree; for quadrics, or for a bounded number of variables, the two encodings are polynomially equivalent. $\APS$, approximate polynomial satisfiability, asks for given polynomials $f_1,\dots,f_k$ whether $0$ lies in the Zariski closure of the image of $(f_1,\dots,f_k):\CC^m\to\CC^k$; this is Guo, Saxena and Sinhababu's problem \cite[Problem~1]{GSS18}, stated there with solutions over $\CC(\eps)$. The two formulations are equivalent: a solution over $\CC(\eps)\subseteq\CC((\eps))$ puts $0$ in the closure by Lemma~\ref{A:lem:spec}(2); for the other, Lemma~\ref{A:lem:curve} gives a solution over $\CC((\eps))$, and since the pole orders are bounded, truncating its coordinates at a sufficiently high power of $\eps$ gives a solution in $\CC[\eps,\eps^{-1}]\subseteq\CC(\eps)$ (compare the remark after \cite[Problem~1]{GSS18}).
% Section 3 (writer A): the square-zero lift and the exact criterion
\section{The square-zero lift and the exact criterion}\label{sec:criterion}

\providecommand{\Kb}{\overline{K}}
\providecommand{\cQ}{\mathcal Q}
\providecommand{\Diag}{\mathrm{Diag}}

This section proves that minimal border rank of $T_\tau$ is governed by a single combinatorial-geometric condition on the slice space $U_0$: it must be a limit of spaces spanned by circuits of rank-one matrices. The sufficiency half holds over every field with approximation degree two (Proposition~\ref{prop:degree2}); the necessity half holds over every field in a valuative form (Theorem~\ref{A:thm:necessity}); together they give the exact criterion over every algebraically closed field (Theorem~\ref{thm:criterion}). Section~\ref{A:ssec:zerosum} extends the criterion to square-zero modules of every format.

\begin{convention}\label{A:conv:sec3}
In \S\S\ref{A:ssec:degree2}--\ref{A:ssec:criterion}, $\tau=(\tau_1,\dots,\tau_r)$, $r\ge1$, is a linearly independent tuple in $\Hom(K^{N_0},K^{N_1})$ that is concise there (\S\ref{A:ssec:squarezero}), and it is padded into minimal format: $N_0\le a$, $N_1\le b$, $a+b=n=r+1$, $M_0=K^a$, $M_1=K^b$. We write $\kappa_c:\End(M)\to\Hom(K^{N_0},K^{N_1})$ for $\kappa$ followed by restriction to $K^{N_0}\subseteq M_0$ and projection of $M_1$ onto $K^{N_1}$; thus $\kappa_c(\mathrm{Id}_M)=0$ and $\kappa_c(\iota(\tau_k))=\tau_k$. Matrices in $\Hom(K^{N_0},K^{N_1})$ are $N_1\times N_0$.
\end{convention}

\subsection{An exact circuit gives a degree-two approximation}\label{A:ssec:degree2}

\begin{proposition}[degree-two approximation]\label{prop:degree2}
Let $K$ be any field and assume Convention~\ref{A:conv:sec3}. Suppose $U_0\in\cC_{r+1}(K)$, that is, $U_0$ is spanned by a circuit $R_0,\dots,R_r$ of rank-one matrices over $K$. Then there are vectors $c_k(s)\in K[s]^n$, $w_k(s)\in K[s]^n=M[s]$ and $z_k(s)\in K[s]^n=M^*[s]$, $0\le k\le r$, all of degree at most two in $s$, such that
\[
\sum_{k=0}^rc_k(s)\otimes w_k(s)\otimes z_k(s)=s^2\,T_\tau+O(s^3).
\]
In particular $\bR_K(T_\tau)=n$ with approximation degree at most $2$.
\end{proposition}

\begin{proof}
Rescale so that $\sum_kR_k=0$ and write $R_k=\gamma_k\beta_k^{\mathsf T}$ with $\beta_k\in K^{N_0}$, $\gamma_k\in K^{N_1}$. Let $\widehat B\in K^{N_0\times n}$ and $\widehat\Gamma\in K^{N_1\times n}$ have columns $\beta_0,\dots,\beta_r$ and $\gamma_0,\dots,\gamma_r$. Then
\[
\widehat B\,\widehat\Gamma^{\mathsf T}=\sum_k\beta_k\gamma_k^{\mathsf T}=\Bigl(\sum_kR_k\Bigr)^{\mathsf T}=0 .
\]
Since $U_0$ is concise and the $R_k$ span $U_0$, the $\beta_k$ span $K^{N_0}$ and the $\gamma_k$ span $K^{N_1}$ (\S\ref{A:ssec:squarezero}), so $\rk\widehat B=N_0$ and $\rk\widehat\Gamma=N_1$.

\emph{Step 1: a splitting of $K^n$.} Use the standard symmetric bilinear form $\langle x,y\rangle=x^{\mathsf T}y$ on $K^n$, which is nondegenerate over every field, so that $\dim Z^\perp=n-\dim Z$ and $Z^{\perp\perp}=Z$ for every subspace $Z$. Let $\operatorname{row}$ denote the row space. The displayed identity says $\operatorname{row}\widehat B\subseteq(\operatorname{row}\widehat\Gamma)^\perp$. Since $\dim\operatorname{row}\widehat B=N_0\le a$ and $\dim(\operatorname{row}\widehat\Gamma)^\perp=n-N_1\ge n-b=a$, there is a subspace $X$ with
\[
\operatorname{row}\widehat B\subseteq X\subseteq(\operatorname{row}\widehat\Gamma)^\perp,\qquad\dim X=a .
\]
Put $Y=X^\perp$; then $\dim Y=b$ and $Y\supseteq(\operatorname{row}\widehat\Gamma)^{\perp\perp}=\operatorname{row}\widehat\Gamma$. (We do not need $X\cap Y=0$, which can fail.) Choose $H\in K^{(a-N_0)\times n}$ and $G\in K^{(b-N_1)\times n}$ whose rows complete the rows of $\widehat B$ and $\widehat\Gamma$ to bases of $X$ and $Y$, and put
\[
\Phi=\begin{pmatrix}\widehat B\\ H\end{pmatrix}^{\!\mathsf T}\in K^{n\times a},\qquad
\Psi=\begin{pmatrix}\widehat\Gamma\\ G\end{pmatrix}\in K^{b\times n},
\]
\[
\widehat B_s^{\mathsf T}=\Phi\,D_a(s),\qquad \widehat\Gamma_s=D_b(s)\,\Psi,
\]
where $D_a(s)=\Diag(1,\dots,1,s,\dots,s)$ has $N_0$ ones and $a-N_0$ entries $s$, and $D_b(s)$ has $N_1$ ones and $b-N_1$ entries $s$. Write $\beta_k^{(s)}\in K[s]^a=M_0^*[s]$ and $\gamma_k^{(s)}\in K[s]^b=M_1[s]$ for the columns of $\widehat B_s$ and $\widehat\Gamma_s$. They have degree at most one, and $\beta_k^{(0)}=\beta_k\oplus0$, $\gamma_k^{(0)}=\gamma_k\oplus0$ are the padded vectors.

\emph{Step 2: a dual pair.} Fix a projection $P\in K^{n\times n}$ onto $X$ (so $P^2=P$ and $\im P=X$). Every row $\rho$ of $I-P$ satisfies $\rho x=0$ for $x\in X$, because $(I-P)x=0$; hence the rows of $I-P$ lie in $X^\perp=Y$. Let $\Phi^+\in K^{a\times n}$ be a left inverse of $\Phi$ and $\Psi^+\in K^{n\times b}$ a right inverse of $\Psi$; they exist since $\Phi$ has independent columns spanning $X$ and $\Psi$ has independent rows spanning $Y$. Then $\Phi\Phi^+$ is the identity on $X=\im\Phi$, and $\rho\Psi^+\Psi=\rho$ for every row vector $\rho\in Y=\operatorname{row}\Psi$. Put
\[
\widehat X=D_a(s)^{-1}\Phi^+P\in K[s^{-1}]^{a\times n},\qquad \widehat Q=(I-P)\Psi^+D_b(s)^{-1}\in K[s^{-1}]^{n\times b}.
\]
Then $\widehat B_s^{\mathsf T}\widehat X=\Phi\Phi^+P=P$ and $\widehat Q\widehat\Gamma_s=(I-P)\Psi^+\Psi=I-P$, so
\[
\widehat B_s^{\mathsf T}\widehat X+\widehat Q\,\widehat\Gamma_s=I_n .
\]
With $x_j\in M_0[s^{-1}]$ the columns of $\widehat X$ and $q_i\in M_1^*[s^{-1}]$ the rows of $\widehat Q$, whose entries lie in $K+Ks^{-1}$, the $(i,j)$ entry reads
\begin{equation}\label{A:eq:dualpair}
\beta^{(s)}_i(x_j)+q_i(\gamma^{(s)}_j)=\delta_{ij}\qquad(0\le i,j\le r).
\end{equation}

\emph{Step 3: the approximation.} Put
\[
w_k=(s^2x_k,\ \gamma^{(s)}_k)\in M_0\oplus M_1,\qquad z_k=(\beta^{(s)}_k,\ s^2q_k)\in M_0^*\oplus M_1^*.
\]
Their entries are polynomials of degree at most two, and \eqref{A:eq:dualpair} gives $z_i(w_j)=s^2\delta_{ij}$. Let $W,Z\in K[s]^{n\times n}$ have columns $w_k$ and $z_k$. Then $Z^{\mathsf T}W=s^2I$, so $W$ is invertible over $K(s)$ with $W^{-1}=s^{-2}Z^{\mathsf T}$, hence $WZ^{\mathsf T}=s^2I$, that is
\[
\sum_kw_kz_k^{\mathsf T}=s^2\,\mathrm{Id}_M .
\]
In block form,
\[
w_kz_k^{\mathsf T}=\begin{pmatrix}s^2x_k\beta_k^{(s)\mathsf T}&s^4x_kq_k^{\mathsf T}\\[2pt] \gamma_k^{(s)}\beta_k^{(s)\mathsf T}&s^2\gamma_k^{(s)}q_k^{\mathsf T}\end{pmatrix}=\iota(R_k)+O(s),
\]
since $s^2x_k$, $s^4x_kq_k^{\mathsf T}$ and $s^2q_k$ are divisible by $s$, and $\gamma_k^{(s)}\beta_k^{(s)\mathsf T}$ reduces to the padded $R_k$. The members $R_1,\dots,R_r$ of the circuit form a basis of $U_0$; write $\tau_i=\sum_{k=1}^ra_{ik}R_k$ and $a_{i0}=0$. Put $c_k(s)=e_0+s^2\sum_{i=1}^ra_{ik}e_i$. Then
\begin{align*}
\sum_{k=0}^rc_k\otimes w_k\otimes z_k
&=e_0\otimes\sum_kw_kz_k^{\mathsf T}+s^2\sum_ie_i\otimes\sum_ka_{ik}w_kz_k^{\mathsf T}\\
&=s^2e_0\otimes\mathrm{Id}_M+s^2\sum_ie_i\otimes\bigl(\iota(\tau_i)+O(s)\bigr),
\end{align*}
which is $s^2T_\tau+O(s^3)$. Finally $\bR_K(T_\tau)\ge n$ by Lemma~\ref{A:lem:Ttau}(1).
\end{proof}

\begin{remark}\label{A:rem:degree2}
The construction uses no limits: for every $s\ne0$ in $K$ the operators $s^{-2}w_kz_k^{\mathsf T}$ are orthogonal rank-one idempotents with sum $\mathrm{Id}_M$, and the tuple $(\sum_ka_{ik}w_kz_k^{\mathsf T})_i$ is simultaneously diagonalisable. All entries of the approximation lie in the subring of $K$ generated by the entries of the $R_k$ and of the chosen $P$, $\Phi^+$, $\Psi^+$, $H$, $G$; if the $R_k$ have integer entries then all choices can be made over $\QQ$, and over the prime field in positive characteristic. Degree $0$ is impossible: it would mean $\rk_K(T_\tau)\le n$, and a concise tensor of rank $n$ lies in the orbit of the unit tensor (Proposition~\ref{A:prop:orbit}), which $T_\tau$ does not (Lemma~\ref{A:lem:Ttau}(4)). Degree $1$ does occur for $r=1$ (Example~\ref{A:ex:r1}); we do not know whether it occurs for all $T_\tau$ with $U_0\in\cC_{r+1}(K)$.
\end{remark}

\subsection{Necessity over an arbitrary field}\label{A:ssec:necessity}

For a subspace $S\subseteq F^{N}$ ($F=K((\eps))$, $N=N_1N_0$) the \emph{saturated lattice} is $\Lambda_S=S\cap\cO^N$. It is a free $\cO$-module of rank $\dim_FS$ (a finitely generated torsion-free module over a discrete valuation ring, spanning $S$), and it is saturated: if $\lambda\in\Lambda_S\cap\eps\cO^N$ then $\eps^{-1}\lambda\in\Lambda_S$. Consequently its reduction $\Lambda_S(0)\subseteq K^N$ has dimension $\dim_FS$; we call $\Lambda_S(0)$ the \emph{specialisation} of $S$. In Plücker terms: if $\lambda_1,\dots,\lambda_d$ is an $\cO$-basis of $\Lambda_S$, then $\lambda_1\wedge\dots\wedge\lambda_d$ is a primitive Plücker vector of $S$, and its reduction is a Plücker vector of $\Lambda_S(0)$.

\begin{theorem}[necessity over every field]\label{A:thm:necessity}
Let $K$ be any field and assume Convention~\ref{A:conv:sec3}. Suppose
\[
\sum_{i=1}^na_i(\eps)\otimes b_i(\eps)\otimes c_i(\eps)=\eps^hT_\tau+O(\eps^{h+1})
\]
with $a_i,b_i,c_i\in K[\eps]^n$. Then there are rank-one matrices $R_0,\dots,R_r\in\Hom(F^{N_0},F^{N_1})$ forming a circuit with $\sum_kR_k=0$ whose span $S$ specialises to $U_0$, that is $\Lambda_S(0)=U_0$.
\end{theorem}

\begin{proof}
Let $T(\eps)=\eps^{-h}\sum_ia_i\otimes b_i\otimes c_i$, with entries in $K[\eps]\subseteq\cO$ and $T(0)=T_\tau$. Its slices $S_j(\eps)=T(\eps)(e_j^*)$, $0\le j\le r$, reduce to $\mathrm{Id}_M,\iota(\tau_1),\dots,\iota(\tau_r)$, which are linearly independent by Lemma~\ref{A:lem:Ttau}(1). Let $L=\sum_j\cO S_j(\eps)\subseteq\End(\cO^n)$. If $\sum_j\lambda_jS_j(\eps)\in\eps\End(\cO^n)$ with $\lambda_j\in\cO$, reduction gives $\sum_j\lambda_j(0)S_j(0)=0$, so all $\lambda_j\in\eps\cO$. Hence the $S_j(\eps)$ are $F$-linearly independent, $L\cap\eps\End(\cO^n)=\eps L$, and the reduction $L\to\End(M)$ has image $E=\spn(\mathrm{Id}_M,\iota(U_0))$.

Let $\widehat B,\widehat C\in F^{n\times n}$ have columns $b_i,c_i$ and put $\Lambda_j=\Diag(\eps^{-h}e_j^*(a_i))_{i}$, so that $S_j(\eps)=\widehat B\Lambda_j\widehat C^{\mathsf T}$. Since $\det S_0(\eps)\in1+\eps\cO$, $D:=S_0(\eps)\in\GL_n(\cO)$, and therefore $\widehat B$, $\Lambda_0$ and $\widehat C$ are invertible over $F$. Put
\[
E'=\spn_F\{S_j(\eps)D^{-1}\}=\widehat B\,\Diag_n(F)\,\widehat B^{-1},
\]
using $S_jD^{-1}=\widehat B\Lambda_j\Lambda_0^{-1}\widehat B^{-1}$ and the fact that $E'$ has dimension $n$. Since $D^{-1}\in\GL_n(\cO)$, the lattice $LD^{-1}\subseteq\End(\cO^n)$ still satisfies $LD^{-1}\cap\eps\End(\cO^n)=\eps LD^{-1}$, and its reduction is $E\cdot\mathrm{Id}=E$.

The operators $\varpi_k=\widehat BE_{kk}\widehat B^{-1}$, $0\le k\le r$ (indexing the diagonal from $0$), are rank-one idempotents of $E'$ with $\sum_k\varpi_k=\mathrm{Id}_M$, and they span $E'$. Put $R_k=\kappa_c(\varpi_k)\in\Hom(F^{N_0},F^{N_1})$. Each $R_k$ has rank at most one, and $\sum_kR_k=\kappa_c(\mathrm{Id}_M)=0$. Let $S=\kappa_c(E')=\spn_F(R_0,\dots,R_r)$. It is spanned by $r+1$ vectors satisfying a nontrivial relation, so $\dim_FS\le r$. On the other hand $\kappa_c(LD^{-1})\subseteq S\cap\cO^N=\Lambda_S$, and since $\kappa_c$ is defined over $K$ it commutes with reduction, so the reduction of $\kappa_c(LD^{-1})$ is $\kappa_c(E)=U_0$, of dimension $r$. Elements of $\Lambda_S$ with independent reductions are $F$-independent, so $\dim_FS\ge r$. Thus $\dim_FS=r$, and $\Lambda_S(0)$, of dimension $r$, contains $U_0$ and so equals it.

Finally, the space of relations among $R_0,\dots,R_r$ has dimension $(r+1)-r=1$ and contains $(1,\dots,1)$. No $R_k$ is zero, since otherwise the $k$-th unit vector would be a second relation; so each $R_k$ has rank exactly one, and by \S\ref{A:ssec:squarezero} the family is a circuit.
\end{proof}

\begin{remark}\label{A:rem:necessity}
The proof uses only that one slice of $T_\tau$ is invertible and that $\kappa_c$ kills it. It gives slightly more than stated: the circuit consists of the corner blocks of a complete system of orthogonal rank-one idempotents over $F$, namely those of the algebra $E'$ that specialises to $E(T_\tau)$. This is the form in which the theorem is used in \S\ref{sec:collision}.
\end{remark}

\subsection{The criterion over algebraically closed fields}\label{A:ssec:criterion}

\begin{theorem}[exact criterion]\label{thm:criterion}
Let $K$ be algebraically closed of any characteristic and assume Convention~\ref{A:conv:sec3}. The following are equivalent.
\begin{enumerate}
\item $T_\tau\in V_n$, that is, $\bR(T_\tau)=n$.
\item $\bR_K(T_\tau)=n$ in the algebraic sense of Definition~\ref{A:def:alg-border}.
\item $U_0$ lies in the Zariski closure of $\cC_{r+1}(K)$ in $\Gr(r,\Hom(K^{N_0},K^{N_1}))$.
\item The commuting tuple $\iota(\tau)=(\iota(\tau_1),\dots,\iota(\tau_r))$ lies in the principal component $Z_{r,n}$.
\end{enumerate}
If $U_0\in\cC_{r+1}(K)$ itself, the approximation degree of $T_\tau$ is at most two. In particular, neither the condition nor the answer depends on the choice of $(a,b)$ with $N_0\le a$, $N_1\le b$, $a+b=r+1$.
\end{theorem}

\begin{proof}
(1)$\iff$(2) is Proposition~\ref{A:prop:alg-geo}, and (1)$\iff$(4) is \eqref{A:eq:Ttau-principal}.

(2)$\Rightarrow$(3). Identify $\Gr=\Gr(r,K^N)$ with its image under the Plücker embedding in $\PP(\wedge^rK^N)$. The Zariski closure $\overline{\cC}$ of $\cC_{r+1}(K)$ in $\Gr$ is the set of $[p]$ such that $g(p)=0$ for every homogeneous polynomial $g$ that vanishes on the Plücker vectors of all members of $\cC_{r+1}(K)$. Consider the polynomial map
\[
\varphi:(\gamma_k,\beta_k)_{0\le k\le r}\longmapsto\gamma_1\beta_1^{\mathsf T}\wedge\dots\wedge\gamma_r\beta_r^{\mathsf T}\in\wedge^rK^N
\]
on the set $Y$ of tuples with $\sum_{k=0}^r\gamma_k\beta_k^{\mathsf T}=0$ such that, for each $k$, the wedge of the $r$ matrices $\gamma_l\beta_l^{\mathsf T}$, $l\ne k$, is nonzero. This set is of the form in Lemma~\ref{A:lem:spec}: the equations are bilinear, and the open condition is the nonvanishing of at least one of the finitely many products obtained by choosing one Plücker coordinate for each $k$. For every field $L\supseteq K$, $Y(L)$ is the set of rank-at-most-one families over $L$ with zero sum in which any $r$ members are independent, that is (all members are then nonzero) the circuits with $\sum_kR_k=0$; and $\varphi(Y(K))$ is the set of nonzero Plücker vectors of members of $\cC_{r+1}(K)$, because any circuit can be rescaled to zero sum and $K$ contains $r$-th roots, so every nonzero multiple of a Plücker vector is attained.

By (2) and Theorem~\ref{A:thm:necessity} there is a circuit $(R_k)$ over $F$ with zero sum whose span $S$ specialises to $U_0$. Write $R_k=\gamma_k\beta_k^{\mathsf T}$ over $F$; this is a point $y\in Y(F)$. Let $\lambda_1,\dots,\lambda_r$ be an $\cO$-basis of $\Lambda_S$ and $p=\lambda_1\wedge\dots\wedge\lambda_r\in\wedge^r\cO^N$. Then $p=c\,\varphi(y)$ for some $c\in F^\times$, and $p(0)$ is a Plücker vector of $\Lambda_S(0)=U_0$. For a homogeneous $g$ of degree $d$ vanishing on $\varphi(Y(K))$, Lemma~\ref{A:lem:spec}(1) gives $g(p)=c^dg(\varphi(y))=0$; since $g$ has coefficients in $K$ and $p\in\wedge^r\cO^N$, reducing modulo $\eps$ gives $g(p(0))=0$. Hence $U_0\in\overline{\cC}$.

(3)$\Rightarrow$(1). Let $\Gr^\circ\subseteq\Gr$ be the set of concise $r$-spaces. It is open: the conditions $\sum_{\varphi\in S}\im\varphi=K^{N_1}$ and $\bigcap_{\varphi\in S}\ker\varphi=0$ say that the maps $S\otimes K^{N_0}\to K^{N_1}$ and $K^{N_0}\to\Hom(S,K^{N_1})$ have full rank, which is an open condition on the Grassmannian. Choose a coordinate projection $\pi:K^N\to K^r$ that is injective on $U_0$, and let $\Gr_\pi$ be the open set of $S$ on which $\pi|_S$ is injective. On $\Gr_\pi$ the vectors $s_k(S)=(\pi|_S)^{-1}(\pi(\tau_k))$ form a basis of $S$ depending regularly on $S$ (write $S$ as the graph of a linear map from $K^r$ to $\ker\pi$), and $s_k(U_0)=\tau_k$. The map
\[
\Theta:\Gr_\pi\cap\Gr^\circ\to K^n\otimes K^n\otimes K^n,\qquad S\mapsto T_{(s_1(S),\dots,s_r(S))}
\]
is therefore a morphism, and $\Theta^{-1}(V_n)$ is closed in $\Gr_\pi\cap\Gr^\circ$. If $S\in\cC_{r+1}(K)\cap\Gr_\pi\cap\Gr^\circ$, then Proposition~\ref{prop:degree2}, applied to the concise basis $s_k(S)$ of $S$ in the same padded format, and Proposition~\ref{A:prop:alg-geo} give $\Theta(S)\in V_n$. Since $\Gr_\pi\cap\Gr^\circ$ is an open neighbourhood of $U_0$ and $U_0\in\overline{\cC}$, the point $U_0$ lies in the closure of $\cC_{r+1}(K)\cap\Gr_\pi\cap\Gr^\circ$ inside $\Gr_\pi\cap\Gr^\circ$. Hence $\Theta(U_0)=T_\tau\in V_n$.

The statement about degree two is Proposition~\ref{prop:degree2}, and condition (3) does not involve $(a,b)$.
\end{proof}

\begin{corollary}[arbitrary fields]\label{A:cor:fields}
Let $K$ be any field and assume Convention~\ref{A:conv:sec3}.
\begin{enumerate}
\item If $U_0\in\cC_{r+1}(K)$, then $\bR_K(T_\tau)=n$ with approximation degree at most two.
\item If $\bR_K(T_\tau)=n$, then $U_0\otimes\Kb$ lies in the Zariski closure of $\cC_{r+1}(\Kb)$, equivalently $T_\tau\in V_n(\Kb)$.
\end{enumerate}
In particular, for square-zero data with entries in the prime field of $K$, the $K$-answer, the $\Kb$-answer and the answer with approximation degree at most two all agree whenever $U_0$ is either spanned by a circuit over the prime field or not in the closure of $\cC_{r+1}(\Kb)$.
\end{corollary}

\begin{proof}
(1) is Proposition~\ref{prop:degree2}. For (2), $\bR_{\Kb}(T_\tau)\le\bR_K(T_\tau)=n$; apply Theorem~\ref{thm:criterion} over $\Kb$. The last sentence combines (1) and (2).
\end{proof}

The hardness proofs of \S\ref{sec:hardness} produce exactly the two alternatives of the last sentence.

\subsection{Square-zero modules of every format: the zero-sum criterion}\label{A:ssec:zerosum}

We now drop all assumptions on $\tau$: $a,b\ge1$, $n=a+b$, $r\ge1$, and $\tau\in K^r\otimes\Hom(M_0,M_1)$ is arbitrary (its slices need not be independent and it need not be concise). Define
\[
\cQ_r(a,b)=\Bigl\{\sum_{k=1}^{n}a_k\otimes R_k:\ a_k\in K^r,\ R_k\in\Hom(M_0,M_1),\ \rk R_k\le1,\ \sum_{k=1}^nR_k=0\Bigr\},
\]
and let $\cP_r(a,b)$ be its Zariski closure in $K^r\otimes\Hom(M_0,M_1)$. The slices of $\sum_ka_k\otimes R_k$ are $\sum_k(a_k)_iR_k$.

\begin{lemma}[zero-sum dilation]\label{A:lem:dilation}
Let $K$ be any field and let $R_1,\dots,R_n\in\Hom(M_0,M_1)$ have rank at most one with $\sum_kR_k=0$. Then there are $w_1,\dots,w_n\in\cO^n=M\otimes\cO$, $z_1,\dots,z_n\in M^*\otimes\cO$ (with $\cO=K[[s]]$) and $0\ne\sigma\in s\cO$ such that
\[
z_i(w_j)=\sigma\delta_{ij}\quad\text{and}\quad w_kz_k^{\mathsf T}\equiv\iota(R_k)\pmod s .
\]
The matrix $W$ with columns $w_k$ is invertible over $F=K((s))$, and $w_kz_k^{\mathsf T}=\sigma\,WE_{kk}W^{-1}$.
\end{lemma}

\begin{proof}
Write $R_k=\gamma_k\beta_k^{\mathsf T}$ with $\beta_k\in M_0^*=K^a$, $\gamma_k\in M_1=K^b$ (both zero if $R_k=0$), and let $B\in K^{a\times n}$, $\Gamma\in K^{b\times n}$ have columns $\beta_k$, $\gamma_k$. As in the proof of Proposition~\ref{prop:degree2}, $\Gamma B^{\mathsf T}=0$, and there are $X\subseteq K^n$ of dimension $a$ and $Y=X^\perp$ of dimension $b$ with $\operatorname{row}B\subseteq X$ and $\operatorname{row}\Gamma\subseteq Y$ (now $\dim\operatorname{row}B\le a$ and $\dim(\operatorname{row}\Gamma)^\perp\ge a$). Let $H\in K^{a\times n}$ and $G\in K^{b\times n}$ have rows forming bases of $X$ and $Y$, and put $B_s=B+sH$, $\Gamma_s=\Gamma+sG$. The rows of $B_s$ lie in $X\otimes K(s)$; choosing $a$ columns $J$ with $\det H_J\ne0$, the minor $\det(B+sH)_J$ is a polynomial in $s$ of degree $a$ with leading coefficient $\det H_J$, so $B_s$ has rank $a$ over $K(s)$ and row space $X\otimes K(s)$. Likewise $\Gamma_s$ has rank $b$ and row space $Y\otimes K(s)$. Let $P$ be a projection of $K^n$ onto $X$; the rows of $I-P$ lie in $Y$. Let $L\in K(s)^{a\times n}$ be a left inverse of $B_s^{\mathsf T}$ and $R'\in K(s)^{n\times b}$ a right inverse of $\Gamma_s$. As before $B_s^{\mathsf T}(LP)+((I-P)R')\Gamma_s=P+(I-P)=I_n$. Let $x_j$ be the columns of $LP$ and $q_i$ the rows of $(I-P)R'$, let $\beta^{(s)}_k,\gamma^{(s)}_k$ be the columns of $B_s,\Gamma_s$, and let $m$ exceed the pole orders at $s=0$ of all entries of $LP$ and $(I-P)R'$. Put $\sigma=s^m$ and
\[
w_k=(\sigma x_k,\gamma_k^{(s)}),\qquad z_k=(\beta_k^{(s)},\sigma q_k).
\]
All entries lie in $\cO$, $\sigma x_k$ and $\sigma q_k$ vanish modulo $s$, and $z_i(w_j)=\sigma(\beta_i^{(s)}(x_j)+q_i(\gamma_j^{(s)}))=\sigma\delta_{ij}$. The block computation in the proof of Proposition~\ref{prop:degree2} gives $w_kz_k^{\mathsf T}\equiv\iota(\gamma_k\beta_k^{\mathsf T})=\iota(R_k)$. Finally $Z^{\mathsf T}W=\sigma I$ gives $W^{-1}=\sigma^{-1}Z^{\mathsf T}$, so $\sigma WE_{kk}W^{-1}=w_kz_k^{\mathsf T}$.
\end{proof}

\begin{theorem}[zero-sum criterion]\label{thm:zerosum}
Let $K$ be algebraically closed, $a,b,r\ge1$, $n=a+b$ and $\tau\in K^r\otimes\Hom(M_0,M_1)$. Then the square-zero module $M(\tau)$ is principal, that is $\iota(\tau)\in Z_{r,n}$, if and only if $\tau\in\cP_r(a,b)$.
\end{theorem}

\begin{proof}
($\Leftarrow$) Let $\tau=\sum_{k=1}^na_k\otimes R_k\in\cQ_r(a,b)$ and take $w_k,z_k,\sigma,W$ from Lemma~\ref{A:lem:dilation}. The operators
\[
X_i(s)=\sum_{k=1}^n(a_k)_i\,w_kz_k^{\mathsf T}=W\,\Diag\bigl(\sigma(a_1)_i,\dots,\sigma(a_n)_i\bigr)\,W^{-1},\qquad1\le i\le r,
\]
have entries in $\cO$, reduce to $\sum_k(a_k)_i\iota(R_k)=\iota(\tau_i)$, and are simultaneously diagonalised by $W\in\GL_n(F)$. By Corollary~\ref{A:cor:principal-curve}, $\iota(\tau)\in Z_{r,n}$. Thus $\cQ_r(a,b)$ is contained in $\{\tau:\iota(\tau)\in Z_{r,n}\}$, which is closed as the preimage of $Z_{r,n}$ under the linear map $\tau\mapsto\iota(\tau)$; hence so is $\cP_r(a,b)$.

($\Rightarrow$) Let $\Phi:\End(M)^r\to\Hom(M_0,M_1)^r=K^r\otimes\Hom(M_0,M_1)$ apply $\kappa$ to each entry. If $(X_i)$ is simultaneously diagonalisable, $X_i=g\,\Diag(\lambda_{i1},\dots,\lambda_{in})\,g^{-1}$, put $\varpi_k=gE_{kk}g^{-1}$, rank-one idempotents with $\sum_k\varpi_k=\mathrm{Id}_M$. Then $\kappa(X_i)=\sum_k\lambda_{ik}\kappa(\varpi_k)$, each $\kappa(\varpi_k)$ has rank at most one, and $\sum_k\kappa(\varpi_k)=\kappa(\mathrm{Id}_M)=0$, so $\Phi(X)=\sum_k(\lambda_{ik})_i\otimes\kappa(\varpi_k)\in\cQ_r(a,b)$. Since $\Phi$ is linear, hence continuous, $\Phi(Z_{r,n})\subseteq\cP_r(a,b)$, and $\Phi(\iota(\tau))=\tau$.
\end{proof}

No conciseness or independence is needed, and the proof of ($\Rightarrow$) works over any algebraically closed field without curve selection.

\begin{corollary}\label{A:cor:zerosum}
Let $K$ be algebraically closed and $\tau\in K^r\otimes\Hom(M_0,M_1)$, regarded as a tensor in $K^r\otimes M_0^*\otimes M_1$ with border rank $\bR(\tau)$ defined as in \S\ref{A:ssec:border}.
\begin{enumerate}
\item If $\bR(\tau)\le\max(a,b)$, then $M(\tau)$ is principal.
\item If $M(\tau)$ is principal, then $\bR(\tau)\le n-1$ and $\dim U_0\le n-1$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) Let $\rho=\bR(\tau)$ and let $\tau'=\sum_{k=1}^\rho a_k\otimes R_k$ with $\rk R_k\le1$ be any tensor of rank at most $\rho$. The matrix $-\sum_kR_k$ has rank at most $\min(a,b)$, so it is a sum of at most $\min(a,b)$ matrices $R'_j$ of rank at most one. Appending the $R'_j$ with coefficient vectors $0$, and then zero matrices, gives exactly $n=a+b\ge\rho+\min(a,b)$ terms with zero sum; so $\tau'\in\cQ_r(a,b)$. Tensors of rank at most $\rho$ are dense in those of border rank at most $\rho$, so $\tau\in\cP_r(a,b)$; apply Theorem~\ref{thm:zerosum}.
(2) An element $\sum_{k=1}^na_k\otimes R_k$ of $\cQ_r(a,b)$ equals $\sum_{k=1}^{n-1}(a_k-a_n)\otimes R_k$, so it has rank at most $n-1$ and its slices span a space of dimension at most $n-1$. Both conditions are closed, so they hold on $\cP_r(a,b)$; apply Theorem~\ref{thm:zerosum}.
\end{proof}

In minimal format with independent concise $\tau$, Theorem~\ref{thm:zerosum}, \eqref{A:eq:Ttau-principal} and Theorem~\ref{thm:criterion} together say that $\tau\in\cP_r(a,b)$ if and only if $U_0$ is in the closure of $\cC_{r+1}$; Corollary~\ref{A:cor:zerosum}(2) then gives the necessary condition $\bR(\tau)\le r$ for $T_\tau\in V_{r+1}$. The collision lemma of \S\ref{sec:collision} shows that this necessary condition is far from sufficient. Corollary~\ref{A:cor:zerosum}(1) also shows that principality depends on the format and not only on the slice space: adding zero coordinates to $M_0$ enlarges $\max(a,b)$ until (1) applies. Example~\ref{A:ex:M2} shows the dependence already between the formats $(2,2)$ and $(3,2)$, where principality in the larger format comes from a circuit rather than from (1).

\subsection{A rank-sum inequality and its two faces}\label{A:ssec:ranksum}

Let $K$ be any field and let $\tau\in K^r\otimes\Hom(M_0,M_1)$ be concise in the strong sense that its slices $\tau_u$ ($u\in K^r$) depend injectively on $u$, have no common kernel in $M_0$, and have images spanning $M_1$ (so here $N_0=a$, $N_1=b$). The tensor $\tau$ can be cut along $K^r$ or along $M_0$, and each cut yields a lower bound on a sum of ranks.

\begin{proposition}[rank-sum inequality]\label{A:prop:ranksum}
\begin{enumerate}
\item ($U$-face) Let $S_1,\dots,S_r$ be a basis of $U_0$ and $S_0=-\sum_{k\ge1}S_k$. Then $\sum_{k=0}^r\rk S_k\ge a+b$, with equality if and only if the map $\Psi:\bigoplus_{k=0}^rM_0/\ker S_k\to M_1$, $(v_k)\mapsto\sum_k\overline{S}_k(v_k)$, has kernel exactly the image of the diagonal map $\Delta:M_0\to\bigoplus_kM_0/\ker S_k$.
\item ($M_0$-face) Let $\xi_1,\dots,\xi_a$ be a basis of $M_0$, $R_i=\tau(\cdot,\xi_i)\in\Hom(K^r,M_1)$, $u\mapsto\tau_u\xi_i$, and $R_0=-\sum_{i\ge1}R_i$. Then $\sum_{i=0}^a\rk R_i\ge r+b$, with equality if and only if the analogous map $\bigoplus_iK^r/\ker R_i\to M_1$ has kernel exactly the image of the diagonal map from $K^r$. In that case $M_1\cong\bigl(\bigoplus_{i=0}^aK^r/\ker R_i\bigr)/\Delta(K^r)$ and $\tau_u\xi_i$ is the class of $u\bmod\ker R_i$ placed in slot $i$.
\item In minimal format, $a+b=r+1$, the space $U_0$ belongs to $\cC_{r+1}(K)$ if and only if equality holds in (1) for some basis of $U_0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Put $V_k=M_0/\ker S_k$, of dimension $\rk S_k$. The map $\Psi$ is onto, because already $\sum_{k\ge1}\im S_k=\sum_j\im\tau_j=M_1$. The map $\Delta$ is injective, because $\bigcap_k\ker S_k\subseteq\bigcap_{k\ge1}\ker S_k=\bigcap_j\ker\tau_j=0$. And $\Psi\circ\Delta=\sum_{k=0}^rS_k=0$. Hence $\dim\ker\Psi=\sum_k\rk S_k-b\ge\dim M_0=a$, with equality if and only if $\ker\Psi=\Delta(M_0)$.
(2) The same argument with $V_i=K^r/\ker R_i$: $\Psi$ is onto because $\sum_i\im R_i$ contains every $\tau_u\xi$, $\Delta$ is injective because $u\in\bigcap_i\ker R_i$ means $\tau_u=0$, and $\Psi\circ\Delta=\sum_iR_i=0$. In the equality case $\Psi$ induces the stated isomorphism, and $\tau_u\xi_i=R_i(u)=\Psi(u\bmod\ker R_i\text{ in slot }i)$.
(3) In minimal format the bound in (1) is $r+1$. Each $S_k$ is nonzero: $S_1,\dots,S_r$ are basis vectors and $S_0=-\sum S_k\ne0$ by independence. So equality holds if and only if every $S_k$ has rank one. In that case $S_0,\dots,S_r$ are $r+1$ rank-one matrices spanning $U_0$ with the relation $\sum_kS_k=0$ of full support, which is the only relation up to scale because $S_1,\dots,S_r$ are independent; so they form a circuit. Conversely a circuit rescaled to $\sum_kR_k=0$ gives the basis $S_k=R_k$ ($k\ge1$) with $S_0=R_0$ and rank sum $r+1$.
\end{proof}

Thus the circuit condition of Theorem~\ref{thm:criterion} is exactly the equality case of the $U$-face. The $M_0$-face is the condition behind the smoothability results of \S\ref{sec:hilbert} (Theorem~\ref{thm:S}); its equality case gives the normal form used there to build the counterexamples.

\subsection{Examples}\label{A:ssec:examples}

\begin{example}[$r=1$]\label{A:ex:r1}
Let $a=b=1$, $\tau_1=(1)$, so $T_\tau=e_0\otimes\mathrm{Id}_2+e_1\otimes E_{21}$ in $K^2\otimes K^2\otimes K^2$. Here $U_0=K$ is spanned by the circuit $R_0=(1)$, $R_1=(-1)$, with $\gamma_0=\beta_0=\beta_1=1$, $\gamma_1=-1$. In the proof of Proposition~\ref{prop:degree2}, $X=K(1,1)^{\mathsf T}$, $Y=X^\perp=K(1,-1)^{\mathsf T}$, and we may take $P=\begin{pmatrix}1&0\\1&0\end{pmatrix}$ (a projection onto $X$ in every characteristic), $\Phi^+=(1\ 0)$, $\Psi^+=(1\ 0)^{\mathsf T}$. Then $x_0=1$, $x_1=0$, $q_0=0$, $q_1=-1$, and
\[
w_0=(s^2,1),\ z_0=(1,0),\qquad w_1=(0,-1),\ z_1=(1,-s^2),\qquad w_0z_0^{\mathsf T}+w_1z_1^{\mathsf T}=s^2I .
\]
With $\tau_1=-R_1$, $c_0=e_0$, $c_1=e_0-s^2e_1$, one finds
\[
e_0\otimes w_0\otimes z_0+(e_0-s^2e_1)\otimes w_1\otimes z_1=s^2T_\tau-s^4\,e_1\otimes m_2\otimes m_2^* ,
\]
an approximation of degree two valid over every field, including $\FF_2$. Degree one is also possible here: $T_\tau$ is the $W$-state up to $\GL_2^3$ (its slice pencil $s\,\mathrm{Id}+tE_{21}$ has a double eigenvalue and is not diagonalisable), and $(m_1+\eps m_2)^{\otimes3}-m_1^{\otimes3}=\eps W+O(\eps^2)$ for $W=m_1\otimes m_1\otimes m_2+m_1\otimes m_2\otimes m_1+m_2\otimes m_1\otimes m_1$.
\end{example}

\begin{example}[one-dimensional side]\label{A:ex:N0one}
If $N_0=1$, conciseness forces $U_0=\Hom(K,K^{N_1})\cong K^{N_1}$ and $r=N_1$, and the columns $e_1,\dots,e_r,-(e_1+\dots+e_r)$ form a circuit. So $\bR_K(T_\tau)=n$ with approximation degree at most two over every field. The case $N_1=1$ is the same after transposition. Thus every square-zero tuple in minimal format with $\min(N_0,N_1)=1$ is principal.
\end{example}

\begin{example}[the full $2\times2$ matrix space]\label{A:ex:M2}
Let $\tau=(E_{11},E_{12},E_{21},E_{22})$, so $U_0=\Hom(K^2,K^2)$, $r=4$, $N_0=N_1=2$.
\begin{itemize}
\item In minimal format, $(a,b)=(3,2)$ or $(2,3)$ and $n=5$: the five rank-one matrices $E_{11},E_{12},E_{21},E_{22}$ and $-J$, $J=\begin{pmatrix}1&1\\1&1\end{pmatrix}$, have zero sum and any four of them are independent, so $U_0\in\cC_5(K)$ and $\bR_K(T_\tau)=5$ with approximation degree at most two over every field.
\item In the format $(a,b)=(2,2)$, $n=4$, the slice space has dimension $4>n-1$, so $M(\tau)$ is not principal by Corollary~\ref{A:cor:zerosum}(2). This is the square-zero quadruple of \cite[Ex.~6.1]{JS21}; Jelisiejew and \v Sivic note there that its non-principality was already known to Guralnick (\cite[p.~72]{Gur92}, as cited there).
\end{itemize}
The two items concern the same slices; the first module is the second plus a one-dimensional summand on which all $y_k$ act by zero. So principality is not inherited by direct summands, and a reduction to principality must fix the format exactly; the minimal format $a+b=r+1$ is the one in which Theorem~\ref{thm:criterion} applies.
\end{example}

% Section 4 (writer A): the collision lemma
\section{The collision lemma}\label{sec:collision}

\providecommand{\Kb}{\overline{K}}
\providecommand{\Diag}{\mathrm{Diag}}

Theorem~\ref{thm:criterion} reduces minimal border rank of $T_\tau$ to a closure question about circuit spans. This section gives the tool that answers it negatively on all our no-instances: a circuit cannot degenerate onto a slice space whose rank-one locus consists of too few reduced points. The argument is the circuit analogue of the collision lemma for bases of rank-one matrices in \cite[Lemmas~6.2 and~6.4]{Gan26a}: two members of the family that collide in the limit produce a tangent vector. Here the family has $r+1$ members instead of $r$, and the threshold changes accordingly. Throughout, $K$ is algebraically closed of arbitrary characteristic, and Convention~\ref{A:conv:sec3} is in force; $N=N_1N_0$.

\subsection{The rank-one scheme of a slice space}\label{A:ssec:rankone-scheme}

Let $\Seg\subseteq\PP(\Hom(K^{N_0},K^{N_1}))=\PP^{N-1}$ be the projective scheme defined by the $2\times2$ minors, and let $\widehat{\Seg}\subseteq K^N$ be the affine cone, the matrices of rank at most one. For a subspace $U\subseteq\Hom(K^{N_0},K^{N_1})$ let
\[
\Sigma(U)=\PP(U)\cap\Seg ,
\]
the projective scheme defined by the linear forms vanishing on $U$ together with the $2\times2$ minors. Its $K$-points are the lines spanned by rank-one matrices in $U$.

\begin{lemma}[tangent spaces]\label{A:lem:tangent}
Let $P=xy^{\mathsf T}$ be a rank-one matrix over $K$. In every characteristic:
\begin{enumerate}
\item the Zariski tangent space at $P$ of the affine scheme defined by the $2\times2$ minors is
\[
\widehat T_P=\{\,uy^{\mathsf T}+xv^{\mathsf T}:\ u\in K^{N_1},\ v\in K^{N_0}\,\},
\]
of dimension $N_0+N_1-1$;
\item for a subspace $U\ni P$, the Zariski tangent space of $\Sigma(U)$ at $[P]$ is $(U\cap\widehat T_P)/KP$;
\item $[P]$ is a reduced isolated point of $\Sigma(U)$ (its local ring is $K$) if and only if $U\cap\widehat T_P=KP$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The group $\GL_{N_1}\times\GL_{N_0}$ acts on matrices by $Q\mapsto gQh^{-1}$, preserving the ideal of $2\times2$ minors and the right-hand side, so we may assume $P=E_{11}$. The differential at $E_{11}$ of the minor $Q_{ik}Q_{jl}-Q_{il}Q_{jk}$ ($i<j$, $k<l$) is $u\mapsto u_{ik}\delta_{jl}^{11}+\delta_{ik}^{11}u_{jl}-u_{il}\delta_{jk}^{11}-\delta_{il}^{11}u_{jk}$, where $\delta^{11}_{pq}$ is $1$ if $(p,q)=(1,1)$ and $0$ otherwise. It is nonzero only if $i=1$ and $k=1$, in which case it is $u\mapsto u_{jl}$ with $j,l\ge2$. So the tangent space is $\{u:\ u_{jl}=0\text{ for all }j,l\ge2\}$, the matrices supported on the first row and first column, which is $\{ue_1^{\mathsf T}+e_1v^{\mathsf T}\}$.
(2) The tangent space at $[P]$ of a projective scheme defined by a homogeneous ideal $I$ is the space of $u$ with $dg_P(u)=0$ for all $g\in I$, modulo $KP$. It suffices to take $g$ among generators, since $d(\sum h_ig_i)_P=\sum h_i(P)\,(dg_i)_P$ when all $g_i(P)=0$. For a linear form $\ell$ vanishing on $U$, $d\ell_P=\ell$; the common kernel of these is $U$. The minors contribute $\widehat T_P$ by (1).
(3) If the tangent space is zero then the maximal ideal $\mathfrak m$ of the local ring satisfies $\mathfrak m=\mathfrak m^2$, so $\mathfrak m=0$ by Nakayama's lemma and the local ring is $K$; the point is then isolated and reduced. The converse is clear.
\end{proof}

\subsection{The lemma}\label{A:ssec:collision-lemma}

\begin{lemma}[collision lemma]\label{lem:collision}
Let $K$ be algebraically closed of any characteristic, assume Convention~\ref{A:conv:sec3}, and let $r\ge2$. Suppose that $\Sigma(U_0)$ has at most $r$ points and that each of them is reduced, that is $U_0\cap\widehat T_P=KP$ for every rank-one $P\in U_0$. Then $T_\tau\notin V_n$; equivalently $U_0\notin\overline{\cC_{r+1}(K)}$, and the commuting tuple $\iota(\tau)$ is not principal.
\end{lemma}

By Lemma~\ref{A:lem:tangent}(3) the hypothesis says exactly that $\Sigma(U_0)$ is a finite reduced scheme with at most $r$ points. It includes the case $\Sigma(U_0)=\emptyset$. The lemma is a consequence of the following separation statement.

\begin{proposition}[limits of circuits separate at reduced points]\label{A:prop:separation}
Let $K$ be algebraically closed, assume Convention~\ref{A:conv:sec3} with $r\ge2$, and let $R_0,\dots,R_r$ be a circuit over $F=K((\eps))$ whose span $S$ specialises to $U_0$. Scale each $R_k$ by a power of $\eps$ so that it is primitive (entries in $\cO$, not all in $\eps\cO$), and let $P_k=R_k(0)$. Then each $P_k$ is a rank-one element of $U_0$, and for every rank-one $P\in U_0$ with $U_0\cap\widehat T_P=KP$ there is at most one $k$ with $[P_k]=[P]$.
\end{proposition}

\begin{proof}
Each $R_k$ lies in $S\cap\cO^N=\Lambda_S$, so $P_k\in\Lambda_S(0)=U_0$. It is nonzero by primitivity, and its $2\times2$ minors vanish because they are reductions of those of $R_k$. So $P_k$ has rank one.

Suppose $[P_k]=[P_l]=[P]$ with $k\ne l$. Choose a position $(\alpha,\beta)$ with $P[\alpha,\beta]\ne0$. Then $R_k[\alpha,\beta]$ and $R_l[\alpha,\beta]$ are units of $\cO$, and after dividing $R_k$ and $R_l$ by them (which keeps them primitive in $\Lambda_S$) both have entry $1$ at $(\alpha,\beta)$ and the same reduction, which we again call $P$, now with $P[\alpha,\beta]=1$. A rank-one matrix $R$ with $R[\alpha,\beta]=1$ factors as $R=xy^{\mathsf T}$ with $x=Re_\beta$ its column $\beta$ and $y^{\mathsf T}=e_\alpha^{\mathsf T}R$ its row $\alpha$; thus $R_k=x_ky_k^{\mathsf T}$ and $R_l=x_ly_l^{\mathsf T}$ with $x_k,y_k,x_l,y_l$ over $\cO$, $(x_k)_\alpha=(x_l)_\alpha=(y_k)_\beta=(y_l)_\beta=1$, and $x_k(0)=x_l(0)=:\bar x$, $y_k(0)=y_l(0)=:\bar y$, $P=\bar x\bar y^{\mathsf T}$.

Since $r\ge2$, any two members of a circuit are independent, so
\[
D=R_l-R_k=\delta x\,y_l^{\mathsf T}+x_k\,\delta y^{\mathsf T}\ne0,\qquad\delta x=x_l-x_k,\ \ \delta y=y_l-y_k .
\]
Hence $\delta x,\delta y$ are not both zero. Let $v$ be the least valuation of their entries and put $\delta x'=\eps^{-v}\delta x$, $\delta y'=\eps^{-v}\delta y$, which have entries in $\cO$, not all in $\eps\cO$. Then $\eps^{-v}D\in S\cap\cO^N=\Lambda_S$, so its reduction
\[
u=\overline{\delta x'}\,\bar y^{\mathsf T}+\bar x\,\overline{\delta y'}^{\mathsf T}
\]
lies in $U_0$, and it lies in $\widehat T_P$ by Lemma~\ref{A:lem:tangent}(1). Since $(\delta x)_\alpha=0$ and $(\delta y)_\beta=0$, we get $ue_\beta=\overline{\delta x'}$ and $e_\alpha^{\mathsf T}u=\overline{\delta y'}^{\mathsf T}$, which are not both zero; so $u\ne0$. Moreover $u[\alpha,\beta]=0\ne1=P[\alpha,\beta]$, so $u\notin KP$. This contradicts $U_0\cap\widehat T_P=KP$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:collision}]
If $T_\tau\in V_n$, then $\bR_K(T_\tau)=n$ by Proposition~\ref{A:prop:alg-geo}, and Theorem~\ref{A:thm:necessity} gives a circuit $R_0,\dots,R_r$ over $F$ whose span specialises to $U_0$. By Proposition~\ref{A:prop:separation} the $r+1$ points $[P_k]$ lie in $\Sigma(U_0)$ and are pairwise distinct, since every point of $\Sigma(U_0)$ is reduced. This contradicts $|\Sigma(U_0)|\le r$. The two equivalent formulations are Theorem~\ref{thm:criterion}.
\end{proof}

\begin{remark}\label{A:rem:r1}
The hypothesis $r\ge2$ is necessary. For $r=1$, $a=b=1$, $\tau_1=(1)$, the scheme $\Sigma(U_0)$ is a single reduced point, but $T_\tau\in V_2$ (Example~\ref{A:ex:r1}): the two members $(1)$ and $(-1)$ of the circuit are proportional, and their collision produces no tangent vector.
\end{remark}

\begin{remark}\label{A:rem:collision-history}
Over $\CC$ the same conclusion can be obtained with Euclidean limits: normalise the circuit members to unit length, pass to convergent subsequences, and take the normalised difference of two colliding members, which converges to a unit tangent vector at the common limit. The valuative proof above avoids compactness and works in every characteristic, including $2$; this matters for the finite-field results of \S\ref{sec:hardness}. In \cite[Ch.~6]{Gan26a} the analogous argument is applied to $r$-dimensional spaces spanned by $r$ rank-one matrices, where a reduced section with fewer than $r$ points excludes border rank $r$. For circuits the count is $r+1$, and Example~\ref{A:ex:threshold} below shows that the difference matters.
\end{remark}

\subsection{Consequences}\label{A:ssec:collision-consequences}

\begin{corollary}[no-instances need only the rank-one geometry]\label{A:cor:no-instances}
Let $K'$ be any field, $\tau$ square-zero data over $K'$ as in Convention~\ref{A:conv:sec3} with $r\ge2$, and suppose that over $\overline{K'}$ the scheme $\Sigma(U_0)$ is finite and reduced with at most $r$ points. Then $\bR_{K'}(T_\tau)>n$, and $T_\tau\notin V_n(\Omega)$ for every algebraically closed field $\Omega\supseteq K'$.
\end{corollary}

\begin{proof}
A finite reduced scheme over $\overline{K'}$ stays finite and reduced, with the same number of points, after base change to any algebraically closed $\Omega\supseteq\overline{K'}$, and conciseness and independence are rank conditions. So Lemma~\ref{lem:collision} applies over $\Omega$, and $\bR_{K'}(T_\tau)\ge\bR_{\overline{K'}}(T_\tau)>n$ by Proposition~\ref{A:prop:alg-geo}.
\end{proof}

In particular, for a no-instance of the hardness reductions of \S\ref{sec:hardness}, the conclusion $T_\tau\notin V_n$ follows from the rank-one geometry of $U_0$ alone; no Hilbert-function computation on the ideal of minors is needed for a single tensor.

\begin{corollary}\label{A:cor:counting}
Let $r\ge2$ and suppose $T_\tau\in V_n$. Write $\Sigma(U_0)=\Sigma_{\mathrm{red}}\sqcup\Sigma'$, where $\Sigma_{\mathrm{red}}$ is the set of isolated reduced points and $\Sigma'$ the rest. Then $\Sigma(U_0)\ne\emptyset$, and if $\Sigma'$ is empty then $|\Sigma(U_0)|\ge r+1$. More generally, at least $r+1-|\Sigma_{\mathrm{red}}|$ of the limit points $[P_k]$ of any circuit degenerating to $U_0$ lie in $\Sigma'$.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{A:prop:separation} to a circuit given by Theorem~\ref{A:thm:necessity}: the $r+1$ points $[P_k]$ lie in $\Sigma(U_0)$, and at most one of them sits at each point of $\Sigma_{\mathrm{red}}$.
\end{proof}

\begin{remark}\label{A:rem:no-span}
Lemma~\ref{lem:collision} is a one-sided test, and we claim no converse. If $\Sigma(U_0)$ contains $r+1$ points spanning $U_0$ that form a circuit, then $U_0\in\cC_{r+1}(K)$ and Proposition~\ref{prop:degree2} applies; but we do not know whether a finite reduced $\Sigma(U_0)$ with at least $r+1$ points forces $U_0\in\overline{\cC_{r+1}(K)}$ in general, and the proof of Proposition~\ref{A:prop:separation} does not show that the limit points $P_k$ of a degenerating circuit span $U_0$. The one-sided test is exactly what the no-direction of a reduction needs.
\end{remark}

\begin{example}[the threshold test is strictly weaker]\label{A:ex:threshold}
By Corollary~\ref{A:cor:zerosum}(2), $T_\tau\in V_n$ implies $\bR(\tau)\le r$. The converse fails: if $U_0$ is spanned by $r$ rank-one matrices, then $\tau$ has rank $r$, but if these are the only rank-one points of $U_0$ and each is reduced, then $T_\tau\notin V_n$ by Lemma~\ref{lem:collision}. The no-instances of \S\ref{sec:hardness} are of exactly this kind: their slice spaces are spanned by the rank-one matrices produced by the lift lemma (Lemma~\ref{lem:lift}), which are the only rank-one points and are reduced. So for the square-zero lift, minimal border rank of $T_\tau$ is a strictly finer invariant than border rank of $\tau$ at the flattening threshold.
\end{example}

\subsection{Orbit membership versus closure membership}\label{A:ssec:orbit}

The yes-instances of our reductions have border rank $n$ but rank larger than $n$. This is forced, as the following classical observation shows.

\begin{proposition}\label{A:prop:orbit}
Let $K$ be any field and $T\in K^n\otimes K^n\otimes K^n$ concise.
\begin{enumerate}
\item $\rk_{\Kb}(T)=n$ if and only if $T$ lies in the $\GL_n(\Kb)^3$-orbit of the unit tensor $U_n$, if and only if $T$ is $1_A$-generic and, for some (equivalently every) $\alpha$ with $T(\alpha)$ invertible, the operators $T(e_i^*)T(\alpha)^{-1}$ commute pairwise and are diagonalisable over $\Kb$.
\item For $K=\QQ$, this property is decidable in randomised polynomial time with one-sided error (the algorithm never accepts a tensor outside the orbit).
\end{enumerate}
\end{proposition}

\begin{proof}
(1) If $T=\sum_{j=1}^na_j\otimes b_j\otimes c_j$ is concise, each of the three families spans its space (a functional killing all $b_j$ lies in the kernel of $T_B$), so each family is a basis and $T$ is in the orbit of $U_n$. A tensor in the orbit, $T=(g_1,g_2,g_3)U_n$, has $T(\alpha)=g_2\Diag(g_1^{\mathsf T}\alpha)g_3^{\mathsf T}$, which is invertible for $\alpha$ off $n$ hyperplanes, and then $T(e_i^*)T(\alpha)^{-1}=g_2D_ig_2^{-1}$ with $D_i$ diagonal. Conversely, if the $X_i=T(e_i^*)T(\alpha)^{-1}$ commute and are diagonalisable over $\Kb$, they are simultaneously diagonalisable, $X_i=gD_ig^{-1}$, and $T=\sum_ie_i\otimes X_iT(\alpha)=\sum_{k=1}^n\bigl(\sum_i(D_i)_{kk}e_i\bigr)\otimes g_k\otimes\bigl(h_k^{\mathsf T}T(\alpha)\bigr)$, with $g_k$ the columns of $g$ and $h_k^{\mathsf T}$ the rows of $g^{-1}$, has rank at most $n$. Commutation and diagonalisability do not depend on $\alpha$, by the first part applied to the rank-$n$ tensor.
(2) Choose $\alpha$ with entries uniform in $\{1,\dots,2n\}$. If $T(\alpha)$ is singular, reject. Otherwise compute the $X_i$, test that they commute, and test that the minimal polynomial $\mu_i$ of each $X_i$ satisfies $\gcd(\mu_i,\mu_i')=1$, which over $\QQ$ is equivalent to diagonalisability over $\overline{\QQ}$. All of this takes polynomial time. If the tests pass, $T$ has rank $n$ by (1). If $T$ is in the orbit, then $\det T(\alpha)=\det g_2\det g_3\prod_j(g_1^{\mathsf T}\alpha)_j$ is a nonzero polynomial of degree $n$ in $\alpha$, so by the Schwartz--Zippel lemma it is nonzero with probability at least $1/2$, and then all tests pass.
\end{proof}

\begin{corollary}\label{A:cor:boundary}
No $T_\tau$ lies in the orbit of the unit tensor; if $T_\tau\in V_n$ then $T_\tau\in V_n\setminus\GL_n^3\cdot U_n$. More generally, any polynomial-time many-one reduction from a language $\mathcal L$ to the problem of deciding $T\in V_n$ for concise rational $T$ that maps yes-instances into the orbit of $U_n$ and no-instances outside $V_n$ shows $\mathcal L\in\mathrm{RP}$. Hence, unless $\NP\subseteq\mathrm{RP}$, no NP-hardness reduction for minimal border rank on concise rational tensors can place all its yes-instances in the orbit of $U_n$.
\end{corollary}

\begin{proof}
The first statement is Lemma~\ref{A:lem:Ttau}(4) (for $\rk_{\Kb}(T_\tau)=n$ would put $T_\tau$ in the orbit by Proposition~\ref{A:prop:orbit}). For the second, compose the reduction with the algorithm of Proposition~\ref{A:prop:orbit}(2), applied to the rational output: yes-instances are accepted with probability at least $1/2$ and no-instances, which are outside $V_n$ and hence outside the orbit, are always rejected.
\end{proof}

\subsection{Examples}\label{A:ssec:collision-examples}

\begin{example}[a space with no rank-one element]\label{A:ex:kronecker}
Let $N_0=N_1=4$, identify $K^4=K^2\otimes K^2$, and let
\[
U_0=\{A\otimes I_2+I_2\otimes B:\ A,B\in\End(K^2)\}\subseteq\End(K^4),
\]
of dimension $7$ (the kernel of $(A,B)\mapsto A\otimes I+I\otimes B$ is $\{(cI,-cI)\}$). Take $r=7$ and $a=b=4$, so $N_0+N_1=8=r+1$ and the format is minimal with $n=8$. Since $U_0\ni I_4$, it is concise. We claim that $U_0$ contains no matrix of rank one, in every characteristic. Indeed, $A\otimes I+I\otimes B$ has eigenvalues $\alpha_i+\beta_j$ ($i,j\in\{1,2\}$, with multiplicity), where $\alpha_i,\beta_j$ are the eigenvalues of $A,B$, as one sees by triangularising $A$ and $B$. A matrix of rank one has at most one nonzero eigenvalue counted with algebraic multiplicity. If three of the four sums vanish, so does the fourth, since $\alpha_2+\beta_2=(\alpha_2+\beta_1)+(\alpha_1+\beta_2)-(\alpha_1+\beta_1)$; then $\alpha_1=\alpha_2=-\beta_1=-\beta_2=:\lambda$, and $A\otimes I+I\otimes B=A'\otimes I+I\otimes B'$ with $A'=A-\lambda I$, $B'=B+\lambda I$ nilpotent. If $A'=0$ or $B'=0$, the rank is $2\rk B'$ or $2\rk A'$, which is even. If both are nonzero, they are conjugate to $E_{12}$, and $E_{12}\otimes I+I\otimes E_{12}$ maps $e_2\otimes e_2\mapsto e_1\otimes e_2+e_2\otimes e_1$, $e_1\otimes e_2\mapsto e_1\otimes e_1$, $e_2\otimes e_1\mapsto e_1\otimes e_1$, $e_1\otimes e_1\mapsto0$, so it has rank $2$. Hence $\Sigma(U_0)=\emptyset$, and Lemma~\ref{lem:collision} (or directly Proposition~\ref{A:prop:separation}, which requires a rank-one point of $U_0$) gives $T_\tau\notin V_8$ for every basis $\tau$ of $U_0$, over every algebraically closed field; by Corollary~\ref{A:cor:no-instances}, $\bR_K(T_\tau)>8$ over every field $K$.

By Lemma~\ref{A:lem:Ttau}(2), $E(T_\tau)$ is an $8$-dimensional commutative algebra closed under composition, so over $\CC$ this $T_\tau$ is a concise $1_A$-generic tensor in $\CC^8\otimes\CC^8\otimes\CC^8$ that satisfies the $A$-Strassen and $A$-End-closed equations and is 111-sharp \cite[Props.~1.2 and~3.2]{JLP23}, but does not have minimal border rank. This is consistent with \cite{JLP23}: for $1_*$-generic concise tensors the equations above characterise minimal border rank when $m\le6$ \cite[Thm.~1.4]{JLP23}, Jelisiejew, Landsberg and Pal note that this fails for $m=7$ \cite[\S1.1, after Thm.~1.6]{JLP23}, and their sufficiency results for $m\le13$ and $m\le7$ \cite[Prop.~1.5]{JLP23} concern $1$-generic and binding tensors, which $T_\tau$ is not (Lemma~\ref{A:lem:Ttau}(3)). Tensors of this kind are not new: \cite[Ex.~5.9]{JLP23} recalls a $1_A$-generic, End-closed commuting tuple of seven $7\times7$ matrices, from earlier work cited there, whose tensor is 111-sharp and not of minimal border rank. The point of the example is that the obstruction is visible from the rank-one locus of $U_0$ alone.
\end{example}

\begin{example}[generic slice spaces]\label{A:ex:generic}
Let $N_0=N_1=m$ and $2m-1\le r<m^2-2m+2$. The incidence variety $\{([P],U):\ [P]\in\Seg,\ P\in U\}\subseteq\Seg\times\Gr(r,m^2)$ has dimension $(2m-2)+(r-1)(m^2-r)$, which is less than $\dim\Gr(r,m^2)=r(m^2-r)$ because $2m-2<m^2-r$. So a general $r$-dimensional $U_0\subseteq\End(K^m)$ contains no rank-one matrix; it is also concise. In minimal format with $a=b=m$ (possible since $2m\le r+1$), Lemma~\ref{lem:collision} gives $T_\tau\notin V_{r+1}$. The range is nonempty for $m\ge4$; Example~\ref{A:ex:kronecker} is an explicit instance with $m=4$, $r=7$.
\end{example}

% Section 5 (writer B): the lift lemma
\section{The lift lemma}\label{sec:lift}

\providecommand{\tT}{\widehat{T}}
\providecommand{\diag}{\operatorname{diag}}

The hardness proofs of Section~\ref{sec:hardness} start from a matrix space $A$ given by a basis and must produce a slice space spanned by rank-one matrices, so that Proposition~\ref{prop:degree2} and Lemma~\ref{lem:collision} apply. This section constructs such a space explicitly. Every basis matrix of $A$ is replaced by $2\ell^2$ integer rank-one matrices whose signed sum is the basis matrix, and the new rank-one points are reduced, isolated and separated from those of $A$. The construction is characteristic-free and uses only integers.

Throughout this section $L$ is an arbitrary field. Matrices of size $p\times q$ are identified with $\Hom(L^q,L^p)$. A vector $x\in L^p$ is a column, and $x w^{\mathsf T}$ is the rank-at-most-one matrix with column factor $x$ and row factor $w$.

\subsection{Rank-one points and their tangent spaces}\label{B:ssec:simple}

Let $U\subseteq L^{p\times q}$ be a linear subspace. A \emph{rank-one point} of $U$ is a point $[P]\in\PP(U)$ with $\rk P=1$. For $P=uv^{\mathsf T}$ of rank one put
\[
\tT_P=\{\,xv^{\mathsf T}+uw^{\mathsf T}:\ x\in L^p,\ w\in L^q\,\},
\]
the affine tangent space at $P$ of the cone of matrices of rank at most one. It contains $P$ and does not depend on the factorisation of $P$.

\begin{definition}\label{B:def:simple}
A rank-one point $[P]$ of $U$ is \emph{simple} if $U\cap\tT_P=L\cdot P$.
\end{definition}

Let $\Sigma_U\subseteq\PP(U)$ be the closed subscheme cut out by the restrictions to $U$ of all two-rowed minors. We call it the \emph{rank-one scheme} of $U$. The next lemma relates Definition~\ref{B:def:simple} to it and records the chart description used below.

\begin{lemma}[compare Lemma~\ref{A:lem:tangent}]\label{B:lem:tangent}
Let $P=uv^{\mathsf T}\in U$ have rank one, and let $(\alpha,\beta)$ be a position with $P_{\alpha\beta}\ne0$.
\begin{enumerate}
\item $\tT_P$ is the common kernel of the differentials at $P$ of all two-rowed minors.
\item On the affine chart $\{X_{\alpha\beta}=1\}$ of $\PP(U)$, the scheme $\Sigma_U$ is isomorphic to the closed subscheme of the affine space $\{(x,w)\in L^p\times L^q:\ x_\alpha=w_\beta=1\}$ defined by the linear conditions $\lambda(xw^{\mathsf T})=0$ for $\lambda\in U^\perp$, via $(x,w)\mapsto[xw^{\mathsf T}]$.
\item The Zariski tangent space of $\Sigma_U$ at $[P]$ is $(U\cap\tT_P)/LP$. Hence $[P]$ is simple if and only if it is an isolated point of $\Sigma_U$ whose local ring is the field $L$; that is, a reduced isolated point.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $x,w$ the matrix $(u+tx)(v+tw)^{\mathsf T}=P+t(xv^{\mathsf T}+uw^{\mathsf T})+t^2xw^{\mathsf T}$ has rank at most one, so every minor $F$ satisfies $F(P+tX+t^2xw^{\mathsf T})=0$ with $X=xv^{\mathsf T}+uw^{\mathsf T}$, and the coefficient of $t$ gives $dF_P(X)=0$. Conversely, after changes of bases of $L^p$ and $L^q$ we may assume $P=E_{11}$. For $j,k\ge2$ the minor $F=X_{11}X_{jk}-X_{1k}X_{j1}$ has $dF_{E_{11}}(X)=X_{jk}$. So a matrix in the common kernel vanishes outside the first row and column, that is, lies in $\{xe_1^{\mathsf T}+e_1w^{\mathsf T}\}=\tT_{E_{11}}$.

(2) On the chart, the minors $X_{\alpha\beta}X_{\gamma\delta}-X_{\alpha\delta}X_{\gamma\beta}$ express every entry as $X_{\gamma\delta}=x_\gamma w_\delta$ with $x$ the column $\beta$ and $w$ the row $\alpha$; modulo these, every other minor is identically zero. So the chart of the scheme of all matrices of rank at most one is the affine space of pairs $(x,w)$ with $x_\alpha=w_\beta=1$, and $\Sigma_U$ is cut out in it by the linear equations of $U$.

(3) By (2) the scheme $\Sigma_U$ is the scheme-theoretic intersection of $\PP(U)$ with the Segre variety, whose tangent spaces at $[P]$ are $U/LP$ and $\tT_P/LP$; the tangent space of an intersection is the intersection of the tangent spaces. If it vanishes, the maximal ideal $\mathfrak m$ of the local ring satisfies $\mathfrak m=\mathfrak m^2$, hence $\mathfrak m=0$ by Nakayama's lemma, and conversely.
\end{proof}

Part (1) shows that simplicity is the condition called \emph{zero tangent} in \cite[\S6]{Gan26a}, and part (3) that it is reducedness and isolatedness of the point in $\Sigma_U$, the hypothesis of Lemma~\ref{lem:collision}.

\subsection{The incidence configuration}\label{B:ssec:config}

Fix an integer $\ell\ge3$ and write $\ZZ/\ell$ additively. The \emph{coordinates} are the $3\ell$ symbols $(g,x)$ with $g\in\{1,2,3\}$ (the \emph{group}) and $x\in\ZZ/\ell$. For $i,j\in\ZZ/\ell$ consider the $2\ell^2$ triples
\[
P_{ij}=\{(1,i),(2,j),(3,i+j)\},\qquad N_{ij}=\{(1,i),(2,j),(3,i+j+1)\}.
\]
They are pairwise distinct. Let $\mathcal F$ be the set of these triples, $y_f\in\ZZ^{3\ell}$ the indicator vector of $f\in\mathcal F$, $Y$ the $3\ell\times2\ell^2$ matrix with columns $y_f$, and $J$ the diagonal $2\ell^2\times2\ell^2$ matrix with $J_f=+1$ for $f=P_{ij}$ and $J_f=-1$ for $f=N_{ij}$. Each $y_f$ has exactly one entry $1$ in each group. Put
\[
S_\ell=\spn_L\{y_fy_f^{\mathsf T}:\ f\in\mathcal F\}\subseteq L^{3\ell\times3\ell}.
\]
A \emph{cross pair} is a pair of coordinates in different groups. Every cross pair lies in exactly one triple $P_{ij}$ and exactly one triple $N_{ij}$: the pair $\{(1,i),(2,j)\}$ lies in $P_{ij}$ and $N_{ij}$, the pair $\{(1,i),(3,k)\}$ in $P_{i,k-i}$ and $N_{i,k-i-1}$, and the pair $\{(2,j),(3,k)\}$ in $P_{k-j,j}$ and $N_{k-j-1,j}$.

\begin{lemma}[the configuration]\label{B:lem:config}
Over every field $L$:
\begin{enumerate}
\item $YJY^{\mathsf T}=0$, that is $\sum_fJ_f\,y_fy_f^{\mathsf T}=0$.
\item If $\sum_fc_f\,y_fy_f^{\mathsf T}=0$ with $c_f\in L$, then $c=\lambda J$ for some $\lambda\in L$. Hence $\dim S_\ell=2\ell^2-1$.
\item The rank-one points of $S_\ell$ are exactly the $2\ell^2$ points $[y_fy_f^{\mathsf T}]$.
\item Each of them is simple.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) An off-diagonal entry within a group is zero in every $y_fy_f^{\mathsf T}$. The entry at a cross pair receives $+1$ from its unique $P$-triple and $-1$ from its unique $N$-triple. The diagonal entry at $(1,i)$ receives $+1$ from the $\ell$ triples $P_{ij}$ and $-1$ from the $\ell$ triples $N_{ij}$, and likewise at $(2,j)$; at $(3,k)$ there are the $\ell$ triples $P_{i,k-i}$ and the $\ell$ triples $N_{i,k-i-1}$.

(2) Write $d(i,j)=c_{P_{ij}}$. The three cross pairs of $P_{ij}$ give $c_{N_{ij}}=-d(i,j)$, $d(i,j)+c_{N_{i,j-1}}=0$ and $d(i,j)+c_{N_{i-1,j}}=0$. Hence $d(i,j)=d(i,j-1)=d(i-1,j)$, so $d$ is constant on $(\ZZ/\ell)^2$ and $c=\lambda J$. Together with (1) this shows that the relation space is $LJ$.

(3) Let $X\in S_\ell$ have rank one. Every element of $S_\ell$ is symmetric, vanishes at off-diagonal positions within a group, and satisfies $\sigma_1X=\sigma_2X=\sigma_3X$, where $\sigma_g$ is the indicator row of group $g$ (because $\sigma_gy_f=1$ for all $f$). A symmetric matrix $uv^{\mathsf T}$ of rank one has $v\in Lu$, so $X=\mu zz^{\mathsf T}$ with $\mu\ne0$, $z\ne0$. The within-group zeros give $z_{(g,x)}z_{(g,x')}=0$ for $x\ne x'$, so $z$ has at most one nonzero entry in each group, and $\sigma_1z=\sigma_2z=\sigma_3z$ because $z\ne0$. These sums are nonzero, since otherwise $z=0$. Hence $z$ is a multiple of the indicator vector $y$ of a set $\{(1,a),(2,b),(3,c)\}$, and $yy^{\mathsf T}\in S_\ell$.

Suppose $c\notin\{a+b,a+b+1\}$, so that $y\ne y_f$ for all $f$, and write $yy^{\mathsf T}=\sum_fc_fy_fy_f^{\mathsf T}$. Let $\Gamma$ be the graph on $\mathcal F$ with one edge joining the $P$-triple and the $N$-triple of each cross pair. At every cross pair other than the three pairs contained in $\{(1,a),(2,b),(3,c)\}$ the entry of $yy^{\mathsf T}$ is zero, so $c_f+c_{f'}=0$ along every edge of $\Gamma$ except the three edges
\[
P_{ab}N_{ab},\qquad P_{a,c-a}N_{a,c-a-1},\qquad P_{c-b,b}N_{c-b-1,b}.
\]
We show that $\Gamma$ minus these edges is connected. Contract the edges $P_{ij}N_{ij}$ for $(i,j)\ne(a,b)$. Cell $(i,j)$ becomes one vertex, except that cell $(a,b)$ keeps its two vertices. The edge $P_{ij}N_{i,j-1}$ joins the cells $(i,j)$ and $(i,j-1)$, and the edge $P_{ij}N_{i-1,j}$ joins $(i,j)$ and $(i-1,j)$; so the contracted graph is the toroidal grid on $(\ZZ/\ell)^2$, with cell $(a,b)$ split. The removed edges are the horizontal edge between columns $c-a-1$ and $c-a$ in row $a$ and the vertical edge between rows $c-b-1$ and $c-b$ in column $b$. Since $c-a\notin\{b,b+1\}$ and $c-b\notin\{a,a+1\}$, neither removed edge touches cell $(a,b)$. Every row $i\ne a$ and every column $j\ne b$ is an intact cycle avoiding cell $(a,b)$, and row $i$ meets column $j$ in cell $(i,j)$; since every cell other than $(a,b)$ lies in such a row or column, these cells form one connected set. Finally $P_{ab}$ is joined to $N_{a,b-1}$ in cell $(a,b-1)$ and $N_{ab}$ to $P_{a,b+1}$ in cell $(a,b+1)$, and these edges are not removed because $b\ne c-a$ and $b+1\ne c-a$. Hence the coefficients alternate on all of $\mathcal F$, so $c=\lambda J$ and $yy^{\mathsf T}=\lambda YJY^{\mathsf T}=0$ by (1), a contradiction. So $y=y_f$ for some $f$.

(4) Let $y=y_f$ and $X=xy^{\mathsf T}+yw^{\mathsf T}\in S_\ell$. Symmetry gives $(x-w)y^{\mathsf T}=y(x-w)^{\mathsf T}$, so $x-w=\kappa y$ and $X=xy^{\mathsf T}+yx^{\mathsf T}-\kappa yy^{\mathsf T}$. Let $(g,x_g)$ be the coordinate of $f$ in group $g$. For $x'\ne x_g$ the within-group entry at $((g,x_g),(g,x'))$ of $X$ equals $x_{(g,x')}$, which must vanish. Hence $x=\sum_g\xi_ge_{(g,x_g)}$, and $\sigma_gX=\xi_gy^{\mathsf T}+x^{\mathsf T}-\kappa y^{\mathsf T}$. Equality of the three group sums gives $\xi_1=\xi_2=\xi_3$, so $x\in Ly$ and $X\in Lyy^{\mathsf T}$.
\end{proof}

The proof above uses only integer identities and the connectivity of a graph, so it is valid in every characteristic, including two.

\subsection{Dual rows}\label{B:ssec:rows}

For maps $\pi^+,\pi^-:\ZZ/\ell\to\ZZ/\ell$ let $D(\pi^+,\pi^-)\in\{0,1\}^{\mathcal F}$ be the row vector supported on $\{P_{x,\pi^+(x)}\}_x\cup\{N_{x,\pi^-(x)}\}_x$.

\begin{lemma}\label{B:lem:Dorth}
If $\pi^\pm$ and $x\mapsto x+\pi^\pm(x)$ are bijections of $\ZZ/\ell$, then $D(\pi^+,\pi^-)\,JY^{\mathsf T}=0$.
\end{lemma}

\begin{proof}
The entry at a coordinate counts the $P$-triples of the support containing it minus the $N$-triples containing it. Coordinate $(1,i)$ lies in $P_{i,\pi^+(i)}$ and $N_{i,\pi^-(i)}$ only. Coordinate $(2,j)$ lies in exactly one $P_{x,\pi^+(x)}$ and one $N_{x,\pi^-(x)}$ because $\pi^\pm$ are bijective. Coordinate $(3,k)$ lies in exactly one $P_{x,\pi^+(x)}$ ($x+\pi^+(x)=k$) and one $N_{x,\pi^-(x)}$ ($x+\pi^-(x)+1=k$) because $x\mapsto x+\pi^\pm(x)$ are bijective.
\end{proof}

\begin{lemma}[dual rows]\label{B:lem:rows}
Let $H\ge1$, let $p_0$ be a prime with $p_0\ge7$ and $p_0>2H$, and put $\ell=5p_0$. There are matrices $U,V\in\{0,1\}^{H\times\mathcal F}$, computable in time polynomial in $\ell$, such that over $\ZZ$
\[
UJY^{\mathsf T}=0,\qquad VJY^{\mathsf T}=0,\qquad UJV^{\mathsf T}=I_H,
\]
and the rows of $U$ have pairwise disjoint supports, as do the rows of $V$. In particular every column of $U$ and of $V$ has at most one nonzero entry.
\end{lemma}

\begin{proof}
Since $p_0\ne5$, the Chinese remainder theorem identifies $\ZZ/\ell$ with $\ZZ/p_0\times\ZZ/5$; write $x=(a,b)$. For $h\in\ZZ$ define
\[
\pi_h(a,b)=(a+h,\,b),\qquad \theta_h(a,b)=\begin{cases}(a+h,\,2b)&a=0,\\(a+h,\,b+1)&a\ne0.\end{cases}
\]
Both are bijections: the first coordinate is shifted, and for fixed $a$ the second coordinate is moved by a bijection of $\ZZ/5$. The same holds for $x+\pi_h(x)=(2a+h,2b)$ and for $x+\theta_h(x)$, which is $(2a+h,3b)$ if $a=0$ and $(2a+h,2b+1)$ if $a\ne0$, because $2$ is invertible modulo $p_0$ and $2,3$ are invertible modulo $5$. For $0\le h<H$ let $U_h=D(\pi_h,\pi_h)$ and $V_h=D(\theta_h,\pi_{h+H})$. Lemma~\ref{B:lem:Dorth} gives $UJY^{\mathsf T}=VJY^{\mathsf T}=0$.

The entry $U_iJV_j^{\mathsf T}$ is the number of common $P$-triples minus the number of common $N$-triples. A common $N$-triple needs $\pi_i(x)=\pi_{j+H}(x)$, that is $i\equiv j+H\pmod{p_0}$, impossible since $1\le j+H-i\le2H-1<p_0$. A common $P$-triple needs $\pi_i(x)=\theta_j(x)$. The first coordinates give $i\equiv j\pmod{p_0}$, so $i=j$ as $|i-j|<p_0$. Then for $a=0$ we need $b=2b$, so $b=0$, and for $a\ne0$ we need $b=b+1$, which is impossible. So there is exactly one common $P$-triple, $x=(0,0)$, when $i=j$, and none otherwise.

Two rows $U_i,U_j$ with $i\ne j$ share a triple only if $\pi_i(x)=\pi_j(x)$, which forces $i\equiv j\pmod{p_0}$. For $V_i,V_j$ the $N$-parts would need $i+H\equiv j+H$, and the $P$-parts $\theta_i(x)=\theta_j(x)$, whose first coordinates again force $i\equiv j$.
\end{proof}

A prime $p_0$ with $\max(7,2H+1)\le p_0\le2\max(7,2H+1)$ exists by Bertrand's postulate and is found by trial division in time polynomial in $H$.

\subsection{The lift}\label{B:ssec:lift}

Let $A\subseteq L^{p\times q}$ be a matrix space and $K_0\subseteq A$ a subspace with basis $M_1,\dots,M_s$. Suppose each $M_j$ is given with a factorisation
\[
M_j=L_jR_j^{\mathsf T},\qquad L_j\in L^{p\times H},\ R_j\in L^{q\times H}.
\]
(The factorisation $M_j=M_j\cdot I_q^{\mathsf T}$ with $H=q$ is always available.) Choose $p_0$ and $\ell=5p_0$ as in Lemma~\ref{B:lem:rows}, and the rows $U,V$ given there.

The \emph{lifted format} consists of matrices with rows indexed by the $p$ original rows and $s$ \emph{private blocks} of $3\ell$ rows, and columns indexed by the $q$ original columns and $s$ private blocks of $3\ell$ columns, the private blocks being indexed by the coordinates of \S\ref{B:ssec:config}. The \emph{original block} consists of the original rows and columns; $A$ is placed there. For a matrix $X$ in the lifted format and $t\le s$ we write $X_{oo}$ for its original block, $X_{tt}$ for its $t$-th private diagonal block, $X_{ot},X_{to}$ for the two mixed blocks between the original block and the private block $t$, and $X_{tt'}$ ($t\ne t'$) for the blocks between private blocks. For $j\le s$ and $f\in\mathcal F$ let $u_{j,f}$ be the column vector with original part $L_jUe_f$, private part $y_f$ in block $j$ and zero elsewhere, and let $v_{j,f}$ be the column vector with original part $R_jVe_f$, private part $y_f$ in block $j$ and zero elsewhere. Put
\[
B_{j,f}=u_{j,f}v_{j,f}^{\mathsf T},\qquad W=A+\spn\{B_{j,f}:\ j\le s,\ f\in\mathcal F\}.
\]

\begin{lemma}[lift lemma]\label{lem:lift}
In this situation the following hold over $L$ and over every extension field of $L$.
\begin{enumerate}
\item[(L1)] $\sum_fJ_fB_{j,f}=M_j$, placed in the original block, for every $j$.
\item[(L2)] The $2\ell^2s$ matrices $B_{j,f}$ are linearly independent, $\spn\{B_{j,f}\}$ meets the original block exactly in $K_0$, and $W$ meets it exactly in $A$. Hence $\dim W=\dim A+(2\ell^2-1)s$, and $W=\spn\{B_{j,f}\}$ if $K_0=A$.
\item[(L3)] The rank-one points of $W$ are the rank-one points of $A$ together with the $2\ell^2s$ pairwise distinct points $[B_{j,f}]$, and each $[B_{j,f}]$ is simple in $W$. For every rank-one $P\in A$ one has $W\cap\tT_P=A\cap\tT_P$; in particular a rank-one point of $A$ is simple in $W$ if and only if it is simple in $A$.
\item[(L4)] As schemes, $\Sigma_W$ is the disjoint union of $\Sigma_A$ and the reduced points $[B_{j,f}]$.
\item[(L5)] Every entry of $u_{j,f}$ is $0$, $1$ or an entry of $L_j$, and every entry of $v_{j,f}$ is $0$, $1$ or an entry of $R_j$. The vectors $u_{j,f}$ and $v_{j,f}$ depend linearly on $L_j$ and $R_j$ respectively, apart from the constant private part. If the $L_j,R_j$ have integer entries, all $B_{j,f}$ are integer matrices, (L1)--(L4) hold for their reductions modulo every prime (with $A,K_0$ replaced by the reductions, provided the reduced $M_j$ remain independent), and the construction takes time polynomial in $p,q,s,H$ and the bit size of the factors.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $C=\diag(c_f)_{f\in\mathcal F}$ for $c\in L^{\mathcal F}$. For one block $j$, the matrix $X^{(j)}(c)=\sum_fc_fB_{j,f}$ has blocks
\[
X^{(j)}_{oo}=L_jUCV^{\mathsf T}R_j^{\mathsf T},\quad X^{(j)}_{oj}=L_jUCY^{\mathsf T},\quad X^{(j)}_{jo}=YCV^{\mathsf T}R_j^{\mathsf T},\quad X^{(j)}_{jj}=YCY^{\mathsf T},
\]
and all its other blocks vanish. Two consequences are used repeatedly.

\emph{(a)} For $c=J$, Lemma~\ref{B:lem:rows} and Lemma~\ref{B:lem:config}(1) give $X^{(j)}(J)=M_j$ in the original block and zero elsewhere; this is (L1).

\emph{(b)} The map $c\mapsto X^{(j)}_{jj}=YCY^{\mathsf T}$ has kernel $LJ$ by Lemma~\ref{B:lem:config}(2), and the mixed blocks vanish at $c=J$ by (a). Hence there are linear maps $\phi_j,\psi_j$ with $X^{(j)}_{oj}=\phi_j(X^{(j)}_{jj})$ and $X^{(j)}_{jo}=\psi_j(X^{(j)}_{jj})$ for all $c$. Every element of $W$ has the form $X=A_0+\sum_jX^{(j)}(c_j)$ with $A_0\in A$; its private diagonal block $t$ is $X^{(t)}_{tt}(c_t)$, its mixed blocks at $t$ are those of $X^{(t)}(c_t)$, and its blocks $X_{tt'}$ with $t\ne t'$ vanish. Thus for all $X\in W$:
\begin{equation}\label{B:eq:mixed}
X_{ot}=\phi_t(X_{tt}),\qquad X_{to}=\psi_t(X_{tt}),\qquad X_{tt'}=0\ (t\ne t'),
\end{equation}
and if $X_{tt}=0$ for all $t$, then $c_t\in LJ$ for all $t$ and $X=A_0+\sum_t\lambda_tM_t\in A$.

(L2) If $\sum_{j,f}c_{j,f}B_{j,f}$ lies in the original block, all private diagonal blocks vanish, so $c_j=\lambda_jJ$ and the sum is $\sum_j\lambda_jM_j\in K_0$. If the sum is zero, independence of the $M_j$ gives $\lambda=0$; this proves independence and $\spn\{B_{j,f}\}\cap(\text{original block})=K_0$. The same argument with $A_0$ added gives $W\cap(\text{original block})=A$. Then $A\cap\spn\{B_{j,f}\}=K_0$, which gives the dimension.

(L3) Let $X=xw^{\mathsf T}\in W$ have rank one, and write $x_o,x_t$ and $w_o,w_t$ for the parts of $x,w$. Suppose first that $X_{tt}=x_tw_t^{\mathsf T}\ne0$ for some $t$. Since $X_{tt}\in S_\ell$, Lemma~\ref{B:lem:config}(3) gives $x_t=\alpha y_f$ and $w_t=\beta y_f$ for some $f$ and $\alpha\beta\ne0$. By \eqref{B:eq:mixed}, $x_{t'}w_t^{\mathsf T}=X_{t't}=0$ for $t'\ne t$, so $x_{t'}=0$, and likewise $w_{t'}=0$. Hence $X_{t't'}=0$ for $t'\ne t$, and $X_{tt}=\alpha\beta\,y_fy_f^{\mathsf T}=\alpha\beta\,(B_{t,f})_{tt}$. By \eqref{B:eq:mixed} the mixed blocks of $X$ and of $\alpha\beta B_{t,f}$ agree: $\alpha\,y_fw_o^{\mathsf T}=X_{to}=\alpha\beta\,y_f(R_tVe_f)^{\mathsf T}$, so $w_o=\beta R_tVe_f$, and in the same way $x_o=\alpha L_tUe_f$. Thus $x=\alpha u_{t,f}$, $w=\beta v_{t,f}$ and $[X]=[B_{t,f}]$. If instead all $X_{tt}$ vanish, then $X\in A$ by \eqref{B:eq:mixed}. Conversely each $B_{j,f}$ has rank one, and the points $[B_{j,f}]$ are pairwise distinct because their private diagonal blocks are.

Simplicity of $[B_{t,f}]$: write $u=u_{t,f}$, $v=v_{t,f}$ and let $X=xv^{\mathsf T}+uw^{\mathsf T}\in W$. For $t'\ne t$ the block $X_{t't'}$ vanishes since $u,v$ vanish in block $t'$. The block $X_{tt}=x_ty_f^{\mathsf T}+y_fw_t^{\mathsf T}$ lies in $S_\ell\cap\tT_{y_fy_f^{\mathsf T}}$, hence equals $\mu\,y_fy_f^{\mathsf T}$ by Lemma~\ref{B:lem:config}(4). Then $X':=X-\mu B_{t,f}\in W$ has all private diagonal blocks zero, so $X'\in A$ lies in the original block, and $X'=x'v^{\mathsf T}+uw'^{\mathsf T}$ with $x'=x-\mu u$, $w'=w$. The block $X'_{tt}=x'_ty_f^{\mathsf T}+y_fw_t'^{\mathsf T}$ vanishes. If $x'_t\notin Ly_f$, the column space of $x'_ty_f^{\mathsf T}$ is $Lx'_t$, which is not contained in the column space $Ly_f$ of $-y_fw_t'^{\mathsf T}$, a contradiction; so $x'_t=\gamma y_f$ and then $w'_t=-\gamma y_f$. Replacing $(x',w')$ by $(x'-\gamma u,w'+\gamma v)$ does not change $X'$, so we may assume $x'_t=w'_t=0$. Now $0=X'_{to}=y_fw_o'^{\mathsf T}$ gives $w'_o=0$, and $0=X'_{ot}=x'_oy_f^{\mathsf T}$ gives $x'_o=0$. For $t'\ne t$, $0=X'_{t't}=x'_{t'}y_f^{\mathsf T}$ and $0=X'_{tt'}=y_fw_{t'}'^{\mathsf T}$ give $x'_{t'}=w'_{t'}=0$. Hence $X'=0$ and $X=\mu B_{t,f}$.

Finally let $P=uv^{\mathsf T}\in A$ have rank one, so $u,v$ vanish outside the original coordinates. For $X=xv^{\mathsf T}+uw^{\mathsf T}\in W$ every private diagonal block vanishes, so $X\in A$ by \eqref{B:eq:mixed}. Thus $W\cap\tT_P=A\cap\tT_P$.

(L4) By (L3) and Lemma~\ref{B:lem:tangent}(3) the points $[B_{j,f}]$ are reduced isolated points of $\Sigma_W$, and $\Sigma_A=\Sigma_W\cap\PP(\text{original block})$ is a closed subscheme. It remains to show that $\Sigma_W$ and $\Sigma_A$ agree near every point $[P]$ of $\Sigma_A$. Choose a pivot $(\alpha,\beta)$ in the original block with $P_{\alpha\beta}\ne0$ and use the chart of Lemma~\ref{B:lem:tangent}(2). Let $\mathcal O$ be the local ring of $\Sigma_W$ at $[P]$, and let $I\subseteq\mathcal O$ be the ideal generated by all private coordinates of $x$ and $w$. They vanish at $[P]$, so $I\subseteq\mathfrak m$. The identities \eqref{B:eq:mixed} are linear equations satisfied on $W$, so they hold for $xw^{\mathsf T}$ over $\mathcal O$: $x_ow_t^{\mathsf T}=\phi_t(x_tw_t^{\mathsf T})$. The right side has entries in $I^2$; its row $\alpha$ on the left is $w_t^{\mathsf T}$ because $x_\alpha=1$. So the coordinates of $w_t$ lie in $I^2$, and using $\psi_t$ and $w_\beta=1$ so do those of $x_t$. Thus $I=I^2\subseteq\mathfrak mI$, and $I=0$ by Nakayama's lemma. Hence near $[P]$ the scheme $\Sigma_W$ is cut out by $x_t=w_t=0$ and $x_ow_o^{\mathsf T}\in W$, that is, $x_ow_o^{\mathsf T}\in W\cap(\text{original block})=A$ by (L2), which defines $\Sigma_A$. (Intersections of subspaces commute with extension of scalars, so (L2) holds after tensoring with $\mathcal O$.)

(L5) Each column of $U$ and of $V$ has at most one entry $1$, so $L_jUe_f$ is a column of $L_j$ or zero, and likewise for $R_jVe_f$. All identities used, Lemma~\ref{B:lem:config} and Lemma~\ref{B:lem:rows}, hold over $\ZZ$ and in every characteristic, so the proof applies verbatim to the reductions.
\end{proof}

\begin{remark}[sizes]\label{B:rem:sizes}
For $K_0=A$ the space $W$ has dimension $m=2\ell^2s$ and lies in matrices of size $(p+3\ell s)\times(q+3\ell s)$. If $p_0>2\max(H,p,q)$, then $\ell>5(p+q)$ and $\ell\ge35$, so
\[
(p+3\ell s)+(q+3\ell s)\le \ell s+6\ell s<2\ell^2s+1=m+1 .
\]
Hence after the normalisation of \S\ref{A:ssec:squarezero} any basis $\tau$ of $W$ fits the minimal format $N_0\le a$, $N_1\le b$, $a+b=m+1$, for instance with $a=q+3\ell s$ (the column count) and $b=m+1-a$.
\end{remark}

\begin{remark}\label{B:rem:lift-origin}
Lemma~\ref{lem:lift} combines two ingredients: the extension of a matrix space by isolated rank-one points of a fixed configuration, and the explicit dual rows. Dual rows could also be obtained by linear algebra from the nondegenerate form on $Y^\perp/Y$; the explicit rows of Lemma~\ref{B:lem:rows} make the lift integral with $UJV^{\mathsf T}=I_H$ exactly over $\ZZ$, which is what allows one integer tensor to serve every characteristic.
\end{remark}
% Section 6 (writer B): NP-hardness
\section{NP-hardness in every characteristic}\label{sec:hardness}

\providecommand{\diag}{\operatorname{diag}}
\providecommand{\NAE}{\mathrm{NAE}}
\providecommand{\cQ}{\mathcal Q}

We now turn systems of homogeneous quadrics into square-zero data. A projective zero of the system becomes a rank-one point of a matrix space, and Lemma~\ref{lem:lift} turns that matrix space into a span of explicit rank-one matrices. If the system has a zero with no vanishing coordinate, the slice space is spanned by a circuit and Proposition~\ref{prop:degree2} gives an explicit approximation of degree two. If it has no zero at all, the rank-one points are the lifted ones, all simple, and Lemma~\ref{lem:collision} excludes minimal border rank. Two gadgets whose zeros never have a vanishing coordinate, one for characteristic $\ne2$ and one for characteristic $\ne3$, then give NP-hardness over every algebraically closed field.

Throughout, the notation and conventions of \S\ref{A:ssec:squarezero} and \S\ref{A:ssec:complexity} are in force. In particular square-zero data are normalised as described there, and the choice of $(a,b)$ in minimal format does not matter.

\subsection{From quadrics to matrix spaces}\label{B:ssec:graph}

Let $Q_1,\dots,Q_f$ be homogeneous quadrics in $z_1,\dots,z_d$, written $Q_k=\sum_{i\le h}q_{k,ih}z_iz_h$, with coefficients in $\ZZ$ or in a field. For a symmetric $d\times d$ matrix $S$ put $\Lambda_k(S)=\sum_{i\le h}q_{k,ih}S_{ih}$, so that $\Lambda_k(zz^{\mathsf T})=Q_k(z)$, and define the \emph{graph space}
\[
A(Q)=\{\diag(S,\Lambda_1(S),\dots,\Lambda_f(S)):\ S=S^{\mathsf T}\}\subseteq L^{\beta\times\beta},\qquad \beta=d+f,
\]
over any field $L$ (after reducing the coefficients if they are integers). Its \emph{standard basis} consists of the matrices $G_{ih}$, $i\le h$, obtained for $S=E_{ii}$ ($i=h$) and $S=E_{ih}+E_{hi}$ ($i<h$). The $G_{ih}$ are linearly independent over every field, so $\dim A(Q)=s:=d(d+1)/2$, and for $\xi\in L^d$
\begin{equation}\label{B:eq:square}
\diag(\xi\xi^{\mathsf T},0,\dots,0)=\sum_{i\le h}\xi_i\xi_h\,G_{ih}\qquad\text{whenever }Q_1(\xi)=\dots=Q_f(\xi)=0 .
\end{equation}

\begin{lemma}\label{B:lem:graph}
Over every field $L$, the rank-one points of $A(Q)$ are exactly the points $[\diag(\xi\xi^{\mathsf T},0,\dots,0)]$ with $\xi\in L^d\setminus\{0\}$ a common zero of $Q_1,\dots,Q_f$.
\end{lemma}

\begin{proof}
A block-diagonal matrix of rank one has exactly one nonzero diagonal block. If $S=0$ all blocks vanish, so a rank-one element has $S\ne0$ of rank one and $\Lambda_k(S)=0$ for all $k$. A symmetric $S=uv^{\mathsf T}$ of rank one has $v\in Lu$, so $S=\mu\xi\xi^{\mathsf T}$ with $\mu\ne0$ and $\xi=u$, and then $0=\Lambda_k(S)=\mu Q_k(\xi)$. Conversely \eqref{B:eq:square} for a zero $\xi\ne0$ is a rank-one element of $A(Q)$.
\end{proof}

\begin{definition}[the tensor of a quadric system]\label{B:def:TQ}
Let $Q$ be as above with integer coefficients (or coefficients in a fixed finite field). Put $s=d(d+1)/2$ and $\beta=d+f$, let $p_0$ be the least prime with $p_0\ge7$ and $p_0>2\beta$, and $\ell=5p_0$. Apply Lemma~\ref{lem:lift} to $K_0=A=A(Q)$ with its standard basis, each $G_{ih}$ factored as $G_{ih}=G_{ih}\cdot I_\beta^{\mathsf T}$ (so $H=\beta$). Let $W(Q)=\spn\{B_{ih,f}\}$, of dimension $m=2\ell^2s$, and let $\tau(Q)$ be the list of the $B_{ih,f}$ in a fixed order, viewed as square-zero data in minimal format with $r=m$ and $n=m+1$ (Remark~\ref{B:rem:sizes}). Put $T(Q)=T_{\tau(Q)}$.
\end{definition}

The data $\tau(Q)$ are integer matrices with entries in $\{0,1\}$ or among the coefficients $q_{k,ih}$ (Lemma~\ref{lem:lift}(L5)), and they are computed in time polynomial in $d$, $f$ and the bit size of the coefficients; $n=O(d^2\beta^2)$. Reducing modulo a prime gives the same construction over $\FF_p$, so one integer instance serves every characteristic.

\begin{proposition}[the dichotomy]\label{B:prop:dichotomy}
Let $Q$ be as in Definition~\ref{B:def:TQ} and $T=T(Q)$.
\begin{enumerate}
\item If for some field $L$ (of the relevant characteristic) the system has a zero $\xi\in L^d$ all of whose coordinates are nonzero, then $W(Q)\otimes L$ is spanned by a circuit of $m+1$ rank-one matrices over $L$, and $T$ has $L$-border rank $n$ with approximation degree at most $2$.
\item If $K$ is algebraically closed and the system has no zero in $K^d\setminus\{0\}$, then the rank-one points of $W(Q)\otimes K$ are the $m$ points $[B_{ih,f}]$, all simple; consequently $T\notin V_n(K)$, $\bR_{K'}(T)>n$ for every subfield $K'\subseteq K$, and the border cactus rank of $T$ over $K$ exceeds $n$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By \eqref{B:eq:square} and (L1),
\[
\diag(\xi\xi^{\mathsf T},0,\dots,0)-\sum_{i\le h}\xi_i\xi_h\sum_{f}J_f\,B_{ih,f}=0 .
\]
This is a linear relation among $m+1$ rank-one matrices, all with nonzero coefficients ($\xi_i\xi_h\ne0$, $J_f=\pm1$). The $B_{ih,f}$ are independent by (L2) and span $W(Q)\otimes L$, which contains $A(Q)\otimes L$; so the $m+1$ matrices span an $m$-dimensional space, their relation space is one-dimensional, and it is spanned by the displayed relation, which has full support. Hence they form a circuit and $W(Q)\otimes L\in\cC_{m+1}(L)$. The normalisation of \S\ref{A:ssec:squarezero} changes $T$ only by an element of $\GL(M)$ defined over $L$ and carries this circuit to a circuit, so Proposition~\ref{prop:degree2} gives the approximation of degree at most $2$ over $L$, and Lemma~\ref{A:lem:Ttau}(1) gives $\bR_L(T)\ge n$.

(2) By Lemma~\ref{B:lem:graph}, $A(Q)\otimes K$ has no rank-one point, so (L3) shows that the rank-one points of $W(Q)\otimes K$ are the $m=r$ points $[B_{ih,f}]$, each simple, that is (Lemma~\ref{B:lem:tangent}) reduced and isolated in the rank-one scheme. Since $r=m\ge2$, Lemma~\ref{lem:collision} gives $T\notin V_n(K)$. For a subfield $K'$, an approximation over $K'$ is one over $K$, so $\bR_{K'}(T)>n$ by Proposition~\ref{A:prop:alg-geo}.

For border cactus rank we use the closed Hilbert-function test of \cite[Thm.~7.2 and Prop.~7.3]{Gan26a}, whose statement and proof we have checked; it is formulated with slices in the third factor, and border cactus rank is invariant under permuting the factors. The slice space of $T$ is $E=\spn(\mathrm{Id}_M,\iota(W))$ with $W=W(Q)\otimes K$, of dimension $n$. An element $\lambda\mathrm{Id}_M+\iota(X)$ with $\lambda\ne0$ is invertible (its square-zero part is nilpotent), so it has rank $n\ge3$; hence the rank-one points of $E$ are the points $[\iota(B_{ih,f})]$. At such a point $\iota(P)$, every element of $\tT_{\iota(P)}$ has rank at most $2<n$, so $E\cap\tT_{\iota(P)}\subseteq\iota(W)$. If $\iota(X)=xv'^{\mathsf T}+u'w^{\mathsf T}$ with $u'=(0,u)$, $v'=(v,0)$ and $P=uv^{\mathsf T}$, the upper block rows give $x_0v^{\mathsf T}=0$ and the right block columns give $u w_1^{\mathsf T}=0$, so $x_0=0$, $w_1=0$ and $X=x_1v^{\mathsf T}+uw_0^{\mathsf T}\in\tT_P$. Thus $E\cap\tT_{\iota(P)}=\iota(W\cap\tT_P)=K\iota(P)$. So the projective section of $E$ has exactly $n-1$ points, each with zero tangent in the sense of \cite[\S6]{Gan26a}, and \cite[Prop.~7.3]{Gan26a} shows that $T$ is not in the closure of the tensors of cactus rank at most $n$.
\end{proof}

The border cactus statement is stronger than $T\notin V_n(K)$, since border cactus rank is at most border rank; it gives a second proof of the soundness direction which does not use Lemma~\ref{lem:collision}. Here a tensor has border cactus rank at most $n$ if it lies in the Zariski closure of the union of the linear spans of finite subschemes of length at most $n$ of the three-factor Segre variety, as in \cite[\S7.1]{Gan26a}.

\subsection{Two gadgets}\label{B:ssec:gadgets}

An instance of \emph{NAE-3SAT} is a list of clauses, each a triple of literals over a set $V$ of Boolean variables; it is satisfiable if some assignment makes every clause contain a true and a false literal. NAE-3SAT is NP-complete \cite{Sch78}. (For completeness: from a 3-SAT instance, introduce one new variable $s$ and for each clause $\ell_1\vee\ell_2\vee\ell_3$ a new variable $x_c$, and form the NAE-clauses $(\ell_1,\ell_2,x_c)$ and $(\neg x_c,\ell_3,s)$. A satisfying assignment extends with $s$ false and $x_c$ true exactly when $\ell_1,\ell_2$ are both false. Conversely, NAE-satisfying assignments are closed under global negation, so we may take $s$ false; if all three literals of a clause were false, the first NAE-clause would force $x_c$ true and the second would then have three false literals.) \emph{3-colourability} of graphs is NP-complete \cite{GJS76}.

\begin{lemma}[NAE gadget]\label{B:lem:nae}
For a NAE-3SAT instance with variables $V$ and clauses $C$, let $\cQ^{\NAE}$ consist of the integer quadrics in $z_0,(z_v)_{v\in V}$
\[
z_v^2-z_0^2\quad(v\in V),\qquad (\sigma_1z_{v_1}+\sigma_2z_{v_2}+\sigma_3z_{v_3})^2-z_0^2\quad(c\in C),
\]
where clause $c$ has literals on $v_1,v_2,v_3$ (not necessarily distinct) with signs $\sigma_i=+1$ for a positive and $-1$ for a negated literal. Let $L$ be a field of characteristic $\ne2$. Every zero of $\cQ^{\NAE}$ in $L^{1+|V|}\setminus\{0\}$ is a nonzero multiple of a vector $(1,(s_v)_v)$ with $s\in\{\pm1\}^V$ such that, reading $s_v=1$ as true, every clause has a true and a false literal; and every such $s$ gives a zero. In particular every coordinate of every nonzero zero is nonzero.
\end{lemma}

\begin{proof}
If $z_0=0$ then $z_v^2=0$ for all $v$, so $z=0$. Otherwise scale to $z_0=1$; then $z_v=\pm1$. The literal values $\sigma_iz_{v_i}$ are $\pm1$, and their sum is $\pm1$ if they are not all equal and $\pm3$ if they are. Since $9\ne1$ in characteristic $\ne2$, the clause quadric vanishes exactly when the literals are not all equal.
\end{proof}

\begin{lemma}[colouring gadget]\label{B:lem:colour}
Let $L$ be a field containing three distinct nonzero elements $c_1,c_2,c_3$, and let $e_1,e_2,e_3$ be their elementary symmetric functions, $\wp(x)=\prod_i(x-c_i)=x^3-e_1x^2+e_2x-e_3$. For a graph $G=(V,E)$ let $\cQ^{\mathrm{col}}$ consist of the quadrics in $z_0,(z_v,w_v)_{v\in V}$
\begin{align*}
&z_0w_v-z_v^2,\qquad z_vw_v-e_1z_0w_v+e_2z_0z_v-e_3z_0^2\qquad(v\in V),\\
&w_v^2-e_1z_vw_v+e_2z_v^2-e_3z_0z_v\qquad(v\in V),\\
&z_v^2+z_vz_w+z_w^2-e_1z_0(z_v+z_w)+e_2z_0^2\qquad(vw\in E).
\end{align*}
Over every field $L'\supseteq L$, the nonzero zeros are the nonzero multiples of the vectors with $z_0=1$, $z_v=c_{\chi(v)}$, $w_v=c_{\chi(v)}^2$ for proper colourings $\chi:V\to\{1,2,3\}$. In particular every coordinate of every nonzero zero is nonzero.
\end{lemma}

\begin{proof}
If $z_0=0$, the first quadric gives $z_v=0$ and then the third gives $w_v=0$, for every $v$; so $z=0$. Scale to $z_0=1$. The first quadric gives $w_v=z_v^2$, and then the second reads $\wp(z_v)=0$, so $z_v\in\{c_1,c_2,c_3\}$ (the roots of $\wp$ in any extension); the third is then $z_v\wp(z_v)=0$. The edge quadric is $D(z_v,z_w)$ for the polynomial $D(x,y)=x^2+xy+y^2-e_1(x+y)+e_2$, which satisfies $(x-y)D(x,y)=\wp(x)-\wp(y)$ and $D(x,x)=\wp'(x)$. So $D(c_i,c_j)=0$ for $i\ne j$, while $D(c_i,c_i)=\prod_{j\ne i}(c_i-c_j)\ne0$. Hence the edge quadrics vanish exactly when adjacent vertices receive different roots. All coordinates $1,c_i,c_i^2$ are nonzero.
\end{proof}

For an algebraically closed field of characteristic $\ne3$ we use the three cube roots of unity, $e_1=e_2=0$, $e_3=1$; then $\cQ^{\mathrm{col}}$ has integer coefficients independent of the field: $z_0w_v-z_v^2$, $z_vw_v-z_0^2$, $w_v^2-z_0z_v$ and $z_v^2+z_vz_w+z_w^2$.

\subsection{The main theorem}\label{B:ssec:main}

\begin{theorem}\label{thm:main-hard}
For every algebraically closed field $K$, the problem $\cMBR_K$ is NP-hard under deterministic polynomial-time many-one reductions. More precisely:
\begin{enumerate}
\item The map $\Phi_{\NAE}:I\mapsto\tau(\cQ^{\NAE}(I))$ from NAE-3SAT instances to integer square-zero data in minimal format is computable in polynomial time, and for every field $L$ of characteristic $\ne2$: if $I$ is satisfiable, $T_{\Phi(I)}$ has $L$-border rank $n$ with an explicit approximation of degree $2$ over the prime field of $L$; if $I$ is not satisfiable, $T_{\Phi(I)}\notin V_n(\overline L)$, so $\bR_L(T_{\Phi(I)})>n$, and even the border cactus rank over $\overline L$ exceeds $n$.
\item The map $\Phi_{\mathrm{col}}:G\mapsto\tau(\cQ^{\mathrm{col}}(G))$ (cube roots of unity) has the same properties for 3-colourability, for every field $L$ of characteristic $\ne3$ containing a primitive cube root of unity, the yes-approximation being defined over $\FF_p(\omega)$ or $\QQ(\omega)$.
\end{enumerate}
For $K$ of characteristic $\ne2$ use $\Phi_{\NAE}$, and for $K$ of characteristic $2$ use $\Phi_{\mathrm{col}}$; in each case the output is integer square-zero data reduced into the prime field.
\end{theorem}

\begin{proof}
Polynomial time: $\cQ^{\NAE}$ has $d=|V|+1$ variables and $|V|+|C|$ quadrics with integer coefficients of absolute value at most $9$ (coefficients other than $0,\pm1,\pm2$ occur only when a clause repeats a variable), and $\cQ^{\mathrm{col}}$ has $2|V|+1$ variables and $3|V|+|E|$ quadrics with coefficients in $\{0,\pm1\}$, so Definition~\ref{B:def:TQ} applies with sizes polynomial in the instance. In the yes case Lemma~\ref{B:lem:nae} (resp.\ Lemma~\ref{B:lem:colour}) gives a zero with all coordinates $\pm1$ (resp.\ cube roots of unity) and Proposition~\ref{B:prop:dichotomy}(1) applies with $L$ the prime field (resp.\ the prime field with $\omega$ adjoined). In the no case the same lemmas show that there is no nonzero zero over $\overline L$, and Proposition~\ref{B:prop:dichotomy}(2) applies.
\end{proof}

\begin{remark}\label{B:rem:main-consequences}
(1) By \eqref{A:eq:Ttau-principal}, deciding whether the commuting tuple $(\iota(B_{ih,f}))$ of square-zero matrices with all pairwise products zero lies in the principal component $Z_{r,r+1}$ is NP-hard over every algebraically closed field.

(2) On the output of $\Phi_{\NAE}$ the answers to $\cMBR_K$, $\cMBR_{\overline K}$ and $\cMBR_{K,2}$ coincide for every field $K$ of characteristic $\ne2$, and they coincide with real Euclidean minimal border rank: a degree-$2$ approximation over $\QQ$ gives real tensors of rank $n$ converging to $T$, while the Euclidean closure of the real tensors of rank at most $n$ lies in the Zariski closed set $V_n(\CC)$. So minimal border rank of real concise tensors, in the Euclidean sense, is NP-hard as well.

(3) The yes-instances are not in the orbit of the unit tensor (Lemma~\ref{A:lem:Ttau}(4)), so they are boundary points of $V_n$, and over $\CC$ all hard instances are 111-sharp and satisfy the Strassen and End-closed equations (\S\ref{A:ssec:equations}).
\end{remark}

\subsection{Finite fields and the degree-bounded problem}\label{B:ssec:finite}

\begin{theorem}\label{thm:finite-field}
Let $q\ne2$ be a prime power.
\begin{enumerate}
\item $\cMBR_{\FF_q}$, with the algebraic definition of $\FF_q$-border rank, is NP-hard.
\item For every fixed $h\ge2$, and also for $h$ given in unary with $h\ge2$, $\cMBR_{\FF_q,h}$ is NP-complete.
\end{enumerate}
More generally $\cMBR_K$ and $\cMBR_{K,h}$ ($h\ge2$) are NP-hard for every field $K$ of characteristic $\ne2$ and for every field of characteristic $2$ containing $\FF_4$.
\end{theorem}

\begin{proof}
For $q$ odd, and for any field of characteristic $\ne2$, use $\Phi_{\NAE}$ reduced into the prime field: by Theorem~\ref{thm:main-hard}(1) yes-instances have $\FF_p$-border rank $n$ with approximation degree $2$ and no-instances have $\bR_{\FF_q}>n$. For fields of characteristic $2$ containing $\FF_4$ use $\Phi_{\mathrm{col}}$, whose yes-approximations are defined over $\FF_4$. For $q=2^k$ with $k\ge2$ odd, $\FF_q$ does not contain $\FF_4$; take a generator $\zeta$ of $\FF_q^*$, which has order $q-1\ge7$, and $c_i=\zeta^{i-1}$, $i=1,2,3$, three distinct nonzero elements. Then Lemma~\ref{B:lem:colour} gives quadrics with coefficients in $\FF_q$ whose zeros over every extension have nonzero coordinates in $\FF_q$ and correspond to proper colourings; Definition~\ref{B:def:TQ} and Lemma~\ref{lem:lift} apply over $\FF_q$ verbatim (the lift is defined over any field), and Proposition~\ref{B:prop:dichotomy} gives the dichotomy with $L=\FF_q$. This proves NP-hardness in all cases of (1), and of (2) since yes-instances have approximation degree at most $2\le h$.

Membership in (2): a certificate is the list of the coefficients of $\eps^0,\dots,\eps^h$ of $a_i,b_i,c_i$, $i\le n$, that is $3n^2(h+1)$ elements of $\FF_q$. By the truncation remark after Definition~\ref{A:def:alg-border} an approximation of degree at most $h$ exists if and only if one with polynomials of degree at most $h$ exists. The verifier computes the coefficients of $\eps^0,\dots,\eps^h$ of $\sum_ia_i\otimes b_i\otimes c_i$ in $O(h^3n^4)$ field operations and checks that they are $0,\dots,0,T$.
\end{proof}

The case $q=2$ remains open: the only vector over $\FF_2$ without zero coordinates is the all-ones vector, so no gadget of the above kind can encode a hard problem in its $\FF_2$-zeros. Over the algebraic closure of $\FF_2$ the colouring gadget still applies, with yes-approximations over $\FF_4$ (Theorem~\ref{thm:main-hard}).

\begin{theorem}\label{thm:degree-bounded}
For every fixed $h\ge2$, and for $h$ given in unary, the problem $\cMBR_{\CC,h}$ on rational input is NP-hard and reduces to $\HN$ by a deterministic polynomial-time many-one reduction. Consequently it lies in $\mathrm{AM}$ if the generalised Riemann hypothesis holds \cite{Koi96}, and in the counting hierarchy unconditionally \cite[Thm.~1.1]{AGS26}.
\end{theorem}

\begin{proof}
Hardness is Theorem~\ref{thm:main-hard}(1) with $L=\QQ$: yes-instances have approximation degree $2\le h$ over $\QQ\subseteq\CC$ and no-instances are outside $V_n(\CC)$. For the upper bound, multiply $T$ by a common denominator $D$ of its entries; replacing $a_i$ by $Da_i$ shows that $T$ and $DT$ have the same answer. Take unknowns $a_{i,k},b_{i,k},c_{i,k}\in\CC^n$ for $i\le n$ and $0\le k\le h$, and the integer cubic equations
\[
\sum_{i=1}^n\ \sum_{k+k'+k''=j}a_{i,k}\otimes b_{i,k'}\otimes c_{i,k''}=\begin{cases}0,&0\le j<h,\\ DT,&j=h,\end{cases}
\]
written coordinatewise: $(h+1)n^3$ equations in $3n^2(h+1)$ unknowns, each with at most $n(h+1)^2$ monomials. By the truncation remark after Definition~\ref{A:def:alg-border}, this system has a complex solution if and only if $DT$ has $\CC$-border rank at most $n$ with approximation degree at most $h$. The two upper bounds are Koiran's theorem that $\HN$ lies in AM under GRH \cite{Koi96} and the theorem of Andrews, Garg and Schost that $\HN$ lies in the counting hierarchy \cite[Thm.~1.1]{AGS26}.
\end{proof}

We use Koiran's theorem as stated in \cite[\S2.1, before Cor.~1]{GKP12} and \cite[\S1.1]{AGS26}; we did not re-read its proof. On the instances of Theorem~\ref{thm:main-hard} the degree-bounded and the unbounded problems have the same answer, so the gap between them is a question about instances outside the image of our reduction; see Section~\ref{sec:class}.

\subsection{A deterministic reduction from projective feasibility}\label{B:ssec:projfeas}

The gadgets of \S\ref{B:ssec:gadgets} were chosen so that every zero has nonzero coordinates. For an arbitrary system a zero may have vanishing coordinates, and then the relation \eqref{B:eq:square} need not have full support. The remedy is a closure argument over all bases of $A(Q)$. We use the dense encoding: a homogeneous form of degree $\delta$ in $N$ variables is given by the list of all $\binom{N+\delta-1}{\delta}$ coefficients, in binary, with $\delta$ in unary. We write $\HtwoN_{\rm dense}$ for projective feasibility over a fixed algebraically closed field $K$ in this encoding.

\begin{lemma}[Veronese step]\label{B:lem:veronese}
Let $F_1,\dots,F_k$ be homogeneous forms in $x_1,\dots,x_N$ of degrees $1\le\delta_i\le\delta$, and $e=\lceil\delta/2\rceil$. Take one variable $z_\alpha$ for each monomial $x^\alpha$ of degree $e$, fix for each exponent $\nu$ of degree $2e$ a splitting $\nu=\nu'+\nu''$ into exponents of degree $e$, and let $\cQ^{\rm ver}(F)$ consist of the binomials $z_\alpha z_{\alpha'}-z_\gamma z_{\gamma'}$ for $\alpha+\alpha'=\gamma+\gamma'$, and for each $i$ and each monomial $x^\mu$ of degree $2e-\delta_i$ the quadric $\sum_\kappa F_{i,\kappa}\,z_{(\mu+\kappa)'}z_{(\mu+\kappa)''}$, where $F_i=\sum_\kappa F_{i,\kappa}x^\kappa$. Then over every field $L$, $F$ has a zero in $L^N\setminus\{0\}$ if and only if $\cQ^{\rm ver}(F)$ has a nonzero zero over $L$. The construction is polynomial in the dense input length.
\end{lemma}

\begin{proof}
If $\xi\ne0$ is a zero of $F$, then $z_\alpha=\xi^\alpha$ satisfies the binomials, is nonzero (if $\xi_i\ne0$ then $\xi_i^e\ne0$), and the second family evaluates to $\xi^\mu F_i(\xi)=0$.

Conversely let $z\ne0$ satisfy all of them. Among the $\alpha$ with $z_\alpha\ne0$ choose one for which $\max_i\alpha_i$ is largest, attained at $i$. If $\alpha_i<e$ there is $j\ne i$ with $\alpha_j\ge1$, and $2\alpha=(\alpha+e_i-e_j)+(\alpha-e_i+e_j)$ gives $z_\alpha^2=z_{\alpha+e_i-e_j}z_{\alpha-e_i+e_j}$, so $z_{\alpha+e_i-e_j}\ne0$, contradicting maximality. Hence $z_{ee_i}\ne0$; scale it to $1$ and put $\xi_i=1$, $\xi_j=z_{(e-1)e_i+e_j}$ for $j\ne i$. We show $z_\alpha=\xi^\alpha$ by induction on $e-\alpha_i$: if $\alpha\ne ee_i$, pick $j\ne i$ with $\alpha_j\ge1$; the binomial for $\alpha+ee_i=(\alpha-e_j+e_i)+((e-1)e_i+e_j)$ gives $z_\alpha=z_{\alpha-e_j+e_i}\xi_j=\xi^{\alpha-e_j+e_i}\xi_j=\xi^\alpha$. Then the second family gives $\xi^\mu F_i(\xi)=0$ for every $\mu$, and $\mu=(2e-\delta_i)e_i$ gives $F_i(\xi)=0$, with $\xi\ne0$.

Size: $e\le\delta$, so there are at most $\binom{N+\delta-1}{\delta}$ variables $z_\alpha$ and at most that many monomials $x^\mu$ for each $i$ (as $2e-\delta_i\le\delta$); this is bounded by the length of the dense encoding of a form of degree $\delta$.
\end{proof}

\begin{theorem}\label{thm:proj-feas}
There is a deterministic polynomial-time map $F\mapsto\tau(F)$, independent of the field, from systems of homogeneous integer forms in the dense encoding to integer square-zero data in minimal format, such that for every algebraically closed field $K$
\[
T_{\tau(F)}\in V_n(K)\iff F\text{ has a zero in }K^N\setminus\{0\}.
\]
Thus $\HtwoN_{\rm dense}$ over $K$ reduces to $\cMBR_K$, and so does projective feasibility of integer quadrics in any encoding. In the negative case the border cactus rank over $K$ exceeds $n$ as well.
\end{theorem}

\begin{proof}
Let $Q=\cQ^{\rm ver}(F)$ (Lemma~\ref{B:lem:veronese}; if $F$ already consists of quadrics we may take $Q=F$) and $\tau(F)=\tau(Q)$ as in Definition~\ref{B:def:TQ}. If $F$ has no nonzero zero over $K$, neither has $Q$, and Proposition~\ref{B:prop:dichotomy}(2) applies.

Suppose $\xi\in K^d\setminus\{0\}$ is a zero of $Q$, and let $c\in K^s$ be the coordinates of $P=\diag(\xi\xi^{\mathsf T},0,\dots,0)$ in the standard basis $(G_j)_{j\le s}$ of $A=A(Q)\otimes K$ (by \eqref{B:eq:square}, $c_{ih}=\xi_i\xi_h$); $c\ne0$. For $g\in\GL_s(K)$ let $G^g_j=\sum_kg_{jk}G_k$, a basis of $A$, and apply Lemma~\ref{lem:lift} to it with the factorisations $G^g_j=G^g_j\cdot I_\beta^{\mathsf T}$ and the same $\ell$. The lifted vectors $u_{j,f}$ depend linearly on $g$ and the $v_{j,f}$ not at all (Lemma~\ref{lem:lift}(L5)), so the resulting data $\tau(g)$, and hence $T(g)=T_{\tau(g)}$ in the fixed minimal format of Definition~\ref{B:def:TQ}, depend polynomially on $g$, with $T(1)=T_{\tau(F)}$. By (L2), $\tau(g)$ consists of independent matrices for every $g\in\GL_s(K)$.

The coordinates of $P$ in the basis $(G^g_j)$ are $c(g)=g^{-\mathsf T}c$. As $g$ ranges over $\GL_s(K)$, $c(g)$ ranges over $K^s\setminus\{0\}$, so each coordinate of $c(g)$ is a regular function on $\GL_s(K)$ that is not identically zero, and $\Omega=\{g:\ c(g)_j\ne0\ \text{for all }j\}$ is a nonempty open subset of the irreducible variety $\GL_s(K)$, hence dense. For $g\in\Omega$ the argument of Proposition~\ref{B:prop:dichotomy}(1), with the relation $P-\sum_jc(g)_j\sum_fJ_fB^{(g)}_{j,f}=0$, shows that the span of $\tau(g)$ lies in $\cC_{m+1}(K)$, and Proposition~\ref{prop:degree2} gives $T(g)\in V_n(K)$. The set $\{g\in\GL_s(K):T(g)\in V_n(K)\}$ is closed in $\GL_s(K)$ and contains $\Omega$, so it contains $g=1$.

The Veronese step is polynomial in the dense input length, and Definition~\ref{B:def:TQ} is polynomial in the size of $Q$.
\end{proof}

The proof is non-constructive in the positive case: it shows $T_{\tau(F)}\in V_n$ without producing an approximation, and gives no bound on the approximation degree. The yes-instances of Theorem~\ref{thm:proj-feas} need not lie in $\cC_{m+1}$ themselves; they lie in its closure.

\begin{corollary}\label{B:cor:noinfinity}
Let $f_1,\dots,f_k\in\ZZ[x_1,\dots,x_N]$, given densely, be such that their top-degree homogeneous parts have no common zero in $\CC^N\setminus\{0\}$. Deciding whether $f$ has a zero in $\CC^N$ reduces deterministically in polynomial time to $\cMBR_\CC$. This includes every system containing $x_j^2-x_j$ for all $j$.
\end{corollary}

\begin{proof}
Homogenise with a new variable $x_0$. A zero of the homogenised system with $x_0=0$ is a common zero of the top-degree parts, so it is $0$ by hypothesis; zeros with $x_0\ne0$ correspond to zeros of $f$. Apply Theorem~\ref{thm:proj-feas}. If $x_j^2-x_j$ is in the system, the top-degree parts include $x_j^2$ for all $j$, which have no common nonzero zero.
\end{proof}
% Section 7 (writer B): the complexity class
\section{Towards the exact complexity class}\label{sec:class}

\providecommand{\diag}{\operatorname{diag}}
\providecommand{\cL}{\mathcal L}
\providecommand{\QPF}{\mathrm{QPF}}
\providecommand{\PinBR}{\mathrm{PinBR}}

Sections~\ref{sec:lift} and~\ref{sec:hardness} place $\cMBR_K$ above $\NP$ and above dense projective feasibility. This section collects what is known above it and explains why the gap is hard to close by the methods used so far. Over $\CC$ the picture is
\[
\NP\ \le\ \HtwoN_{\rm dense}\ \le\ \cMBR_\CC\ \le\ \APS,\qquad \NP\ \le\ \cMBR_{\CC,h}\ \le\ \HN\quad(h\ge2),
\]
all reductions deterministic polynomial-time many-one. We show that no reduction from $\HN$ to $\cMBR_\CC$ can map an input format into a single output format continuously in the input coefficients (Proposition~\ref{prop:continuity}), that this obstruction does not automatically apply to the degree-bounded problem, that gadgets with large constants are blocked by zeros at infinity, and that on a natural promise class at the flattening threshold, border rank is many-one equivalent to projective feasibility of quadrics (Theorem~\ref{B:thm:pin-equiv}).

\subsection{Upper bounds}\label{B:ssec:upper}

\begin{proposition}\label{B:prop:aps}
Let $k=\QQ$ and $K=\CC$, or $k=\FF_q$ and $K=\overline{\FF}_q$. On input over $k$, $\cMBR_K$ reduces to approximate polynomial satisfiability over $k$. Hence $\cMBR_\CC$ on rational input lies in $\mathrm{PSPACE}$ \cite[Thm.~2]{GSS18}, and both problems lie in the counting hierarchy \cite[Thm.~1]{BSTW26}.
\end{proposition}

\begin{proof}
Map $T=T_\tau$ to the polynomial map $\Psi_T:(K^n)^{3n}\to K^{n^3}$, $(a_i,b_i,c_i)_i\mapsto\sum_{i=1}^na_i\otimes b_i\otimes c_i-T$, with coefficients in $k$. Translation by $T$ is a homeomorphism for the Zariski topology, so $0$ lies in the closure of the image of $\Psi_T$ if and only if $T\in V_n(K)$.
\end{proof}

The counting-hierarchy bound for $\APS$ was obtained independently in \cite[Thm.~1]{BSTW26}, \cite[Thm.~1.3]{AHPS26} and \cite[Thm.~1.9]{AGOS26}; all three are preprints, of which we read the statements cited. Guo, Saxena and Sinhababu already note that border rank reduces to $\APS$ \cite[\S1]{GSS18}.

\begin{remark}\label{B:rem:degree-HN}
By the proof of Theorem~\ref{thm:degree-bounded}, a polynomial bound $h(n)$ on the approximation degree of all $T_\tau\in V_n(\CC)$ in minimal format would give $\cMBR_\CC\le_m\HN$, and so $\cMBR_\CC\in\mathrm{AM}$ under GRH. Exact circuits have degree at most $2$ (Proposition~\ref{prop:degree2}), but the yes-instances of Theorem~\ref{thm:proj-feas} are only shown to lie in the closure of circuit spaces, with no degree bound. We do not know whether such a bound holds. The polynomial bounds of Ganesh, Koiran and Oliveira \cite[Thms.~1.6 and~1.7]{GKO26}, whose statements we read, concern tensors with three slices (Theorem~1.6) or assume that a ratio $Z_2Z_1^{-1}$ of slices in a suitable factorisation is $1$-regular, that is, has one-dimensional eigenspaces (Theorem~1.7). Neither applies here for $n\ge4$: the slice space $E=\spn(\mathrm{Id}_M,\iota(U_0))$ is an algebra, so a ratio of two of its elements lies in $E$, and every element $\lambda\mathrm{Id}_M+\iota(\varphi)$ has the single eigenvalue $\lambda$ with eigenspace containing $M_1\oplus\ker\varphi$, of dimension at least $\max(a,b)\ge2$.
\end{remark}

\subsection{The continuity obstruction}\label{B:ssec:continuity}

All reductions in Section~\ref{sec:hardness} send the coefficients of the input to entries of the output by polynomial maps, within each input format. The next proposition shows that no reduction of this kind can start from $\HN$, because the yes-set of $\cMBR_\CC$ is closed in each format while that of $\HN$ is not.

\begin{proposition}\label{prop:continuity}
Let $\Pi$ be a decision problem whose instances of each format form a set $D_\phi\subseteq\CC^{N_\phi}$, with yes-instances $Y_\phi$ closed in $D_\phi$ for the Euclidean topology. Let $\rho$ be a map from instances of $\HN$ to instances of $\Pi$ that sends the instances $f_u=ux-1$ ($u\in\QQ$; one variable, one equation) into a single format $\phi$, such that $u\mapsto\rho(f_u)\in\CC^{N_\phi}$ is continuous at $u=0$ on $\QQ$. Then $\rho$ is not a reduction. The same holds with $\HN$ replaced by $\APS$.
\end{proposition}

\begin{proof}
The instance $f_u$ has a zero if and only if $u\ne0$. If $\rho$ were a reduction, $\rho(f_{1/k})\in Y_\phi$ for all $k\ge1$; these converge to $\rho(f_0)\in D_\phi$, so $\rho(f_0)\in Y_\phi$ by relative closedness. But $f_0=-1$ has no zero. For $\APS$: the closure of the image of $x\mapsto ux-1$ is $\CC$ if $u\ne0$ and $\{-1\}$ if $u=0$, so again $f_u$ is a yes-instance exactly for $u\ne0$.
\end{proof}

The hypothesis holds for $\cMBR_\CC$: a format fixes $a,b,r$, $D_\phi$ is the set of independent tuples $\tau$, and $Y_\phi$ is the preimage of the closed set $V_n$ under the continuous map $\tau\mapsto T_\tau$. It holds for border cactus rank at a fixed threshold for the same reason, and for $\HtwoN$ in a fixed format (number of variables and degrees): if forms $F_k\to F$ have zeros $\xi_k$ of norm one, a limit point $\xi$ of the $\xi_k$ is a zero of $F$. Hence:

\begin{corollary}\label{B:cor:continuity}
No reduction from $\HN$ or from $\APS$ to $\cMBR_\CC$, or from $\HN$ to $\HtwoN$, maps each input format (fixed variables and monomial supports, coefficients varying) into a single output format by a map that is continuous in the input coefficients. Any proof that $\cMBR_\CC$ is $\HN$-hard must use operations that are discontinuous in the coefficients, such as zero tests or constructions depending on bit lengths.
\end{corollary}

The obstruction does not apply to reductions to exact rank, whose yes-sets are not closed, and with zero tests allowed there is no topological obstruction left, since a constructible set is relatively closed on a dense open subset.

\subsection{What the degree-bounded problem escapes}\label{B:ssec:escape}

For a format $\phi$ and $h\ge0$ let $Y_{\phi,h}\subseteq D_\phi$ be the set of $\tau$ such that $T_\tau$ has $\CC$-border rank $n$ with approximation degree at most $h$. It is the projection to the $\tau$-coordinates of the solution set of the polynomial system in the proof of Theorem~\ref{thm:degree-bounded}, so it is constructible by Chevalley's theorem. Moreover $Y_{\phi,h}\subseteq Y_{\phi,h+1}$ (multiply an approximation by $\eps$), and $\bigcup_hY_{\phi,h}=Y_\phi$ by Proposition~\ref{A:prop:alg-geo}.

\begin{proposition}\label{B:prop:escape}
Let $\rho$ be as in Proposition~\ref{prop:continuity}, with target $\cMBR_{\CC,h}$ and format $\phi$. If $\rho$ is a reduction, then $\rho(f_0)\in\overline{Y_{\phi,h}}\setminus Y_{\phi,h}$; in particular $Y_{\phi,h}$ is not closed in $D_\phi$, and $\rho(f_0)$ is a tensor of minimal border rank whose approximation degree exceeds $h$.
\end{proposition}

\begin{proof}
As in Proposition~\ref{prop:continuity}, $\rho(f_{1/k})\in Y_{\phi,h}$ converges to $\rho(f_0)\in D_\phi\setminus Y_{\phi,h}$. Since $\overline{Y_{\phi,h}}\cap D_\phi\subseteq Y_\phi$, the limit has minimal border rank.
\end{proof}

So for $\cMBR_{\CC,h}$, which is $\NP$-hard and in $\HN$ (Theorem~\ref{thm:degree-bounded}), the continuity obstruction holds in a format exactly when $Y_{\phi,h}$ is relatively closed there. We do not know whether it is: this would require an instance in minimal format whose approximation degree exceeds $h$ but which is a limit of instances of degree at most $h$. A coefficient-continuous reduction from $\HN$ to $\cMBR_{\CC,h}$, which would make that problem $\HN$-complete, is therefore not excluded by Proposition~\ref{prop:continuity}, but it would have to produce such instances.

\subsection{Large constants create zeros at infinity}\label{B:ssec:infinity}

Corollary~\ref{B:cor:noinfinity} reduces $\HN$ to $\cMBR_\CC$ for systems without zeros at infinity. The obvious way to remove zeros at infinity in general is a homogeneous gadget that forces some coordinate to be very large compared to the others, built with integer constants of controlled size by repeated squaring. The next lemma shows that such gadgets always acquire an unwanted zero at a coordinate point. Grenet, Koiran and Portier observed on an example that the repeated squaring trick can create unwanted roots at infinity \cite[discussion after Thm.~2]{GKP12}; the lemma shows that this happens for every gadget that forces such a ratio.

\begin{lemma}\label{B:lem:ratio}
Let $G_1,\dots,G_k$ be nonzero homogeneous forms of positive degree in $x_1,\dots,x_N$ with integer coefficients, the sum of the absolute values of the coefficients of each $G_i$ being at most $S$. If $G$ has a zero $\xi\in\CC^N$ with $|\xi_j|>S\cdot\max_{i\ne j}|\xi_i|$ for some $j$, then the coordinate vector $e_j$ is also a zero of $G$.
\end{lemma}

\begin{proof}
Put $\mu=\max_{i\ne j}|\xi_i|<|\xi_j|/S\le|\xi_j|$. Suppose some $G_i$, of degree $\delta$, has a nonzero coefficient $c$ at $x_j^\delta$. Then $|c\,\xi_j^\delta|\ge|\xi_j|^\delta$, since $c$ is a nonzero integer. Every other monomial of $G_i$ contains a variable $x_{i'}$ with $i'\ne j$, so its absolute value at $\xi$ is at most $|\xi_j|^{\delta-1}\mu<|\xi_j|^\delta/S$, and the other coefficients have absolute values summing to at most $S-|c|\le S-1$. Hence the other terms sum to less than $|\xi_j|^\delta$ in absolute value and $G_i(\xi)\ne0$, a contradiction. So no $G_i$ contains $x_j^\delta$, which says $G_i(e_j)=0$.
\end{proof}

Consequently, if a homogeneous gadget with coefficients bounded by $S$ is to force, in every solution of a positive instance, one coordinate to exceed $S$ times all others, then $e_j$ is a solution as soon as one solution exists, and if the gadget's $x_j^\delta$-coefficients do not depend on the instance, $e_j$ solves the negative instances too. Homogeneous gadgets of this form, which force doubly exponential ratios with polynomially bounded coefficients and instance-independent $x_j^\delta$-coefficients, therefore cannot serve in reductions to $\HtwoN$ or, through Theorem~\ref{thm:proj-feas}, to $\cMBR$.

\subsection{The flattening threshold: a promise class equivalent to projective feasibility}\label{B:ssec:pinned}

Theorem~\ref{thm:proj-feas} has a converse on a promise class of slice spaces at the flattening threshold, before the square-zero embedding. In this subsection $K$ is algebraically closed, and tensors $T\in K^r\otimes K^p\otimes K^q$ have $r$ independent $p\times q$ slices $T_1,\dots,T_r$ spanning $W$. Let $\cL_r$ be the set of $r$-dimensional subspaces of $K^{p\times q}$ spanned by rank-one matrices. By \cite[Prop.~6.1]{Gan26a} (statement and proof read; it is formulated with slices in the third factor), $\rk(T)=r$ if and only if $W\in\cL_r$, and $\bR(T)=r$ if and only if $W\in\overline{\cL_r}$, the Zariski closure in the Grassmannian. Since the flattening gives $\bR(T)\ge r$, the question $\bR(T)\le r$ is about $W$ only.

\begin{definition}\label{B:def:pin}
$\PinBR_K$ is the problem: given $p\times q$ matrices $b_1,\dots,b_{r-1}$ in factored form $b_i=u_iv_i^{\mathsf T}$ and a matrix $H$, all with entries in the prime field, such that $b_1,\dots,b_{r-1},H$ are independent, decide whether $\bR(T)\le r$ over $K$ for the tensor $T$ with these slices. Put $B=\spn(b_1,\dots,b_{r-1})$ and $W=B\oplus KH$. The class $P_{\rm fin}$ consists of the instances such that the rank-one points of $B$ are exactly $[b_1],\dots,[b_{r-1}]$, each simple in $B$, and $\Pi=P_{\rm fin}\cup\{\rk(T)=r\}$.
\end{definition}

\begin{lemma}[tangent lemma]\label{B:lem:tangentcurve}
Let $b_1,\dots,b_{r-1}$ be independent rank-one matrices, $1\le i<r$, and $\theta\in\tT_{b_i}\setminus B$. Then any tensor whose slices form a basis of $B\oplus K\theta$ has border rank at most $r$, with approximation degree at most $1$.
\end{lemma}

\begin{proof}
Border rank and approximation degree are invariant under a change of basis of the slice factor, so take the slices $b_1,\dots,b_{r-1},\theta$, that is $T=\sum_{j<r}e_j\otimes b_j+e_r\otimes\theta$. Write $b_i=uv^{\mathsf T}$ and $\theta=xv^{\mathsf T}+uy^{\mathsf T}$. Then
\[
e_r\otimes(u+\eps x)(v+\eps y)^{\mathsf T}-(e_r-\eps e_i)\otimes uv^{\mathsf T}+\sum_{j\ne i,\,j<r}\eps\,e_j\otimes b_j=\eps\,T+\eps^2\,e_r\otimes xy^{\mathsf T},
\]
a sum of $r$ terms of rank at most one.
\end{proof}

\begin{theorem}\label{B:thm:pfin}
For instances in $P_{\rm fin}$,
\[
\bR(T)\le r\iff\Big[\exists z\in K^{r-1}:\ \rk\big(H+\textstyle\sum_iz_ib_i\big)\le1\Big]\ \text{ or }\ \Big[\exists i<r:\ W\cap\tT_{b_i}\ne Kb_i\Big].
\]
The first alternative is $\rk(T)=r$, and the second is decided in polynomial time by linear algebra over the prime field. On $P_{\rm fin}$ every instance of border rank $r$ has approximation degree at most $1$.
\end{theorem}

\begin{proof}
($\Leftarrow$) If $H+\sum z_ib_i$ has rank one, it is a rank-one point of $W$ outside $\PP(B)$, so $W\in\cL_r$ and $\rk(T)=r$ (approximation degree $0$). If $W\cap\tT_{b_i}$ contains $\theta\notin Kb_i$, then $\theta\notin B$, because $B\cap\tT_{b_i}=Kb_i$ by simplicity in $B$; Lemma~\ref{B:lem:tangentcurve} applies to $W=B\oplus K\theta$.

($\Rightarrow$) Suppose $W\in\overline{\cL_r}$. By the algebraic collision lemma \cite[Lemma~6.4]{Gan26a} (statement and proof read), either $W$ has $r$ distinct rank-one points, or some rank-one point $[P]$ of $W$ is not simple (a nonzero projective tangent vector there is exactly an element of $(W\cap\tT_P)\setminus KP$, by Lemma~\ref{B:lem:tangent}). In the first case at most $r-1$ of the points lie in $\PP(B)$, so one rank-one point $P=\lambda H+\sum z_ib_i$ has $\lambda\ne0$, and the first alternative holds. In the second case either $P\notin B$, and the first alternative holds as before, or $[P]=[b_i]$ for some $i$, and the second alternative holds.

The first alternative is $\rk(T)=r$ by \cite[Prop.~6.1]{Gan26a}. For the second, $W$ and $\tT_{b_i}$ are given by explicit spanning sets over the prime field (the slices, and the matrices $e_jv_i^{\mathsf T}$, $u_ie_k^{\mathsf T}$), so $\dim(W\cap\tT_{b_i})=\dim W+\dim\tT_{b_i}-\dim(W+\tT_{b_i})$ is computed by Gaussian elimination, and the alternative says that it exceeds $1$. Approximation degree: the first alternative gives degree $0$ and the second degree $1$ by Lemma~\ref{B:lem:tangentcurve}.
\end{proof}

\paragraph{The reverse system.} Write $X(z)=\sum_{k\le r}z_kT_k$ with $T_k=b_k$ for $k<r$ and $T_r=H$. Every two-rowed minor of $X(z)$ is a quadratic form $\Phi(z)=\sum_{k\le k'}\Phi_{kk'}z_kz_{k'}$, and $\Phi_{kk}=0$ for $k<r$ because $b_k$ has rank one. Introduce variables $y_{kk'}=y_{k'k}$ for $k\ne k'$ and one variable $y_{rr}$; call an index pair \emph{admissible} if its variable exists. Let $\mathcal Y(T)$ be the system of homogeneous quadrics consisting of the squares of the linear forms $\sum_{k<k'}\Phi_{kk'}y_{kk'}+\Phi_{rr}y_{rr}$, one for each minor $\Phi$, and the binomials $y_{kk'}y_{jj'}-y_{kj}y_{k'j'}$ for all quadruples $(k,k',j,j')$ such that the four pairs involved are admissible. It has $O(r^2)$ variables and is computed in polynomial time. (Squaring a linear form does not change its zero set.)

\begin{theorem}\label{B:thm:reverse}
For instances in $\Pi$, $\bR(T)\le r$ if and only if $\mathcal Y(T)$ has a nonzero zero over $K$.
\end{theorem}

\begin{proof}
Note first that for $w\in K^r$ and $i<r$, the differential of a minor $\Phi$ at $e_i$ is $d\Phi_{e_i}(w)=\sum_{k\ne i}\Phi_{ik}w_k$ (using $\Phi_{ii}=0$), so by Lemma~\ref{B:lem:tangent}(1) the matrix $X(w)$ lies in $\tT_{b_i}$ if and only if $\sum_{k\ne i}\Phi_{ik}w_k=0$ for every minor $\Phi$.

($\Rightarrow$) If $\rk(T)=r$, there is a rank-one point $X(z)$ with $z_r=1$; then $y_{kk'}=z_kz_{k'}$ is a nonzero zero, since $\Phi(z)=0$ for every minor. Otherwise the instance lies in $P_{\rm fin}$ and Theorem~\ref{B:thm:pfin} gives $\theta=X(w)\in W\cap\tT_{b_i}\setminus Kb_i$. Subtracting a multiple of $b_i$ we may assume $w_i=0$, and then $w\ne0$. Put $y_{ik}=y_{ki}=w_k$ for $k\ne i$ and all other variables $0$, including $y_{rr}$. The linear forms vanish by the remark above. The only nonzero variables are the $y_{ik}$, $k\ne i$. In an imposed binomial $y_{kk'}y_{jj'}-y_{kj}y_{k'j'}$, suppose the left product is nonzero, so $i\in\{k,k'\}$ and $i\in\{j,j'\}$. If $k=j=i$ or $k'=j'=i$, the pair $(k,j)$ or $(k',j')$ is $(i,i)$, which is not admissible since $i<r$; so this binomial is not imposed. If $k=j'=i$ or $k'=j=i$, both products are $y_{ik'}y_{ij}$, respectively $y_{ki}y_{ij'}$, and the binomial vanishes. The same argument applies when the right product is nonzero. So all binomials vanish.

($\Leftarrow$) Let $y\ne0$ be a zero. If $\rk(T)=r$ there is nothing to prove, so assume the instance is in $P_{\rm fin}$.

\emph{Case $y_{rr}\ne0$.} Scale $y_{rr}=1$ and put $z_k=y_{kr}$ for $k<r$, $z_r=1$. The binomial for $(k,r,k',r)$ gives $y_{kk'}=z_kz_{k'}$ for distinct $k,k'<r$. Then the linear forms give $\Phi(z)=0$ for every minor, so $X(z)$ is a nonzero matrix of rank at most one with $z_r\ne0$, and $\bR(T)\le\rk(T)=r$.

\emph{Case $y_{rr}=0$.} Let $\Gamma$ be the graph on $\{1,\dots,r\}$ with an edge $kk'$ when $y_{kk'}\ne0$; it has an edge. Two edges $kr,k'r$ with $k\ne k'$ are impossible, by the binomial $y_{kr}y_{k'r}=y_{kk'}y_{rr}=0$. If $\Gamma$ has a triangle, it avoids $r$; renumber it as $1,2,3$ and rescale $y$ so that $y_{23}=y_{12}y_{13}$. Put $z_1=1$ and $z_k=y_{1k}$ for $k\ne1$. The binomials for $(1,k,2,3)$, $(1,k,3,2)$ and $(1,k,2,k')$ give successively $y_{k3}=z_kz_3$, $y_{k2}=z_kz_2$ and $y_{kk'}=z_kz_{k'}$ for all distinct $k,k'\ne1$, and the binomial for $(1,r,2,r)$ gives $z_2z_r^2=0$, so $z_r=0$. Then $\Phi(z)=0$ for all minors, and $X(z)\in B$ is a rank-one matrix with at least three nonzero coordinates $z_1,z_2,z_3$, so it is not one of the $b_i$; this contradicts $P_{\rm fin}$. If $\Gamma$ has two disjoint edges $kk'$, $jj'$, the binomials for $(k,k',j,j')$ and $(k,k',j',j)$ make $kj,k'j',kj',k'j$ edges, and $k,k',j$ form a triangle. So $\Gamma$ has pairwise intersecting edges and no triangle, hence is a star; its centre can be taken to be some $i<r$ (two edges at $r$ are excluded, and an edge has an endpoint $<r$). Put $w_k=y_{ik}$ for $k\ne i$ and $w_i=0$. Then $w\ne0$, the linear forms say $\sum_{k\ne i}\Phi_{ik}w_k=0$, so $X(w)\in W\cap\tT_{b_i}$, and $X(w)\notin Kb_i$ because $w_i=0$ and the slices are independent. Theorem~\ref{B:thm:pfin} gives $\bR(T)\le r$.
\end{proof}

Let $\QPF_K$ be projective feasibility over $K$ of homogeneous quadrics with coefficients in the prime field.

\begin{theorem}\label{B:thm:pin-equiv}
$\PinBR_K$ restricted to the promise class $\Pi$ and $\QPF_K$ are equivalent under deterministic polynomial-time many-one reductions, the forward reduction having all its images in $\Pi$. Consequently, through $\Pi$, $\HtwoN_{\rm dense}$ over $K$, $\QPF_K$ and $\PinBR_K|_\Pi$ are all equivalent, and for $K=\CC$ the problem $\PinBR_\CC|_\Pi$ is $\NP$-hard and lies in $\HN$, hence in AM under GRH and in the counting hierarchy.
\end{theorem}

\begin{proof}
$\PinBR_K|_\Pi\le_m\QPF_K$ is Theorem~\ref{B:thm:reverse}.

For the converse let $Q$ be quadrics in $x_1,\dots,x_N$. Let $Z$ be an $N\times N$ matrix of variables and $Q^{\rm col}$ the quadrics in the $N^2$ variables $z=(z_{ij})$ consisting of the two-rowed minors of $Z$ and $Q(Z_{\cdot j})$ for every column $j$. A nonzero zero $Z$ has rank one, $Z=xu^{\mathsf T}$ with $x,u\ne0$, and $Q(Z_{\cdot j})=u_j^2Q(x)$, so $Q(x)=0$; conversely a zero $x\ne0$ of $Q$ with $x_i\ne0$ gives the zero $Z=xe_i^{\mathsf T}$, with $\operatorname{tr}Z=x_i\ne0$. Let $A=A(Q^{\rm col})$ be the graph space of \S\ref{B:ssec:graph}, indexed by pairs $(ij)$, and let $\lambda$ be the linear form on $A$ given by $\lambda(\diag(S,\dots))=\sum_{i,j}S_{(ii),(jj)}$, so that $\lambda(\diag(zz^{\mathsf T},0,\dots))=(\operatorname{tr}Z)^2$. The standard basis element $G_0=G_{(11),(11)}$ has $\lambda(G_0)=1$, and $K_0=\ker\lambda$ has the basis $G_\alpha-\lambda(G_\alpha)G_0$, $\alpha\ne(11),(11)$. Apply Lemma~\ref{lem:lift} to $K_0\subseteq A$ with the factorisations $M=M\cdot I^{\mathsf T}$, and output the pinned instance with $b$'s the lifted matrices $B_{j,f}$ (with their factorisations $u_{j,f}v_{j,f}^{\mathsf T}$) and $H=G_0$. By (L2) these are independent and $W=\spn\{B_{j,f}\}\oplus KG_0$ contains $A$; the construction is polynomial.

If $Q$ has a nonzero zero, $P=\diag(zz^{\mathsf T},0,\dots)$ with $z=xe_i^{\mathsf T}$ as above is a rank-one element of $A\subseteq W$ (Lemma~\ref{B:lem:graph}) with $\lambda(P)\ne0$, so $P\notin\spn\{B_{j,f}\}$, whose intersection with the original block is $K_0$ by (L2). Hence $W$ has a basis of rank-one matrices, $\rk(T)=r$, and the instance is a yes-instance in $\Pi$. If $Q$ has no nonzero zero, $A$ has no rank-one point, so by (L3) the rank-one points of $W$, and hence of $B=\spn\{B_{j,f}\}$, are exactly the $B_{j,f}$, each simple in $W$ and therefore in $B$. So the instance is in $P_{\rm fin}$, neither alternative of Theorem~\ref{B:thm:pfin} holds, and $\bR(T)>r$.

The remaining equivalences use Lemma~\ref{B:lem:veronese} in one direction and the inclusion of $\QPF_K$ in $\HtwoN_{\rm dense}$ in the other. For $K=\CC$: $\QPF_\CC$ is $\NP$-hard (it contains the gadgets of Lemmas~\ref{B:lem:nae} and~\ref{B:lem:colour}) and reduces to $\HN$ \cite[Prop.~1]{GKP12} (for instance, a nonzero $x$ is one for which $\sum_i\lambda_ix_i=1$ is solvable in new unknowns $\lambda_i$); the upper bounds are those quoted in Theorem~\ref{thm:degree-bounded}.
\end{proof}

\begin{corollary}\label{B:cor:pin-HN}
Over $\CC$, there is a reduction from $\HN$ to $\PinBR_\CC$ with all images in $\Pi$ if and only if $\HN\le_m\HtwoN_{\rm dense}$. The latter is open; the obstruction is the presence of zeros at infinity, not border rank.
\end{corollary}

\begin{proof}
Compose with the two reductions of Theorem~\ref{B:thm:pin-equiv} and with Lemma~\ref{B:lem:veronese}.
\end{proof}

\begin{remark}\label{B:rem:blind}
Some promise is needed for a test that reads only the slice space's minor ideal. Take $p=4$, $q=3$, rows indexed by $\epsilon_1,x_1,x_2,x_3$ and columns by $g_1,g_2,g_3$, pinned matrices $b_1=\epsilon_1g_1^{\mathsf T}$, $b_2=\epsilon_1g_2^{\mathsf T}$, and $H^{\rm yes}=x_1g_1^{\mathsf T}+x_2g_2^{\mathsf T}$, $H^{\rm no}=H^{\rm yes}+x_3g_3^{\mathsf T}$. In both cases the two-rowed minors of $z_1b_1+z_2b_2+z_3H$ span $\langle z_1z_3,z_2z_3,z_3^2\rangle$, so the two instances have the same ideal of minors and the same reverse system. But $(\epsilon_1+tx_1)g_1^{\mathsf T}+(\epsilon_1+tx_2)g_2^{\mathsf T}-\epsilon_1(g_1+g_2)^{\mathsf T}=tH^{\rm yes}$ shows that the first space is a limit of spans of three rank-one matrices, so $\bR=3$, while for $H^{\rm no}$ the flattening along the rows has rank $4$, so $\bR\ge4$. Neither instance is in $\Pi$: the rank-one points of $B$ form a line.
\end{remark}

The concise square-zero problem has no analogue of Theorem~\ref{B:thm:reverse}: the soundness argument of Proposition~\ref{B:prop:dichotomy}(2) uses only that the rank-one points are few and simple, while the completeness direction requires the slice space to lie in the closure of circuit spaces, a condition with no known projective description of polynomial size. Whether $\cMBR_K\le_m\HtwoN$ holds is open.
% Writer C. Section 8: commuting matrices and Quot schemes.
\section{Commuting matrices and Quot schemes}\label{sec:commuting}

In this section and the next, $K$ is an algebraically closed field of arbitrary characteristic, varieties are reduced schemes of finite type over $K$, and closures are Zariski closures. We first record the commuting-matrix form of the hardness theorem, and then study the principal component on square-zero tuples in every format: pairs, triples and quadruples, the dependence on the generated algebra, direct summands, and Quot schemes.

\subsection{Conventions}\label{C:sec:conv}

We use limits along formal arcs. Throughout, $O$ denotes a complete discrete valuation ring containing $K$, with residue field $K$, fraction field $F$ and uniformiser $s$; for instance $O=K[[s]]$. For a variety $X$ and $x\in X(O)$ we write $x(0)\in X(K)$ for the reduction of $x$ and call it the \emph{limit} of the $F$-point $x$.

\begin{lemma}[curve selection]\label{C:lem:arc}
Let $\varphi\colon Y\to X$ be a morphism of varieties over $K$ and $x\in X(K)$. Then $x\in\overline{\varphi(Y)}$ if and only if there are a ring $O$ as above and $y\in Y(F)$ such that $\varphi(y)\in X(O)$ and $\varphi(y)(0)=x$.
\end{lemma}

\begin{proof}
If $\varphi(y)\in X(O)$, the morphism $\Spec O\to X$ sends the generic point into the closed subscheme $\overline{\varphi(Y)}$, hence factors through it, and so does the closed point. Conversely, replace $Y$ by an irreducible component whose image has $x$ in its closure. Then $Z=\overline{\varphi(Y)}$ is irreducible, and by Chevalley's theorem $\varphi(Y)$ contains a dense open subset $V$ of $Z$. Through every point of an irreducible variety passes an irreducible curve meeting a prescribed nonempty open subset; take such a curve $C\subseteq Z$ through $x$ meeting $V$. Let $\tilde C\to C$ be the normalisation and $c$ a point over $x$. The completed local ring of $\tilde C$ at $c$ is $K[[t]]$, and $\Spec K((t))\to C$ hits the generic point $\eta$ of $C$, which lies in $V$. The fibre $\varphi^{-1}(\eta)$ is a nonempty scheme of finite type over $\kappa(\eta)\subseteq K((t))$, so it has a point over a finite extension of $K((t))$. Let $F$ be that extension and $O$ the integral closure of $K[[t]]$ in $F$, a complete discrete valuation ring with residue field $K$.
\end{proof}

\paragraph{Commuting tuples.} Let $C_r(n)\subseteq\End(K^n)^r$ be the variety of commuting $r$-tuples and $Z_{r,n}\subseteq C_r(n)$ the principal component, the closure of the simultaneously diagonalisable tuples. A tuple is \emph{principal} if it lies in $Z_{r,n}$. For a tuple $X$ put $T_X=e_0\otimes\mathrm{Id}+\sum_{k=1}^re_k\otimes X_k\in K^{r+1}\otimes\End(K^n)$.

\begin{lemma}\label{C:lem:principal-basic}
\begin{enumerate}
\item $Z_{r,n}$ is stable under simultaneous conjugation, under transposition of all matrices, and under the action of $\GL_r$ on tuples by linear combinations. A block-diagonal sum of principal tuples is principal.
\item If $X\in Z_{r,n}$, the unital algebra $K[X_1,\dots,X_r]$ has dimension at most $n$.
\item If $X\in Z_{r,n}$, then $\bR(T_X)\le n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Each operation preserves simultaneous diagonalisability and is continuous. (2) For commuting matrices the algebra they generate is spanned by the monomials $X^\alpha$ with $|\alpha|\le n^2$, since the spans of monomials of degree at most $d$ increase with $d$ and stabilise as soon as they stop growing. The condition that these finitely many matrices span a space of dimension at most $n$ is closed, and it holds for diagonalisable tuples, which lie in an $n$-dimensional diagonal algebra. (3) If $X_k=PD_kP^{-1}$ with $D_k=\mathrm{diag}(d_{k1},\dots,d_{kn})$, then $T_X=\sum_{j=1}^n(e_0+\sum_kd_{kj}e_k)\otimes PE_{jj}P^{-1}$ has rank at most $n$. Border rank at most $n$ is a closed condition.
\end{proof}

\paragraph{Square-zero tuples in every format.} Let $M_0=K^a$, $M_1=K^b$, $n=a+b$ and $\tau=(\tau_1,\dots,\tau_r)\in\Hom(M_0,M_1)^r$, also read as a tensor in $K^r\otimes M_0^*\otimes M_1$. The tuple $\iota(\tau)=(\iota(\tau_1),\dots,\iota(\tau_r))$ is commuting with all products zero, and every commuting tuple whose pairwise products, squares included, all vanish is conjugate to some $\iota(\tau)$: take $M_1$ to be the common kernel and $M_0$ any complement. We call $\iota(\tau)$, or the module $M(\tau)=M_0\oplus M_1$ over $K[y_1,\dots,y_r]$ on which $y_k$ acts by $\iota(\tau_k)$, \emph{principal} if $\iota(\tau)\in Z_{r,n}$. In the minimal format $n=r+1$ with linearly independent slices this is the notion of Section~\ref{sec:prelim}, and $T_{\iota(\tau)}=T_\tau$. We write $U_0=\spn(\tau_k)$.

\begin{corollary}\label{C:cor:commuting-hard}
Under the input conventions of Theorem~\ref{thm:main-hard}, the following problem is NP-hard: given a tuple of commuting matrices with all pairwise products zero, decide whether it lies in the principal component of the commuting variety. It is NP-hard already on the tuples $\iota(\tau)$ of minimal format with linearly independent slices.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:criterion}, for $\tau$ of minimal format with independent slices, $\bR(T_\tau)=n$ holds if and only if $\iota(\tau)\in Z_{r,n}$. The map $\tau\mapsto\iota(\tau)$ is computable in polynomial time, so Theorem~\ref{thm:main-hard} applies.
\end{proof}

Both $n$ and the number $r=n-1$ of matrices grow with the input. Section~\ref{C:sec:bounded} explains why a bounded number of matrices requires different modules.

\subsection{Zero-sum decompositions}\label{C:sec:zerosum}

For $a,b,r\ge0$ let $\cQ_r(a,b)\subseteq K^r\otimes\Hom(M_0,M_1)$ be the set of tensors $\sum_{k=1}^{n}c_k\otimes R_k$ with $c_k\in K^r$, $\rk R_k\le1$ and $\sum_kR_k=0$, and let $\cP_r(a,b)$ be its closure; these are the sets of Section~\ref{sec:criterion}. By Theorem~\ref{thm:zerosum}, $\iota(\tau)$ is principal if and only if $\tau\in \cP_r(a,b)$ (for $a=0$ or $b=0$ both sides hold trivially). The sufficiency half rests on Lemma~\ref{A:lem:dilation}. We record it again in the following form, with the idempotents made explicit, because Section~\ref{sec:hilbert} uses it for a different module.

\begin{lemma}[zero-sum dilation]\label{C:lem:dilation}
Let $P_0,P_1$ be vector spaces of dimensions $a,b$, put $N=a+b$, and let $R_1,\dots,R_N\in\Hom(P_0,P_1)$ have rank at most one with $\sum_kR_k=0$. There are orthogonal rank-one idempotents $e_1,\dots,e_N\in\End(P_0\oplus P_1)\otimes F$, with $F=K((t))$ and $\sum_ke_k=\mathrm{Id}$, and an integer $m\ge1$, such that each $t^me_k$ has entries in $K[[t]]$ and reduces to $\iota(R_k)$ at $t=0$.
\end{lemma}

\begin{proof}
Write $R_k=\gamma_k\beta_k^{\mathsf T}$ with $\gamma_k\in P_1$, $\beta_k\in P_0^*$ (one of them zero if $R_k=0$). Let $B$ be the $a\times N$ matrix with columns $\beta_k$ and $\Gamma$ the $b\times N$ matrix with columns $\gamma_k$. Then $\Gamma B^{\mathsf T}=\sum_kR_k=0$, so the row space of $B$ is orthogonal to the row space of $\Gamma$ for the standard bilinear form on $K^N$. Since $\dim\mathrm{row}(B)\le a$ and $\dim\mathrm{row}(\Gamma)^\perp\ge N-b=a$, there is $X$ with $\mathrm{row}(B)\subseteq X\subseteq\mathrm{row}(\Gamma)^\perp$ and $\dim X=a$. Then $Y=X^\perp$ has dimension $b$ and contains $\mathrm{row}(\Gamma)$. Let $H$ and $G$ have rows forming bases of $X$ and $Y$, and put $B_t=B+tH$, $\Gamma_t=\Gamma+tG$. Their rows lie in $X$ and $Y$, so $\Gamma_tB_t^{\mathsf T}=0$. A maximal minor of $B_t$ is a polynomial in $t$ whose top coefficient is the corresponding minor of $H$, so over $F$ the matrix $B_t$ has rank $a$ and $\Gamma_t$ has rank $b$. Hence $\mathrm{row}(B_t)=X_F$ and $\ker\Gamma_t=Y_F^\perp=X_F$, where $\ker\Gamma_t\subseteq F^N$ is the space of column vectors killed by $\Gamma_t$.

We claim that $B_t^{\mathsf T}\hat X+\hat Q\Gamma_t=I_N$ has a solution with $\hat X$ an $a\times N$ and $\hat Q$ an $N\times b$ matrix over $F$. Choose a linear map $\Pi\colon F^N\to\mathrm{col}(B_t^{\mathsf T})=X_F$ that is the identity on $\ker\Gamma_t=X_F$. The columns of $\Pi$ lie in $\mathrm{col}(B_t^{\mathsf T})$, so $\Pi=B_t^{\mathsf T}\hat X$ for some $\hat X$. The map $I-\Pi$ kills $\ker\Gamma_t$, so its rows lie in $(\ker\Gamma_t)^\perp=\mathrm{row}(\Gamma_t)$, and $I-\Pi=\hat Q\Gamma_t$ for some $\hat Q$. Let $x_k\in P_0\otimes F$ be the columns of $\hat X$ and $q_k\in P_1^*\otimes F$ the rows of $\hat Q$, and let $\beta_k^t,\gamma_k^t$ be the columns of $B_t,\Gamma_t$. Then $\beta^t_i(x_j)+q_i(\gamma^t_j)=\delta_{ij}$.

Choose $m$ larger than the pole orders of all $x_k,q_k$ at $t=0$, put $\sigma=t^m$, $w_k=(\sigma x_k,\gamma^t_k)$ and $z_k=(\beta^t_k,\sigma q_k)\in(P_0\oplus P_1)^*\otimes F$. Then $z_i(w_j)=\sigma\delta_{ij}$, so $e_k=\sigma^{-1}w_kz_k^{\mathsf T}$ are orthogonal rank-one idempotents, and $N$ of them sum to the identity. In block form, with $P_0$ first,
\[
t^me_k=w_kz_k^{\mathsf T}=\begin{pmatrix}\sigma x_k\beta^{t\mathsf T}_k&\sigma^2x_kq_k^{\mathsf T}\\ \gamma^t_k\beta^{t\mathsf T}_k&\sigma\gamma^t_kq_k^{\mathsf T}\end{pmatrix},
\]
which has entries in $K[[t]]$ and reduces to $\iota(\gamma_k\beta_k^{\mathsf T})=\iota(R_k)$.
\end{proof}

\begin{lemma}\label{C:lem:P-basic}
Let $n=a+b$.
\begin{enumerate}
\item $\cP_r(a,b)$ is closed and stable under $\GL(M_0)\times\GL(M_1)\times\GL_r$, and transposition $\tau\mapsto\tau^{\mathsf T}$ maps $\cP_r(a,b)$ onto $\cP_r(b,a)$.
\item If $\bR(\tau)\le\max(a,b)$, then $\tau\in \cP_r(a,b)$, so $\iota(\tau)$ is principal.
\item If $\tau\in \cP_r(a,b)$, then $\dim U_0\le n-1$ and $\bR(\tau)\le n-1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The group and transposition preserve rank and zero sums. (2) Let $\tau'=\sum_{k=1}^\rho c_k\otimes R_k$ with $\rho\le\max(a,b)$ and $\rk R_k=1$. The matrix $-\sum_kR_k$ has rank at most $\min(a,b)$, so it is a sum of at most $\min(a,b)$ matrices $R'_j$ of rank one. The $R_k$ and $R'_j$, padded by zero matrices to $n$ terms and with zero coefficient vectors for the $R'_j$, show $\tau'\in \cQ_r(a,b)$. Since $\tau$ is a limit of such $\tau'$, it lies in $\cP_r(a,b)$. (3) For $\tau=\sum_kc_k\otimes R_k\in \cQ_r(a,b)$ we have $\tau=\sum_{k<n}(c_k-c_n)\otimes R_k$, so $\rk\tau\le n-1$ and $U_0\subseteq\spn(R_1,\dots,R_{n-1})$. Both conditions are closed.
\end{proof}

Part (3) is the square-zero case of Lemma~\ref{C:lem:principal-basic}(2): $\dim K[\iota(\tau)]=1+\dim U_0$.

\subsection{Square-zero pairs and triples}\label{C:sec:pairs}

\begin{lemma}\label{C:lem:twosided}
Let $\tau=(\tau_1,\tau_2,\tau_3)$ and suppose there are commuting pairs $(Y_2,Y_3)$ in $\End(M_1)$ and $(X_2,X_3)$ in $\End(M_0)$, both principal, with $\tau_i=Y_i\tau_1+\tau_1X_i$ for $i=2,3$. Then $\tau\in \cP_3(a,b)$.
\end{lemma}

\begin{proof}
Let $(Y_2,Y_3)$ be diagonal in a basis $(p_j)$ of $M_1$, with eigenvalues $\mu_{ij}$, and $(X_2,X_3)$ diagonal in a basis $(f_k)$ of $M_0$, with eigenvalues $\nu_{ik}$; let $(p_j^*)$, $(f_k^*)$ be the dual bases. The $n$ matrices $Q_j=p_j\,(p_j^*\circ\tau_1)$ and $R_k=-(\tau_1f_k)\,f_k^*$ have rank at most one and sum to $\tau_1-\tau_1=0$. Moreover $\tau_1=\sum_jQ_j$ and $Y_i\tau_1+\tau_1X_i=\sum_j\mu_{ij}Q_j-\sum_k\nu_{ik}R_k$. So the morphism $\Phi\colon(Y_2,Y_3,X_2,X_3)\mapsto(\tau_1,Y_2\tau_1+\tau_1X_2,Y_3\tau_1+\tau_1X_3)$ maps pairs of simultaneously diagonalisable pairs into $\cQ_3(a,b)$. It therefore maps $Z_{2,b}\times Z_{2,a}$ into $\cP_3(a,b)$, and $\tau$ is in the image.
\end{proof}

\begin{theorem}\label{thm:pairs-triples}
Over every algebraically closed field:
\begin{enumerate}
\item every commuting pair of $n\times n$ matrices whose pairwise products, squares included, vanish lies in $Z_{2,n}$; equivalently $\cP_2(a,b)=K^2\otimes\Hom(M_0,M_1)$ for all $a,b$;
\item every square-zero triple $\iota(\tau_1,\tau_2,\tau_3)$ of format $(a,b)$ is principal, equivalently $\cP_3(a,b)$ is the whole space, when $a=b$, or $|a-b|=1$, or $\max(a,b)\ge2\min(a,b)$.
\end{enumerate}
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:zerosum} it suffices to prove the statements about $\cP_r(a,b)$. By Lemma~\ref{C:lem:P-basic}(1) we may assume $a\le b$, and it suffices to find a subset of $\cP_r(a,b)$ whose $\GL(M_0)\times\GL(M_1)$-saturation is dense. If $a=0$ there is nothing to prove.

(1) Write $\tau=(\sigma_1,\sigma_2)$. Pairs with $\sigma_1$ injective are dense, and up to the group action $\sigma_1=\binom{I_a}{0}$ and $\sigma_2=\binom{E}{G}$ with $E$ of size $a\times a$. It suffices to treat $E$ with $a$ distinct eigenvalues, a dense condition. Put $Y=\begin{pmatrix}E&0\\G&D\end{pmatrix}\in\End(M_1)$, with $D$ diagonal with distinct entries different from the eigenvalues of $E$. Then $Y$ has $b$ distinct eigenvalues $\mu_j$, so it is diagonalisable, and $Y\sigma_1=\sigma_2$. Let $(p_j)$ be an eigenbasis of $Y$ and $(f_k)$ any basis of $M_0$. As in the proof of Lemma~\ref{C:lem:twosided}, the $n$ matrices $p_j(p_j^*\sigma_1)$ and $-(\sigma_1f_k)f_k^*$ have rank at most one and sum to zero, and with the coefficient vectors $(1,\mu_j)$ for the former and $(0,0)$ for the latter they give $(\sigma_1,Y\sigma_1)=(\sigma_1,\sigma_2)$. So $(\sigma_1,\sigma_2)\in \cQ_2(a,b)$.

(2) Case $a=b$. Tuples with $\tau_1$ invertible are dense. Then $\tau_2=0\cdot\tau_1+\tau_1(\tau_1^{-1}\tau_2)$ and $\tau_3=(\tau_3\tau_1^{-1})\tau_1+\tau_1\cdot0$. The pairs $(0,\tau_3\tau_1^{-1})$ and $(\tau_1^{-1}\tau_2,0)$ are principal, since every matrix is a limit of matrices with distinct eigenvalues. Apply Lemma~\ref{C:lem:twosided}.

Case $b=a+1$. Up to the group action $\tau_1=\binom{I_a}{0}$ and $\tau_i=\binom{A_i}{c_i}$ for $i=2,3$, with $c_i$ a row vector. The following conditions are open and nonempty in $(A_3,c_3)$: $A_3$ has $a$ distinct nonzero eigenvalues, and $c_3$ is cyclic for $A_3$, meaning that $c_3,c_3A_3,\dots,c_3A_3^{a-1}$ form a basis (take $A_3$ diagonal with distinct nonzero entries and $c_3=(1,\dots,1)$, by Vandermonde). Under them $p\mapsto c_3p(A_3)$ is a bijection from polynomials of degree less than $a$ onto row vectors, so there is $p$ with $c_3p(A_3)=c_2A_3$. Put
\[
Y_3=\begin{pmatrix}A_3&0\\c_3&0\end{pmatrix},\qquad Y_2=\begin{pmatrix}p(A_3)&0\\c_2&0\end{pmatrix},\qquad X_3=0,\qquad X_2=A_2-p(A_3).
\]
Then $Y_2Y_3=\begin{pmatrix}p(A_3)A_3&0\\c_2A_3&0\end{pmatrix}=Y_3Y_2$, and $Y_i\tau_1+\tau_1X_i=\tau_i$. The matrix $Y_3$ is block triangular with eigenvalues those of $A_3$ together with $0$, all distinct, so it is diagonalisable, and $Y_2$, which commutes with it, is diagonal in the same basis. The pair $(X_2,0)$ is principal. Apply Lemma~\ref{C:lem:twosided}.

Case $b\ge2a$. Tuples with $\tau_1$ injective and $\tau_1(M_0)\cap\tau_3(M_0)=0$ are dense. Put $W_1=\tau_1(M_0)$, choose a complement $W_2\supseteq\tau_3(M_0)$, with projections $\pi_1,\pi_2$, and let $\tau_1^{-1}\colon W_1\to M_0$ be the inverse. Put $X_2=\tau_1^{-1}\pi_1\tau_2$, $X_3=0$, and $Y_i=\pi_2\tau_i\tau_1^{-1}\pi_1$ for $i=2,3$. Then $Y_2\tau_1+\tau_1X_2=\pi_2\tau_2+\pi_1\tau_2=\tau_2$ and $Y_3\tau_1=\pi_2\tau_3=\tau_3$. The pair $(Y_2,Y_3)$ is the square-zero pair $\iota(\pi_2\tau_2\tau_1^{-1},\pi_2\tau_3\tau_1^{-1})$ on $W_1\oplus W_2$, of format $(a,b-a)$, so it is principal by (1). Apply Lemma~\ref{C:lem:twosided}.
\end{proof}

\begin{remark}\label{C:rem:triples-open}
The triples not covered are those with $2\le|a-b|<\min(a,b)$; the smallest formats are $(3,5)$ and $(5,3)$, with $n=8$. For pairs, part (1) also follows in characteristic zero from the irreducibility of the commuting variety of pairs \cite{MT55,Ger61}, see \cite[Introduction]{JS21}; the proof above is characteristic-free and stays inside the square-zero class. For triples in characteristic zero, \cite[Introduction]{JS21} reports that $C_3(n)$ is irreducible for $n\le10$ (\v{S}ivic) and reducible for $n\ge29$ (Holbrook--Omladi\v{c}); with Theorem~\ref{thm:pairs-triples} the first square-zero triples whose principality is unknown in characteristic zero are therefore those of formats $(4,7)$ and $(7,4)$. In Lemma~\ref{C:lem:twosided} there are $2a^2+2b^2$ unknowns $(Y_2,Y_3,X_2,X_3)$ against at most $(a+b)^2$ scalar equations, so a naive count does not exclude solutions in any format; but the commutation conditions are quadratic and we could not solve them in the remaining range.
\end{remark}

\subsection{Square-zero quadruples}\label{C:sec:quadruples}

\begin{proposition}\label{prop:quadruples}
For all $a,b\ge1$ and $r\ge1$,
\[
\dim \cP_r(a,b)\le a^2+ab+b^2+(r-1)(a+b)-r-1 .
\]
Consequently the generic square-zero $r$-tuple of format $(a,b)$ is not principal whenever $a^2+ab+b^2+(r-1)(a+b)-r-1<rab$. For $r=4$ this holds when $a=b\ge6$ and when $\{a,b\}=\{5,6\}$; for each fixed $r\ge4$ it holds for $a=b$ large. For $r=3$ the bound never decides anything.
\end{proposition}

\begin{proof}
Let $\mathcal Z\subseteq\Hom(M_0,M_1)^n$ be the set of $n$-tuples of matrices of rank at most one with zero sum. It is the image of $\mathcal V=\{(\Gamma,B)\in K^{b\times n}\times K^{a\times n}:\Gamma B^{\mathsf T}=0\}$ under $(\Gamma,B)\mapsto(\gamma_k\beta_k^{\mathsf T})_k$, where $\gamma_k,\beta_k$ are the columns. Stratify $\mathcal V$ by $(\rho,\rho')=(\rk B,\rk\Gamma)$. Matrices $B$ of rank $\rho$ form a variety of dimension $\rho(a+n-\rho)$; given $B$, the rows of $\Gamma$ lie in the $(n-\rho)$-dimensional space $\mathrm{row}(B)^\perp$, and such $\Gamma$ of rank $\rho'$ form a variety of dimension $\rho'(b+n-\rho-\rho')$. So the stratum has dimension $f(\rho,\rho')=\rho(a+n-\rho)+\rho'(b+n-\rho-\rho')$, with $\rho\le a$, $\rho'\le b$. For $\rho'\le b-1$ we have $f(\rho,\rho'+1)-f(\rho,\rho')=b+n-\rho-2\rho'-1\ge1$, and for $\rho\le a-1$ we have $f(\rho+1,\rho')-f(\rho,\rho')=a+n-2\rho-1-\rho'\ge1$. Hence $\dim\mathcal V\le f(a,b)=a^2+ab+b^2$. Every fibre of $\mathcal V\to\mathcal Z$ is a product over $k$ of the sets $\{(\gamma,\beta):\gamma\beta^{\mathsf T}=R_k\}$, each of dimension at least one, so $\dim\mathcal Z\le a^2+ab+b^2-n$.

$\cQ_r(a,b)$ is the image of $(K^r)^n\times\mathcal Z$ under $\Theta\colon(c,R)\mapsto\sum_kc_k\otimes R_k$. The part with $R=0$ maps to $0$. On the rest, the group $K^r\rtimes K^\times$ acts by $(v,\lambda)\cdot(c,R)=((c_k+v)/\lambda,\lambda R)$, freely because $R\ne0$, and $\Theta$ is constant on orbits because $\sum_kR_k=0$. So the fibres of $\Theta$ there have dimension at least $r+1$, and $\dim \cP_r(a,b)\le rn+a^2+ab+b^2-n-r-1$, which is the bound. Since $\dim K^r\otimes\Hom(M_0,M_1)=rab$, the generic $\tau$ lies outside $\cP_r(a,b)$ when the bound is smaller, and is then not principal by Theorem~\ref{thm:zerosum}.

For $r=4$ the condition reads $a^2-3ab+b^2+3(a+b)-5<0$; at $a=b=m$ it is $(m-1)(m-5)>0$, and at $(5,6)$ the left side is $-1$. For $a=b=m$ and general $r$ it reads $(r-3)m^2-2(r-1)m+r+1>0$, true for $r\ge4$ and $m$ large. For $r=3$ the difference between the bound and $3ab$ is $(a-b)^2+2(a+b)-4\ge0$.
\end{proof}

\begin{remark}\label{C:rem:quadruples}
The simplest non-principal square-zero quadruple is not generic: for $a=b=2$ and $\tau=(E_{11},E_{12},E_{21},E_{22})$ we have $\dim U_0=4>n-1$, so $\iota(\tau)$ is not principal by Lemma~\ref{C:lem:P-basic}(3). This is Guralnick's example \cite{Gur92}, see \cite[Example~6.1]{JS21}, which also shows that it is a smooth point of another component; it is the example $E_{13},E_{14},E_{23},E_{24}$ of \cite[Introduction]{Lin26}, whose algebra has dimension $5>4$. In characteristic zero and size at most $7$, Jelisiejew and \v{S}ivic determine exactly which square-zero loci lie in the principal component \cite[Theorem~6.16]{JS21}. Proposition~\ref{prop:quadruples} is a sharper version of the parameter count that shows reducibility of $C_4(n)$ for large $n$: comparing all conjugates of square-zero quadruples of format $(m,m)$ with $\dim Z_{4,2m}=4m^2+6m$ \cite[\S3.4]{JS21} only decides $m\ge7$.
\end{remark}

\subsection{Bounded numbers of matrices, direct summands and peeling}\label{C:sec:bounded}

\begin{lemma}[algebra invariance]\label{C:lem:alg-inv}
Let $X$ be a commuting $r$-tuple and $X'$ a commuting $r'$-tuple of $n\times n$ matrices generating the same unital subalgebra of $\End(K^n)$. Then $X$ is principal if and only if $X'$ is.
\end{lemma}

\begin{proof}
Write $X'_j=f_j(X)$ with $f_j\in K[t_1,\dots,t_r]$. The map $C_r(n)\to C_{r'}(n)$, $Y\mapsto(f_j(Y))_j$, is a morphism that sends simultaneously diagonalisable tuples to simultaneously diagonalisable tuples, hence $Z_{r,n}$ into $Z_{r',n}$. Exchange the roles of $X$ and $X'$.
\end{proof}

For $r=r'$ and arbitrary components this is \cite[Lemma~4.21, Corollary~4.22]{JS21}. So principality is a property of the faithful module $K^n$ over the algebra $A=K[X]$. If $A$ is generated by $r'$ elements, every local factor $(A_j,\mathfrak m_j)$ of $A$ has embedding dimension $\dim\mathfrak m_j/\mathfrak m_j^2\le r'$. For $\iota(\tau)$ with independent slices, $A=K\oplus\iota(U_0)$ is local with $\mathfrak m^2=0$ and embedding dimension $r$. Hence no reduction to tuples of fewer than $r$ matrices can keep the modules of Corollary~\ref{C:cor:commuting-hard}: it must change the module. For triples, Theorem~\ref{thm:pairs-triples} shows that membership is trivial on square-zero triples in the formats it covers, so a hardness proof for commuting triples cannot use only such triples; it needs other modules (for instance of Loewy length at least three) or the formats of Remark~\ref{C:rem:triples-open}.

\begin{proposition}[direct summands]\label{C:prop:summands}
\begin{enumerate}
\item Let $\tau^{\rm G}=(E_{11},E_{12},E_{21},E_{22})$ in format $(2,2)$. Then $M(\tau^{\rm G})$ is not principal, but $M(\tau^{\rm G})\oplus K$, with $y_1,\dots,y_4$ acting by zero on $K$, is principal.
\item For every $\tau$ of format $(a,b)$ and every $s\ge\bR(\tau)-\max(a,b)$, the module $M(\tau)\oplus K^s$, with zero action on $K^s$, is principal.
\end{enumerate}
In particular, a direct summand of a principal module, even one with the same support, need not be principal.
\end{proposition}

\begin{proof}
A trivial summand $K$ can be presented in the $\iota$-form either as an extra basis vector of $M_0$ on which every $\tau_k$ vanishes, or as an extra basis vector of $M_1$ outside every image; both give the same tuple up to conjugation. (1) Non-principality is Remark~\ref{C:rem:quadruples}. Present the sum in format $(3,2)$, with $\tau_k$ extended by a zero third column. The five matrices $E_{11},E_{12},E_{21},E_{22}$ and $-\left(\begin{smallmatrix}1&1&0\\1&1&0\end{smallmatrix}\right)$ have rank one and sum to zero, and their span contains every $\tau_k$; so the extended tuple lies in $\cQ_4(3,2)$. (2) Put the $s$ trivial summands on the larger side. The tensor $\tau$ is unchanged, and $\bR(\tau)\le\max(a,b)+s$ is the maximum of the new format, so Lemma~\ref{C:lem:P-basic}(2) applies.
\end{proof}

So a reduction to principality must control the number of zero summands exactly, as the minimal format $a+b=r+1$ does, and the implication ``$M\oplus N$ principal $\Rightarrow$ $M$ principal'' cannot be used in gadget arguments.

\begin{lemma}[peeling]\label{C:lem:peeling}
Let $\ell\in M_1^*$ be nonzero with $\ell\circ\tau_i=u_i\varphi$ for all $i$, where $u\in K^r\setminus0$ and $\varphi\in M_0^*$. Let $\lambda\in M_1$ with $\ell(\lambda)=1$, $L=K\lambda$, and let $\bar\tau$ be the tuple $\tau$ composed with the projection $M_1\to M_1/L$, of format $(a,b-1)$. If $\iota(\bar\tau)$ is principal, so is $\iota(\tau)$.
\end{lemma}

\begin{proof}
Let $E\in\End(M_0\oplus M_1)$ be $m\mapsto\ell(m)\lambda$ on $M_1$ and zero on $M_0$, and put $X_i(t)=\iota(\tau_i)+tu_iE$. Then $\iota(\tau_i)E=0$ and $E\iota(\tau_j)=u_j\lambda\varphi$, so $X_i(t)X_j(t)=tu_iu_j\lambda\varphi+t^2u_iu_jE$, which is symmetric in $i,j$. The line $L$ is invariant, with $X_i(t)\lambda=tu_i\lambda$. Write $M_1=W'\oplus L$ with $W'=\ker\ell$. For $t\ne0$ the subspace $\{x+w'-t^{-1}\varphi(x)\lambda:x\in M_0,\,w'\in W'\}$ is an invariant complement: $X_i(t)$ sends its element to $\pi_{W'}\tau_ix+u_i\varphi(x)\lambda-u_i\varphi(x)\lambda=\pi_{W'}\tau_ix$, which lies in it, and on it $X_i(t)$ acts as $\bar\tau_i$ under the identification with $M_0\oplus W'\cong M_0\oplus M_1/L$. So for $t\ne0$ the tuple $X(t)$ is conjugate to the block sum of $\iota(\bar\tau)$ and the scalars $(tu_i)$, which is principal by Lemma~\ref{C:lem:principal-basic}(1). Its limit $\iota(\tau)$ is principal.
\end{proof}

The hypothesis says that $\ell\circ\tau\in K^r\otimes M_0^*$ has rank at most one. If $b-1\ge(r-1)(a-1)$, such $\ell$ exists by dimension count: the image of $\ell\mapsto\ell\circ\tau$ is either not injective or a projective linear space of dimension $b-1$ in $\PP(K^r\otimes M_0^*)$, which then meets the Segre variety of dimension $r+a-2$.

\subsection{Quot schemes of points}\label{C:sec:quot}

Let $S=K[y_1,\dots,y_m]$ and $\Quot^d_g(\AAA^m)$ the Quot scheme of quotients of $S^g$ of length $d$. Following \cite[\S3]{JS21}, let $U^{\rm st}\subseteq C_m(d)\times(K^d)^g$ be the open set of stable data $(x_1,\dots,x_m,v_1,\dots,v_g)$, those for which $v_1,\dots,v_g$ generate $K^d$ as a $K[x_1,\dots,x_m]$-module. There are morphisms $p_1\colon U^{\rm st}\to C_m(d)$, the projection, and $p_2\colon U^{\rm st}\to\Quot^d_g(\AAA^m)$, sending the datum to the quotient $S^g\to K^d$, $e_j\mapsto v_j$. By \cite[Proposition~3.7]{JS21}, $p_2$ is a principal $\GL_d$-bundle; in particular it is open, and $p_1$ is open as the restriction of a projection to an open set. The \emph{principal component} of $\Quot^d_g(\AAA^m)$ is the closure of the locus of quotients isomorphic as $S$-modules to direct sums of modules $S/\mathfrak m_i$ with $\mathfrak m_i$ maximal ideals \cite[\S3.4]{JS21}.

\begin{lemma}\label{C:lem:quot-principal}
A point $[S^g/\mathcal K]$ lies in the principal component of $\Quot^d_g(\AAA^m)$ if and only if the tuple of multiplication matrices of $y_1,\dots,y_m$ on $S^g/\mathcal K$, in any basis, lies in $Z_{m,d}$.
\end{lemma}

\begin{proof}
Let $D_C\subseteq C_m(d)$ be the simultaneously diagonalisable tuples and $D_Q$ the locus of quotients of the form $\bigoplus S/\mathfrak m_i$. Then $p_1^{-1}(D_C)=p_2^{-1}(D_Q)$, since both consist of the stable data whose module is a direct sum of one-dimensional modules. For an open continuous map $p$ and any set $D$ we have $p^{-1}(\overline D)=\overline{p^{-1}(D)}$. Hence $p_1^{-1}(Z_{m,d})=p_2^{-1}(\overline{D_Q})$. Every point of $\Quot^d_g(\AAA^m)$ is $p_2(u)$ for some $u$, and $p_1(u)$ is the multiplication tuple in some basis, so the claim follows; conjugation does not affect membership in $Z_{m,d}$.
\end{proof}

\begin{theorem}\label{thm:quot}
Under the input conventions of Theorem~\ref{thm:main-hard}, the following problem is NP-hard: given $m,d,g$ and generators of a submodule $\mathcal K\subseteq S^g$ with $\dim_KS^g/\mathcal K=d$, decide whether $[S^g/\mathcal K]$ lies in the principal component of $\Quot^d_g(\AAA^m)$. It remains NP-hard for points with $m=r$, $d=g=r+1$ and $(y_1,\dots,y_r)^2\cdot S^g\subseteq\mathcal K$.
\end{theorem}

\begin{proof}
Given $\tau$ of minimal format with independent slices, let $X=\iota(\tau)$, of size $d=n$, and let $\mathcal K\subseteq S^n$, $S=K[y_1,\dots,y_r]$, be generated by the $rn$ elements $y_ie_j-\sum_l(X_i)_{lj}e_l$. The quotient $S^n/\mathcal K$ is spanned by the images of $e_1,\dots,e_n$ and maps onto $K^n$ with $y_i$ acting by $X_i$ and $e_j\mapsto$ the $j$-th basis vector, so $\mathcal K$ is exactly the kernel and $S^n/\mathcal K\cong M(\tau)$. Since all products of the $X_i$ vanish, $(y)^2S^n\subseteq\mathcal K$. The construction is polynomial time, and by Lemma~\ref{C:lem:quot-principal} the point is principal if and only if $\iota(\tau)$ is. Corollary~\ref{C:cor:commuting-hard} concludes.
\end{proof}

The minimal number of generators of $M(\tau)$ is $\dim M/(y)M\ge a$, which grows with the input. The cyclic case $g=1$ is the Hilbert scheme of points, and it is not reached by this argument: if $E'\subseteq\End(M)$ is a commutative subalgebra containing $E=K\oplus\iota(U_0)$ and $M$ is cyclic over $E'$, then $M\cong E'$ as a faithful cyclic module, so $\dim E'=n=\dim E$ and $E'=E$; but $\mathfrak m_EM\subseteq M_1$, so $M/\mathfrak m_EM$ has dimension at least $a$, and $M$ is not cyclic over $E$ once $a\ge2$. So the module itself can never be a Hilbert-scheme point. Section~\ref{sec:hilbert} instead encodes it into an algebra.

\subsection{Relation to earlier work}\label{C:sec:commuting-lit}

Motzkin and Taussky \cite{MT55} and Gerstenhaber \cite{Ger61} proved that commuting pairs form an irreducible variety, and Gerstenhaber showed that two commuting matrices generate an algebra of dimension at most $n$; for four or more matrices the variety is irreducible exactly when $n\le3$ \cite{Ger61,Gur92}, as recalled in \cite[Introduction]{JS21}. Jelisiejew and \v{S}ivic \cite{JS21} classified the components for $n\le7$ in characteristic zero, introduced the correspondence with Quot schemes used above, and studied the square-zero loci. Lin \cite[Theorem~1.1]{Lin26} proved that three commuting $n\times n$ matrices over any field generate an algebra of dimension at most $n$, although $C_3(n)$ is reducible for large $n$. By Lemma~\ref{C:lem:principal-basic}(2) the Gerstenhaber bound holds on $Z_{r,n}$ for every $r$, so Lin's theorem shows that for triples this bound cannot detect non-principal tuples; for square-zero tuples the bound is $\dim U_0\le n-1$, the necessary condition of Lemma~\ref{C:lem:P-basic}(3). Corollary~\ref{C:cor:commuting-hard} is, as far as we know, the first complexity lower bound for membership in a component of the commuting variety. It concerns a growing number of matrices; whether membership in $Z_{3,n}$ is NP-hard remains open, and by the discussion after Lemma~\ref{C:lem:alg-inv} a proof cannot use only square-zero triples in the formats covered by Theorem~\ref{thm:pairs-triples}.
% Writer C. Section 9: Hilbert schemes of points.
\section{Hilbert schemes of points}\label{sec:hilbert}
\providecommand{\cY}{\mathcal Y}
\providecommand{\CRel}{\mathfrak R}

The modules of Theorem~\ref{thm:quot} need many generators, so they are not points of a Hilbert scheme (Section~\ref{C:sec:quot}). In this section we encode them into finite algebras by idealization. The encoding is exact for the nested Hilbert scheme (Theorem~\ref{thm:nested}). For the Hilbert scheme itself one direction holds, and we show that the other fails, already in length $14$ and also on the rank-one geometry that certifies the hard no-instances (Theorems~\ref{thm:S}, \ref{thm:counterexample14} and~\ref{thm:counterexample-collision}). We then show that minimal border rank of binding tensors is equivalent to smoothability (Theorem~\ref{thm:binding-equiv}) and that the rank-one obstruction is void on binding tensors, and we treat cubic forms and Gorenstein algebras. The conventions of Section~\ref{C:sec:conv} remain in force; $O$, $F$, $s$ are as there.

\subsection{Smoothable algebras and pairs}\label{C:sec:smoothable}

Algebras are finite-dimensional, commutative, associative and unital. Let $\mathrm{Alg}_N$ be the closed set of commutative associative bilinear maps on $K^N$, and $\mu_{\rm split}$ the multiplication of $K^N$ in a basis of idempotents. An algebra $R$ of dimension $N$ is \emph{smoothable} if its multiplication, in some (equivalently any) basis, lies in $\overline{\GL_N\cdot\mu_{\rm split}}$ \cite[Definition~2.3]{BL16}. For $k\le N$ let $\mathcal P_{N,k}\subseteq\mathrm{Alg}_N\times\Gr(k,K^N)$ be the closed set of pairs $(\mu,L)$ with $L$ an ideal for $\mu$. A pair $(R,L)$ is a \emph{smoothable pair} if it lies in the closure of the orbit of $(\mu_{\rm split},L_{\rm coord})$, where $L_{\rm coord}$ is spanned by $k$ of the idempotents.

An \emph{$O$-smoothing} of $R$ is an $O$-algebra $\mathcal R$, free of rank $N$ as an $O$-module, with $\mathcal R\otimes_OK\cong R$ and $\mathcal R\otimes_OF\cong F^N$. An $O$-smoothing of a pair $(R,L)$ is an $O$-smoothing $\mathcal R$ of $R$ with an ideal $\mathcal L\subseteq\mathcal R$ such that $\mathcal R/\mathcal L$ is torsion-free, $\mathcal L\otimes F$ is spanned by idempotents of $F^N$, and the image of $\mathcal L\otimes K$ in $R$ is $L$. Since $\mathcal R/\mathcal L$ is torsion-free, $\mathcal L\otimes K\to R$ is injective and $\mathcal L$ is free of rank $\dim L$.

\begin{lemma}\label{C:lem:O-smoothing}
$R$ is smoothable if and only if it has an $O$-smoothing for some $O$; $(R,L)$ is a smoothable pair if and only if it has an $O$-smoothing for some $O$.
\end{lemma}

\begin{proof}
Suppose $(\mathcal R,\mathcal L)$ is an $O$-smoothing. An $O$-basis of $\mathcal R$ reduces to a basis of $R$, and after a change of basis by $\GL_N(K)$ it reduces to any prescribed basis. In such a basis the multiplication and $\mathcal L$ form an $O$-point of $\mathcal P_{N,k}$, whose $F$-point lies in the $\GL_N(F)$-orbit of $(\mu_{\rm split},L_{\rm coord})$ and whose reduction is $(R,L)$. Lemma~\ref{C:lem:arc} applied to the orbit map gives the claim. Conversely, Lemma~\ref{C:lem:arc} gives $g\in\GL_N(F)$ such that $(\mu,L_F)=g\cdot(\mu_{\rm split},L_{\rm coord})$ is an $O$-point reducing to $(R,L)$. Let $\mathcal R=(O^N,\mu)$, which is commutative and associative because these identities hold over $F$, and $\mathcal L=L_F\cap O^N$, a saturated submodule and an ideal, reducing to $L$. It remains to see that $\mathcal R$ has a unit. Let $\Lambda\colon O^N\to\End_O(O^N)$, $v\mapsto\mu(v,\cdot)$. Its reduction is injective, since $\mu_R(v,1_R)=v$, so $\Lambda$ is a split injection and its image is saturated. The unit $u$ of $\mu$ over $F$ satisfies $\Lambda(u)=\mathrm{Id}\in\End_O(O^N)$, so $u\in O^N$. The unsmoothed statement is the case $k=0$.
\end{proof}

For an algebra $R$ with a closed embedding $\Spec R\hookrightarrow\AAA^D$ of length $N$, let $\Hilb^N_{\rm sm}(\AAA^D)$ be the closure of the locus of reduced subschemes in $\Hilb^N(\AAA^D)$, an irreducible component of dimension $ND$. For $k<N$ the nested Hilbert scheme $\Hilb^{(k,N)}(\AAA^D)$ parametrises pairs $Z_1\subseteq Z_2$ of finite subschemes of lengths $k$ and $N$; it represents flat families of such pairs. Its \emph{smoothable component} $\Hilb^{(k,N)}_{\rm sm}(\AAA^D)$ is the closure of the irreducible locus where $Z_2$ is reduced.

\begin{lemma}\label{C:lem:hilb-compare}
Let $Z_2=\Spec R\subseteq\AAA^D$ have length $N$ and let $Z_1=\Spec R/L$ with $\dim R/L=k$. Then $[Z_2]\in\Hilb^N_{\rm sm}(\AAA^D)$ if and only if $R$ is smoothable, and $[Z_1\subseteq Z_2]\in\Hilb^{(k,N)}_{\rm sm}(\AAA^D)$ if and only if $(R,L)$ is a smoothable pair.
\end{lemma}

\begin{proof}
We prove the nested statement; the other is the case $L=R$. Suppose $(\mathcal R,\mathcal L)$ is an $O$-smoothing of $(R,L)$. Let $a_1,\dots,a_D\in R$ be the images of the coordinates and $\tilde a_i\in\mathcal R$ lifts. The map $O[X_1,\dots,X_D]\to\mathcal R$, $X_i\mapsto\tilde a_i$, is surjective modulo $s$, hence surjective by Nakayama's lemma. Its kernel $I_2$ and the preimage $I_1$ of $\mathcal L$ define flat families, since $\mathcal R$ and $\mathcal R/\mathcal L$ are free. Tensoring the exact sequences with $K$ shows that the special fibres are $Z_2$ and $Z_1$. The generic fibre of $\mathcal R$ is $F^N$, so the generic member is reduced. By the ``if'' direction of Lemma~\ref{C:lem:arc}, $[Z_1\subseteq Z_2]$ lies in the smoothable component. Conversely, Lemma~\ref{C:lem:arc}, applied to the map from configurations of $N$ distinct points with $k$ marked ones to the nested Hilbert scheme, gives a flat family of pairs over $O$ with special fibre $Z_1\subseteq Z_2$ whose generic fibre consists of $N$ distinct $F$-points, $k$ of them forming the smaller scheme. Its coordinate ring $\mathcal R$ and the kernel $\mathcal L$ of $\mathcal R\to\mathcal O(\tilde Z_1)$ form an $O$-smoothing of $(R,L)$.
\end{proof}

\begin{lemma}[products and fibre products]\label{C:lem:products}
\begin{enumerate}
\item $R_1\times R_2$ is smoothable if and only if $R_1$ and $R_2$ are.
\item If $R,R'$ are local and smoothable, so is the fibre product $R\times_KR'$ over the residue maps.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Products of $O$-smoothings are $O$-smoothings. Conversely let $\mathcal R$ be an $O$-smoothing of $R_1\times R_2$ and $e\in R$ the idempotent of $R_1$. Choose any lift $e_0\in\mathcal R$ and put $e_{j+1}=3e_j^2-2e_j^3$. If $e_j^2-e_j\in s^c\mathcal R$ then $e_{j+1}^2-e_{j+1}\in s^{2c}\mathcal R$ and $e_{j+1}\equiv e_j$ modulo $s^c\mathcal R$, so $(e_j)$ converges $s$-adically to an idempotent $\tilde e$ lifting $e$. Then $\mathcal R=\tilde e\mathcal R\times(1-\tilde e)\mathcal R$, each factor is a direct summand of a free module, hence free, reduces to $R_i$, and has generic fibre a factor of $F^N$, which is a split algebra. So each factor is an $O$-smoothing.

(2) Embed $X=\Spec R\subseteq\AAA^d\times0$ and $X'=\Spec R'\subseteq0\times\AAA^{d'}$, both supported at the origin. The map $K[x,y]\to R\times R'$, $f\mapsto(f(x,0),f(0,y))$, has image $R\times_KR'$ (write $(g(x),h(y))$ with $g(0)=h(0)=c$ as the image of $g+h-c$) and kernel $I_X\cap I_{X'}$; so the scheme-theoretic union $X\cup X'$ has coordinate ring $R\times_KR'$ and length $\ell+\ell'-1$, where $\ell,\ell'$ are the lengths. By Lemma~\ref{C:lem:hilb-compare} there is a flat family over $O$ with special fibre $X$ and generic fibre $\ell$ distinct points $p_1,\dots,p_\ell\in O^d$; each $p_i$ reduces to $0$. Translating by $-p_1$, which is the identity modulo $s$, we may assume $p_1=0$; likewise for $X'$, with points $p'_j$ and $p'_1=0$. Let $W$ be the set of $\ell+\ell'-1$ distinct points $(p_i,0)$ and $(0,p'_j)$, and $\mathcal W\subseteq O^W$ the image of $O[x,y]$ under evaluation, the coordinate ring of the closure of $W$; it is free of rank $|W|$. Restriction of functions to the points $(p_i,0)$ is a surjection of $\mathcal W$ onto the coordinate ring of the family of $X$, so the special fibre of $\mathcal W$ contains $X$, and likewise $X'$. Hence it contains $X\cup X'$, and since both have length $\ell+\ell'-1$ they are equal. By Lemma~\ref{C:lem:hilb-compare}, $R\times_KR'$ is smoothable.
\end{proof}

Part (1), the \emph{locality} of smoothability, says that gadgets placed at another point of the support decouple, and that smoothability is closed under the conjunction $(R_1,R_2)\mapsto R_1\times R_2$. The ``if'' direction is \cite[Lemma~4.2]{CEVV09}.

\subsection{The idealization}\label{C:sec:idealization}

Let $\tau\in\Hom(M_0,M_1)^r$ have format $(a,b)$, let $U=K^r$ with basis $y_1,\dots,y_r$, and for $u=\sum_ku_ky_k$ put $\tau_u=\sum_ku_k\tau_k$. The \emph{idealization} is
\[
A(\tau)=(K\oplus U)\ltimes M=K\oplus U\oplus M_0\oplus M_1,\qquad u\cdot x=\tau_ux\quad(u\in U,\ x\in M_0),
\]
with $1$ the unit and all other products of two elements of $\mathfrak m=U\oplus M_0\oplus M_1$ equal to zero. It is commutative, and associative because every product of three elements of $\mathfrak m$ vanishes. Write $M_1^\tau=\sum_k\tau_k(M_0)$. We call $\tau$ \emph{nondegenerate} if the $\tau_k$ are linearly independent, have no common kernel vector, and $M_1^\tau=M_1$.

\begin{lemma}\label{C:lem:idealization}
\begin{enumerate}
\item $A(\tau)$ is local with maximal ideal $\mathfrak m$, $\mathfrak m^2=M_1^\tau$, $\mathfrak m^3=0$, and length $1+r+a+b$, which is $2n$ in the minimal format. If $\tau$ is nondegenerate, its Hilbert function is $(1,r+a,b)$.
\item The torus $(K^\times)^2$ acts by automorphisms: $(\lambda,\nu)$ multiplies $U$ by $\lambda$, $M_0$ by $\nu$ and $M_1$ by $\lambda\nu$.
\item $N=U\oplus M_1$ is an ideal with $N^2=0$, $K\oplus M_0$ is a subalgebra, and $A(\tau)=(K\oplus M_0)\ltimes N$, where $x\in M_0$ acts on $N$ by $\iota(\tau^x)$ with $\tau^x\colon U\to M_1$, $u\mapsto\tau_ux$. So $A(\tau)=A(\tau^\natural)$, where $\tau^\natural=(\tau^{x_1},\dots,\tau^{x_a})\in\Hom(U,M_1)^a$ for a basis $(x_i)$ of $M_0$.
\item Let $x_1,\dots,x_a$ be a basis of $M_0$ and $z_1,\dots,z_c$ a basis of a complement of $M_1^\tau$ in $M_1$. Then $A(\tau)=K[y,x,z]/I_\tau$, where $I_\tau$ is generated by all $y_ky_l$, $x_ix_j$, all products of a $z_j$ with a variable, and the forms $\sum_{k,i}c_{ki}y_kx_i$ with $\sum_{k,i}c_{ki}\tau_kx_i=0$. A generating set is computable from $\tau$ in polynomial time, and the embedding dimension is $D=r+a+c$.
\item Suppose $M_0=M_0'\oplus M_0''$ and $M_1=M_1'\oplus M_1''$ with every $\tau_k$ zero on $M_0''$ and with image in $M_1'$, and let $\tau'$ be the induced tuple of format $(\dim M_0',\dim M_1')$. Then $A(\tau)\cong A(\tau')\times_KK[w_1,\dots,w_p]/(w)^2$ with $p=\dim M_0''+\dim M_1''$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)--(3) are immediate from the multiplication table; in (2) the product $U\cdot M_0\subseteq M_1$ has weight $\lambda\nu$. (4) Every cubic monomial in the $y$ and $x$ contains two $y$ or two $x$. So the quotient has degree-zero part $K$, degree-one part spanned by the variables, degree-two part $\spn(y_kx_i)$ modulo the relations, which maps isomorphically onto $M_1^\tau$, and nothing in higher degree; this matches $A(\tau)$. The relations are the kernel of an explicit linear map. (5) The elements of $M_0''\oplus M_1''$ are annihilated by $\mathfrak m$ and span a complement of $U\oplus M_0'\oplus M_1'$ in $\mathfrak m$, which is a subalgebra isomorphic to the maximal ideal of $A(\tau')$.
\end{proof}

Part (5) applies to padded instances, in which $\tau$ is the sum of a smaller tuple and zero summands: the idealization does not see on which side the padding sits.

\subsection{The easy direction and the nested theorem}\label{C:sec:nested}

From now on until Section~\ref{C:sec:binding}, $\tau$ has the minimal format $a+b=n=r+1$ and linearly independent slices; it need not be nondegenerate. Then $E=K\,\mathrm{Id}\oplus\iota(U_0)\subseteq\End(M)$ is an $n$-dimensional algebra isomorphic to $B=K\oplus U$ via $y_k\mapsto\iota(\tau_k)$, and $A(\tau)=B\ltimes M$.

\begin{proposition}\label{C:prop:easy}
If $M=M(\tau)$ is principal, then $(A(\tau),M)$ is a smoothable pair; in particular $A(\tau)$ is smoothable.
\end{proposition}

\begin{proof}
By Lemma~\ref{C:lem:arc}, applied to the map $\GL_n\times(\text{diagonal matrices})^r\to C_r(n)$, there are $O$ and a tuple $X\in\End_O(O^n)^r$, simultaneously diagonalisable over $F$, reducing to $\iota(\tau)$. Let $\mathcal E=\spn_O(\mathrm{Id},X_1,\dots,X_r)$. Its reduction $E$ has dimension $n$, so $\mathcal E$ is a saturated free submodule of rank $n$, and $\mathcal E\otimes F$, being contained in the $n$-dimensional diagonal algebra $D_F$ of an eigenbasis, equals $D_F$. Hence $\mathcal E=D_F\cap\End_O(O^n)$ is an $O$-subalgebra with $\mathcal E\otimes F\cong F^n$ and $\mathcal E\otimes K=E\cong B$. Let $\mathcal A=\mathcal E\ltimes O^n$ be the idealization of the $\mathcal E$-module $O^n$. It is free of rank $2n$, with special fibre $B\ltimes M=A(\tau)$, and $O^n$ is an ideal with free quotient, reducing to $M$. Over $F$, the module $F^n$ is the regular module of $D_F$, so $\mathcal A\otimes F\cong(F[\varepsilon]/\varepsilon^2)^n$ with the ideal $O^n\otimes F$ corresponding to $(\varepsilon)^n$. Now $(K[\varepsilon]/\varepsilon^2,(\varepsilon))$ is a smoothable pair: in the basis $1,x$ of $K[x]/(x^2-tx)$ the structure constants tend to those of $K[\varepsilon]/\varepsilon^2$, the ideal $(x)=Kx$ is constant, and for $t\ne0$ the algebra is $K^2$ with $(x)$ spanned by the idempotent $x/t$. Products of smoothable pairs are smoothable pairs, so $((K[\varepsilon]/\varepsilon^2)^n,(\varepsilon)^n)$ lies in the closed set of smoothable pairs, hence so do the $F$-points of its orbit, and by Lemma~\ref{C:lem:arc} so does the reduction $(A(\tau),M)$.
\end{proof}

\begin{theorem}\label{thm:nested}
Let $\tau$ have minimal format and linearly independent slices.
\begin{enumerate}
\item $(A(\tau),M)$ is a smoothable pair if and only if $M(\tau)$ is principal.
\item Embed $Z_2=\Spec A(\tau)$ in $\AAA^D$ by Lemma~\ref{C:lem:idealization}(4), and let $Z_1=\Spec A(\tau)/M\cong\Spec K[y_1,\dots,y_r]/(y)^2$, cut out by $I_\tau+(x,z)$. Then $[Z_1\subseteq Z_2]$ lies in the smoothable component of $\Hilb^{(n,2n)}(\AAA^D)$ if and only if $M(\tau)$ is principal.
\item Under the input conventions of Theorem~\ref{thm:main-hard}, deciding whether a point of a nested Hilbert scheme of points, given by generators of the two ideals, lies in the smoothable component is NP-hard. This holds already for points $Z_1\subseteq Z_2$ with $Z_1$ a first-order fat point $\Spec K[y]/(y)^2$ and $Z_2$ local with cube-zero maximal ideal, and on all yes-instances $Z_2$ is smoothable.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Sufficiency is Proposition~\ref{C:prop:easy}. Conversely let $(\mathcal A,\mathcal L)$ be an $O$-smoothing of $(A(\tau),M)$ (Lemma~\ref{C:lem:O-smoothing}) and $\tilde y_k\in\mathcal A$ lifts of $y_k$. Multiplication by $\tilde y_k$ preserves the ideal $\mathcal L$, which is free of rank $n$; choose an $O$-basis of $\mathcal L$ lifting a basis of $M$ in which $y_k$ acts by $\iota(\tau_k)$. The matrices $X_k$ of $\tilde y_k$ on $\mathcal L$ commute and reduce to $\iota(\tau_k)$. Over $F$, $\mathcal A\otimes F\cong F^{2n}$ and $\mathcal L\otimes F$ is spanned by $n$ of its primitive idempotents, on which every multiplication operator is diagonal. So $X$ is simultaneously diagonalisable over $F$, and its reduction $\iota(\tau)$ lies in $Z_{r,n}$ by Lemma~\ref{C:lem:arc}.

(2) $Z_1$ corresponds to the ideal $M$, since $A(\tau)/M=B$ and the preimage of $M$ is $I_\tau+(x,z)$. Apply Lemma~\ref{C:lem:hilb-compare} and (1).

(3) The map $\tau\mapsto(I_\tau,I_\tau+(x,z))$ is polynomial-time computable, so Corollary~\ref{C:cor:commuting-hard} and (2) give hardness. On yes-instances $Z_2$ is smoothable by Proposition~\ref{C:prop:easy} and Lemma~\ref{C:lem:hilb-compare}.
\end{proof}

The proof of the ``only if'' direction in (1) does not use the format: if $(R\ltimes N',N')$ is a smoothable pair for any algebra $R$ and module $N'$, the multiplication operators of lifts of generators of $R$ on $N'$ form a principal tuple.

\subsection{The torus lemma, socle avoidance, and a criterion via smoothings}\label{C:sec:torus}

Let $\cY(\tau)\subseteq\Gr(n,A(\tau))$ be the projective variety of $n$-dimensional ideals of $A(\tau)$ and $\cY^{\rm sm}(\tau)$ the subset of those $L$ for which $(A(\tau),L)$ is a smoothable pair.

\begin{lemma}[torus lemma]\label{C:lem:torus}
\begin{enumerate}
\item $\cY^{\rm sm}(\tau)$ is closed and stable under $\Aut A(\tau)$.
\item $A(\tau)$ is smoothable if and only if $\cY^{\rm sm}(\tau)\ne\emptyset$, if and only if $\cY^{\rm sm}(\tau)$ contains a bigraded ideal $L=L_U\oplus L_0\oplus L_1$ with $L_U\subseteq U$ and $L_i\subseteq M_i$.
\item If some $L\in\cY^{\rm sm}(\tau)$ satisfies $L\cap U=0$, then $M\in\cY^{\rm sm}(\tau)$, so $M$ is principal.
\item A bigraded $n$-dimensional ideal with $L_U=0$ equals $M$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\cY^{\rm sm}(\tau)$ is the fibre over the multiplication of $A(\tau)$ of the closed set of smoothable pairs, and automorphisms of $A(\tau)$ fix the multiplication.

(2) If $\cY^{\rm sm}(\tau)\ne\emptyset$, projection to $\mathrm{Alg}_{2n}$ shows that $A(\tau)$ is smoothable. Conversely let $\mathcal A$ be an $O$-smoothing, choose $n$ primitive idempotents of $\mathcal A\otimes F\cong F^{2n}$, let $L_F$ be their span and $\mathcal L=L_F\cap\mathcal A$. Then $(\mathcal A,\mathcal L)$ is an $O$-smoothing of $(A(\tau),L)$ for the reduction $L$ of $\mathcal L$, and $L\in\cY^{\rm sm}(\tau)$. For a one-parameter subgroup $\lambda$ of the torus of Lemma~\ref{C:lem:idealization}(2) and $L\in\cY^{\rm sm}(\tau)$, the limit $\lim_{t\to0}\lambda(t)L$ exists in the Grassmannian, lies in $\cY^{\rm sm}(\tau)$ by (1), and is $\lambda$-fixed. Take $\lambda(t)$ acting by $t$ on $U$, $t^{-2}$ on $M_0$ and $t^{-1}$ on $M_1$; the weights $0,1,-2,-1$ of $K,U,M_0,M_1$ are distinct, so a $\lambda$-fixed subspace is the sum of its intersections with $K,U,M_0,M_1$. A proper ideal meets $K$ trivially.

(3) For a subspace $L$ and a $\mathbb G_m$-action with weight decomposition $A(\tau)=\bigoplus_wA_w$, let $F_{\ge w}=\bigoplus_{w'\ge w}A_{w'}$. Then $\lim_{t\to0}\lambda(t)L=\bigoplus_w\mathrm{pr}_w(L\cap F_{\ge w})$: choose a basis $v_1,\dots,v_n$ of $L$ with $v_i\in F_{\ge w_i}$ whose components $\mathrm{pr}_{w_i}v_i$ form a basis of the right side; then $t^{-w_i}\lambda(t)v_i\to\mathrm{pr}_{w_i}v_i$. With $\lambda$ as in (2), $F_{\ge0}=K\oplus U$, and $L\cap(K\oplus U)=L\cap U$ because an element $c+u$ with $c\ne0$ is a unit. So if $L\cap U=0$ the limit lies in $M_0\oplus M_1=M$, and it has dimension $n=\dim M$. Theorem~\ref{thm:nested}(1) concludes.

(4) If $L_U=0$ then $L\subseteq M$ and $\dim L=\dim M$.
\end{proof}

The bigraded $n$-dimensional ideals are the $L=L_U\oplus L_0\oplus L_1$ with $\tau(L_U)M_0+\tau(U)L_0\subseteq L_1$ and $\dim L_U+\dim L_0+\dim L_1=n$, where $\tau(L_U)M_0=\sum_{u\in L_U}\tau_u(M_0)$.

\begin{corollary}[socle avoidance]\label{C:cor:socle}
$M(\tau)$ is principal if and only if $\cY^{\rm sm}(\tau)\not\subseteq\{L:L\cap U\ne0\}$. Hence the implication ``$A(\tau)$ smoothable $\Rightarrow$ $M(\tau)$ principal'' holds at $\tau$ if and only if either $A(\tau)$ is not smoothable, or some smoothable-pair ideal of dimension $n$ meets $U=\soc(B)$ trivially.
\end{corollary}

\begin{proof}
If $M$ is principal, $M\in\cY^{\rm sm}(\tau)$ by Theorem~\ref{thm:nested} and $M\cap U=0$. The converse is Lemma~\ref{C:lem:torus}(3), and the second sentence follows with Lemma~\ref{C:lem:torus}(2).
\end{proof}

The next criterion restates principality in terms of the points of a smoothing.

\begin{proposition}\label{C:prop:order}
$M(\tau)$ is principal if and only if there are an $O$-smoothing $\mathcal A$ of $A(\tau)$, lifts $\tilde y_k\in\mathcal A$ of $y_k$, and a set $P$ of $n$ of the $2n$ primitive idempotents of $\mathcal A\otimes F\cong F^{2n}$, such that the images of $1,\tilde y_1,\dots,\tilde y_r$ under the projection $\pi_P\colon\mathcal A\to F^P$ form an $O$-basis of $\pi_P(\mathcal A)$. Moreover, for every $O$-smoothing and every such $P$, the reductions $L$ and $L'$ of $\ker\pi_P$ and $\ker\pi_{P^c}$ lie in $\cY^{\rm sm}(\tau)$ and satisfy $LL'=0$; in particular $\dim\Ann L\ge n$ for every $L\in\cY^{\rm sm}(\tau)$.
\end{proposition}

\begin{proof}
Let $J_P=\ker\pi_P=\mathcal A\cap F^{P^c}$, a saturated ideal of rank $n$ with $\mathcal A/J_P\cong\pi_P(\mathcal A)$ free of rank $n$; its reduction $L$ lies in $\cY^{\rm sm}(\tau)$ and $A(\tau)/L\cong\pi_P(\mathcal A)\otimes K$. Since a proper ideal meets $K\oplus U$ only inside $U$, $L\cap U=0$ holds if and only if $1,y_1,\dots,y_r$ are linearly independent in $A(\tau)/L$, which has dimension $n=r+1$, if and only if, by Nakayama's lemma, $\pi_P(1),\pi_P(\tilde y_k)$ form an $O$-basis of $\pi_P(\mathcal A)$. The condition is independent of the lifts, which differ by elements of $s\mathcal A$. If it holds, $M$ is principal by Lemma~\ref{C:lem:torus}(3). Conversely, if $M$ is principal, Theorem~\ref{thm:nested}(1) and Lemma~\ref{C:lem:O-smoothing} give an $O$-smoothing $(\mathcal A,\mathcal L)$ of $(A(\tau),M)$; $\mathcal L\otimes F$ is spanned by a set $P^c$ of idempotents, so $\mathcal L=J_P$ by saturation, and $M\cap U=0$. Finally $J_PJ_{P^c}=0$ because $\mathcal A\subseteq F^{2n}$, and reduction gives $LL'=0$.
\end{proof}

\subsection{Generic idealizations are not smoothable}\label{C:sec:generic}

\begin{proposition}\label{C:prop:generic}
Let $s\ge7$, $a=b=s$ and $r=2s-1$. For $\tau$ in a nonempty open subset of $K^r\otimes\Hom(M_0,M_1)$, the algebra $A(\tau)$, of length $4s$, is not smoothable; in particular $M(\tau)$ is not principal.
\end{proposition}

\begin{proof}
Let $D=r+a=3s-1$ and $N=4s$. For a subspace $\CRel\subseteq U\otimes M_0$ of codimension $b$, let $A_\CRel=K\oplus U\oplus M_0\oplus(U\otimes M_0)/\CRel$ with $u\cdot x=u\otimes x\bmod\CRel$ and all other products in the maximal ideal zero. Every nondegenerate $\tau$ gives $A(\tau)=A_\CRel$ with $\CRel=\ker(U\otimes M_0\to M_1)$, and the set of $\tau$ with $U\otimes M_0\to M_1$ surjective maps onto the Grassmannian of such $\CRel$. As in Lemma~\ref{C:lem:idealization}(4), $A_\CRel=K[y,x]/I_\CRel$ with $I_\CRel$ generated by the $y_ky_l$, the $x_ix_j$ and $\CRel$, so $\CRel$ and translation by $p\in\AAA^D$ give a morphism $\Gr(rs-s,U\otimes M_0)\times\AAA^D\to\Hilb^N(\AAA^D)$, which is injective: the ideal determines its support $p$ and then $\CRel$ as its bilinear part. Its image is irreducible of dimension $s(rs-s)+D=2s^3-2s^2+3s-1$, which exceeds $ND=12s^2-4s$ for $s\ge7$ (at $s=7$, $608>560$, and the difference $2s^3-14s^2+7s-1$ increases for $s\ge7$). So the image is not contained in $\Hilb^N_{\rm sm}(\AAA^D)$, and its intersection with that closed set is a proper closed subset. By Lemma~\ref{C:lem:hilb-compare}, $A_\CRel$ is not smoothable for $\CRel$ in a nonempty open set, hence $A(\tau)$ is not smoothable for $\tau$ in a nonempty open set. By Proposition~\ref{C:prop:easy}, $M(\tau)$ is then not principal.
\end{proof}

The argument is a dimension count of the kind by which Iarrobino proved that Hilbert schemes of points are reducible (see the references in \cite[\S1]{CEVV09}); here it shows that idealizations of square-zero modules are not all smoothable. Since every algebra of length at most $7$ is smoothable \cite[Theorem~1.1]{CEVV09} (in characteristic different from $2,3$), and $A(\tau)$ has length $2n$, the interesting range is $n\ge4$.

\subsection{Theorem S}\label{C:sec:S}

By Lemma~\ref{C:lem:idealization}(3), $U$ and $M_0$ enter $A(\tau)$ symmetrically. Applying the mechanism of Proposition~\ref{C:prop:easy} to the module $N=U\oplus M_1$ over $K\oplus M_0$ gives a second sufficient condition for smoothability.

\begin{theorem}[Theorem S]\label{thm:S}
Let $\tau\in\Hom(M_0,M_1)^r$ be arbitrary, let $x_1,\dots,x_a$ be a basis of $M_0$, and put $R_i=\tau^{x_i}\in\Hom(U,M_1)$ for $1\le i\le a$ and $R_0=-\sum_{i\ge1}R_i=-\tau^{x_1+\dots+x_a}$. If
\[
\sum_{i=0}^a\rk R_i\le r+b,
\]
then $A(\tau)$ is smoothable and $(A(\tau),U\oplus M_1)$ is a smoothable pair. The same holds for every $\tau$ in the closure of the set of tuples satisfying this condition for some basis.
\end{theorem}

\begin{proof}
Write each $R_i$ as a sum of $\rk R_i$ rank-one maps, indexed by a set $G_i$, and add zero maps to $G_0$ until there are $r+b=\dim N$ terms in all; their sum is $\sum_iR_i=0$. Lemma~\ref{C:lem:dilation}, with $P_0=U$ and $P_1=M_1$, gives, over $O=K[[t]]$ and $F=K((t))$, orthogonal rank-one idempotents $e_l$ on $N\otimes F$ summing to the identity, and $\sigma=t^m$, such that $\sigma e_l$ is integral and reduces to $\iota(R_l)$ for the corresponding term $R_l$. Put $E_i=\sum_{l\in G_i}e_l$, orthogonal idempotents with $\sum_iE_i=\mathrm{Id}$ and $\sigma E_i\to\iota(R_i)$.

Let $B_t=F^{a+1}$ with primitive idempotents $\varepsilon_0,\dots,\varepsilon_a$, acting on $N\otimes F$ by $\varepsilon_i\mapsto E_i$, and let $\mathcal A_t=B_t\ltimes(N\otimes F)$. In the basis $1,\ \xi_j=\sigma\varepsilon_j$ $(1\le j\le a)$, and a fixed basis of $N$, the multiplication is $\xi_j\xi_k=\delta_{jk}\sigma\xi_j$, $\xi_j\cdot v=\sigma E_jv$ for $v\in N$, and $N\cdot N=0$. These structure constants lie in $O$ and reduce to $\xi_j\xi_k=0$, $\xi_j\cdot v=\iota(R_j)v=\tau^{x_j}(v)$ (where $\tau^{x_j}$ is extended by zero on $M_1$), which is the multiplication of $(K\oplus M_0)\ltimes N=A(\tau)$ with $\xi_j\mapsto x_j$. Over $F$, $\mathcal A_t\cong\prod_{i=0}^a(F\ltimes E_iN_F)$, a product of local algebras with square-zero maximal ideals. The algebra $K\ltimes V$ with $V^2=0$ and $\dim V=d$ is smoothable: in $K[w_1,\dots,w_d]$ the ideals of the $d+1$ points $0,te_1,\dots,te_d$ tend to $(w)^2$, since $w_jw_k$ ($j\ne k$) and $w_j^2-tw_j$ vanish on them and the colengths agree. In this family the ideal $(w)$ of functions vanishing at $0$ tends to $V$, and for $t\ne0$ it is spanned by the idempotents of the $d$ nonzero points; so $(K\ltimes V,V)$ is a smoothable pair. Products preserve both properties, so $\mathcal A_t$ is smoothable with $N_F$ a smoothable-pair ideal, and Lemma~\ref{C:lem:arc} gives the statement for $A(\tau)$ and $N$. The set of $\tau$ for which the conclusions hold is closed, as the preimage of a closed set under the morphism $\tau\mapsto A(\tau)$.
\end{proof}

\begin{lemma}\label{C:lem:S-count}
Suppose the $\tau_k$ are linearly independent and $M_1^\tau=M_1$. Then, for every basis of $M_0$, $\sum_{i=0}^a\rk R_i\ge r+b$, with equality if and only if the map $\Psi\colon\bigoplus_{i=0}^aU/\ker R_i\to M_1$, $(v_i)_i\mapsto\sum_i\bar R_i(v_i)$, has kernel exactly $\Delta(U)$, where $\Delta(u)=(u\bmod\ker R_i)_i$. Conversely, for subspaces $K_0,\dots,K_a\subseteq U$ with $\bigcap_iK_i=0$, the tuple defined by $M_1=\bigoplus_i(U/K_i)/\Delta(U)$ and $\tau_ux_i=\Psi(u\bmod K_i\text{ in slot }i)$ for $1\le i\le a$ satisfies $\sum_{i=0}^a\rk R_i\le r+b$.
\end{lemma}

\begin{proof}
$\Psi$ is onto because $M_1^\tau=\sum_i\im R_i$. Next, $\Psi\circ\Delta=\sum_iR_i=0$, and $\Delta$ is injective because $\bigcap_{i\ge1}\ker R_i=\{u:\tau_u=0\}=0$. Hence $\sum_i\rk R_i=\dim\bigoplus_iU/\ker R_i\ge b+r$, with equality if and only if $\ker\Psi=\Delta(U)$. For the converse, $\dim M_1=\sum_i\mathrm{codim}\,K_i-r$ because $\Delta$ is injective, $R_i$ factors through $U/K_i$ for $i\ge1$, and $R_0=-\sum_{i\ge1}R_i=\Psi(u\bmod K_0\text{ in slot }0)$ also factors through $U/K_0$; so $\sum_i\rk R_i\le\sum_i\mathrm{codim}\,K_i=r+b$.
\end{proof}

\begin{remark}\label{C:rem:mirror}
Exchanging the roles of $U$ and $M_0$ (Lemma~\ref{C:lem:idealization}(3)) and applying Theorem~\ref{thm:S} to $\tau^\natural$ with a basis of $U$ gives: if $\sum_{k=0}^r\rk\tau_k\le a+b=n$, where $\tau_0=-\sum_{k\ge1}\tau_k$, then $(A(\tau),M)$ is a smoothable pair. In the minimal format with independent slices all $r+1$ matrices $\tau_0,\dots,\tau_r$ are nonzero, so they all have rank one and form a circuit; $M$ is then principal, directly or by Theorem~\ref{thm:nested}(1). Thus Proposition~\ref{C:prop:easy} and Theorem~\ref{thm:S} are the two faces of one mechanism, a degeneration of products of square-zero algebras whose radicals tend to $M$ or to $N$; the next subsection shows that the $N$-face can apply when the $M$-face cannot.
\end{remark}

\subsection{Idealizations of non-principal modules can be smoothable}\label{C:sec:counter}

We certify non-principality by a lower bound on border rank. For $T\in V_1\otimes V_2\otimes V_3$ with $\dim V_2=3$ and slices $T_1,T_2,T_3\in V_1\otimes V_3=\Hom(V_1^*,V_3)$ along a basis of $V_2$, define
\[
\kappa_T\colon(V_1^*)^3\to V_3^3,\qquad(\alpha,\beta,\gamma)\mapsto(T_1\beta-T_2\alpha,\ T_1\gamma-T_3\alpha,\ T_2\gamma-T_3\beta).
\]

\begin{lemma}\label{C:lem:koszul}
$\rk\kappa_T\le2\,\bR(T)$.
\end{lemma}

\begin{proof}
$\kappa_T$ is linear in $T$. For $T=v_1\otimes v_2\otimes v_3$ with $v_2$ having coordinates $(c_1,c_2,c_3)$, we get $\kappa_T(\alpha,\beta,\gamma)=v_3\otimes\big(c\times(\alpha(v_1),\beta(v_1),\gamma(v_1))\big)$, using the cross product $c\times w=(c_1w_2-c_2w_1,\,c_1w_3-c_3w_1,\,c_2w_3-c_3w_2)$, which has rank at most two in $w$. So $\rk\kappa_T\le2\rk T$, and the set where $\rk\kappa_T\le k$ is closed.
\end{proof}

This is the simplest Koszul flattening of Landsberg and Ottaviani \cite{LO13}. For $\tau$ of format $(3,b)$ and a basis $x_1,x_2,x_3$ of $M_0$, write $T_\tau$ as an element of $K^{r+1}\otimes M^*\otimes M$ (exchanging the last two factors of Definition~\ref{A:def:Ttau}), and apply the restriction map $M^*\to M_0^*$ to the middle factor; neither step increases border rank. The slices along the dual basis are $T_i\colon(\alpha_0,\alpha')\mapsto\alpha_0x_i+\tau_{\alpha'}x_i$, with $\alpha'\in U$. The components of $\kappa$ in $M_0^3$ depend only on $(\alpha_0,\beta_0,\gamma_0)$ and form an injective map, and the components in $M_1^3$ depend only on $(\alpha',\beta',\gamma')$. Hence
\begin{equation}\label{C:eq:koszul}
\bR(T_\tau)\ \ge\ \tfrac12\big(3+\rk\kappa^1_\tau\big),\qquad\kappa^1_\tau(\alpha',\beta',\gamma')=\big(\tau_{\beta'}x_1-\tau_{\alpha'}x_2,\ \tau_{\gamma'}x_1-\tau_{\alpha'}x_3,\ \tau_{\gamma'}x_2-\tau_{\beta'}x_3\big).
\end{equation}

\begin{theorem}\label{thm:counterexample14}
Let $M_0=K^3$ with basis $x_1,x_2,x_3$, $M_1=K^2\otimes K^2$ with $\varepsilon_1,\varepsilon_2$ a basis of the second factor, $U=K^2\oplus K^2\oplus K^2\ni u=(p,q,v)$, and
\[
\tau_ux_1=p\otimes\varepsilon_1,\qquad\tau_ux_2=q\otimes\varepsilon_2,\qquad\tau_ux_3=v\otimes(\varepsilon_1+\varepsilon_2).
\]
Then $\tau$ is nondegenerate of minimal format $(a,b,r)=(3,4,6)$, $n=7$; the algebra $A(\tau)$, of length $14$, is smoothable; and $\bR(T_\tau)\ge8$, so $M(\tau)$ is not principal and $(A(\tau),M)$ is not a smoothable pair. The rank-one locus of $\PP(U_0)$ is the union of three disjoint lines.
\end{theorem}

\begin{proof}
If $\tau_u=0$ then $p=q=v=0$, so the six slices are independent. If $\tau_u(\sum_ic_ix_i)=0$ for all $u$ then $c=0$. The vectors $p\otimes\varepsilon_1$ and $q\otimes\varepsilon_2$ already span $M_1$. So $\tau$ is nondegenerate, and $3+4=6+1$.

Smoothability: $R_i=\tau^{x_i}$ has rank $2$ for $i=1,2,3$, and $\tau^{x_1+x_2+x_3}\colon u\mapsto(p+v)\otimes\varepsilon_1+(q+v)\otimes\varepsilon_2$ has rank $4$. The total is $10=r+b$, and Theorem~\ref{thm:S} applies.

Border rank: in $\kappa^1_\tau$, the three components are $p_{\beta'}\otimes\varepsilon_1-q_{\alpha'}\otimes\varepsilon_2$, $p_{\gamma'}\otimes\varepsilon_1-v_{\alpha'}\otimes(\varepsilon_1+\varepsilon_2)$ and $q_{\gamma'}\otimes\varepsilon_2-v_{\beta'}\otimes(\varepsilon_1+\varepsilon_2)$. They involve the disjoint pairs of variables $(p_{\beta'},q_{\alpha'})$, $(p_{\gamma'},v_{\alpha'})$, $(q_{\gamma'},v_{\beta'})$, and each is onto $M_1$ because any two of $\varepsilon_1,\varepsilon_2,\varepsilon_1+\varepsilon_2$ form a basis. So $\rk\kappa^1_\tau=12$ and \eqref{C:eq:koszul} gives $\bR(T_\tau)\ge15/2$, hence $\ge8>n$. By Lemma~\ref{C:lem:principal-basic}(3), $\iota(\tau)$ is not principal, and Theorem~\ref{thm:nested}(1) applies.

Rank-one locus: $U_0=\{g_1\otimes x_1^*+g_2\otimes x_2^*+g_3\otimes x_3^*:g_i\in\Gamma_i\}$ with $\Gamma_1=K^2\otimes\varepsilon_1$, $\Gamma_2=K^2\otimes\varepsilon_2$, $\Gamma_3=K^2\otimes(\varepsilon_1+\varepsilon_2)$ pairwise complementary planes. Such an element has rank one if and only if exactly one $g_i$ is nonzero.
\end{proof}

Over $\CC$ this is the smallest possible $n$: for $n\le6$ every $T_\tau$ of minimal format with independent slices is concise (the slice $\mathrm{Id}$ makes it concise in the second and third factors), $1_A$-generic, and satisfies the $A$-Strassen and $A$-End-closed equations, because $E$ is commutative and closed under composition, so it has minimal border rank by \cite[Theorem~1.4]{JLP23}.

The rank-one locus above is positive-dimensional, whereas the hard no-instances are certified through a finite reduced rank-one scheme (Lemma~\ref{lem:collision}). The next construction has that shape. For $\tau$ of minimal format let $\Sigma(\tau)=\PP(U_0)\cap\PP(\mathcal D_1)$, where $\mathcal D_1\subseteq\Hom(M_0,M_1)$ is the cone of maps of rank at most one, the scheme cut out by the linear equations of $U_0$ and the $2\times2$ minors.

\begin{theorem}\label{thm:counterexample-collision}
Let $m\ge3$, $U=K^{2m+1}$, and let $K_0,K_1,K_2,K_3\subseteq U$ be subspaces of dimension $m+1$ such that
\begin{itemize}
\item[(G1)] $K_i\cap K_j$ is a line $\ell_{ij}$ for $i\ne j$;
\item[(G2)] any three of the $K_i$ intersect in $0$;
\item[(G3)] $(\ell_{xy}+\ell_{xz})\cap K_w=0$ for $\{x,y,z,w\}=\{0,1,2,3\}$.
\end{itemize}
These conditions hold on a dense open subset of $\Gr(m+1,U)^4$. Let $\rho_i\colon U\to V_i=U/K_i$, $\Delta=(\rho_0,\dots,\rho_3)$, $M_1=\bigoplus_{i=0}^3V_i/\Delta(U)$ with quotient map $\Psi$, $M_0=K^3$ with basis $x_1,x_2,x_3$, and $\tau_ux_i=\Psi(\rho_iu\text{ in slot }i)$ for $i=1,2,3$. Then:
\begin{enumerate}
\item $\tau$ is nondegenerate of minimal format $(a,b,r)=(3,2m-1,2m+1)$, $n=2m+2$;
\item $\Sigma(\tau)$ consists of exactly six points, each reduced;
\item $\bR(T_\tau)\ge3m>n$; so $M(\tau)$ is not principal and $(A(\tau),M)$ is not a smoothable pair;
\item $A(\tau)$, of length $4m+4$, is smoothable.
\end{enumerate}
For $m=3$: $n=8$, $r=7$, length $16$, six reduced points, and $\bR(T_\tau)\ge9$.
\end{theorem}

\begin{proof}
\emph{Genericity.} Each condition is open on the open set where (G1) holds, and nonempty: $\dim K_i\cap K_j\ge2(m+1)-(2m+1)=1$ with equality generically, and a generic subspace of codimension $m\ge2$ meets a given line or plane only in $0$, so we may choose the subspace named last generically. Since $\Gr(m+1,U)^4$ is irreducible, all conditions hold on a dense open set.

\emph{Facts.} Write $(v)_i$ for $v\in V_i$ placed in slot $i$ and $W_i=\Psi(V_i)$. Note $\dim M_1=4m-(2m+1)=2m-1$, and $\Delta$ is injective by (G2).
\begin{itemize}
\item[(i)] $\Psi$ is injective on each $V_i$: if $(v)_i=\Delta(w)$ then $w\in\bigcap_{j\ne i}K_j=0$.
\item[(ii)] For $\{i,j,k,l\}=\{0,1,2,3\}$, $W_i\cap W_j=\{\Psi(\rho_iw)_i:w\in\ell_{kl}\}$, a line: $\Psi(v)_i=\Psi(v')_j$ means $(v)_i-(v')_j=\Delta(w)$ with $w\in K_k\cap K_l$, and $\rho_iw\ne0$ for $w\ne0$ by (G2).
\item[(iii)] $W_i\cap W_j\cap W_k=0$ for distinct $i,j,k$: let $l$ be the fourth index. An element of $W_i\cap W_j$ is $\Psi(\rho_iw)_i$ with $w\in\ell_{kl}$, and an element of $W_i\cap W_k$ is $\Psi(\rho_iw')_i$ with $w'\in\ell_{jl}$. If they agree, (i) gives $w-w'\in K_i$, so $w-w'\in(\ell_{lk}+\ell_{lj})\cap K_i=0$ by (G3), and then $w=w'\in\ell_{kl}\cap\ell_{jl}=0$ by (G2).
\end{itemize}
Also $\sum_{i=0}^3\Psi(\rho_iu)_i=\Psi(\Delta u)=0$, so $\tau_u(x_1+x_2+x_3)=-\Psi(\rho_0u)_0$.

(1) If $\tau_u=0$ then $\rho_iu=0$ for $i=1,2,3$ by (i), so $u=0$ by (G2): the $2m+1$ slices are independent. $W_1+W_2$ has dimension $2m-1=\dim M_1$ by (ii), so $M_1^\tau=M_1$. If $\tau_u(\sum c_ix_i)=0$ for all $u$, then $\sum_{i=1}^3c_i(\rho_iu)_i\in\Delta(U)$, so there is a linear $\omega\colon U\to K_0$ with $\rho_i\omega=c_i\rho_i$ for $i=1,2,3$. For $u$ spanning $\ell_{12}$ we get $\rho_1\omega u=\rho_2\omega u=0$, so $\omega u\in K_0\cap K_1\cap K_2=0$, hence $c_3\rho_3u=0$ with $u\notin K_3$, and $c_3=0$; likewise $c_1=c_2=0$. Finally $3+(2m-1)=(2m+1)+1$.

(2) Let $u\ne0$. The map $\tau_u$ has rank at most one if and only if $\Psi(\rho_iu)_i=\lambda_iw$ for $i=0,\dots,3$ and one vector $w$, with $\sum_i\lambda_i=0$. By (i) the support $J=\{i:\lambda_i\ne0\}$ equals $\{i:\rho_iu\ne0\}$, and $w\in\bigcap_{i\in J}W_i$. $J=\emptyset$ is impossible since $u\ne0$, $|J|=1$ contradicts $\sum\lambda_i=0$, and $|J|\ge3$ contradicts (iii). If $J=\{i,j\}$ then $u\in K_k\cap K_l=\ell_{kl}$; conversely each nonzero $u\in\ell_{kl}$ gives rank one. So $\Sigma(\tau)$ has six points, one for each pair $\{k,l\}$. For reducedness we show that the Zariski tangent space $(U_0\cap\hat T_P)/KP$ vanishes, where $\hat T_P=\{g\otimes\varphi+w\otimes\psi\}$ is the tangent space of $\mathcal D_1$ at $P=w\otimes\varphi$; the ideal of $2\times2$ minors is radical and $\mathcal D_1$ is smooth at rank-one points. If $J=\{j,j'\}\subseteq\{1,2,3\}$, with $k$ the third index in $\{1,2,3\}$, then $u\in\ell_{0k}$ and $P=w\otimes(x_j^*-x_{j'}^*)$ up to scaling, with $w\in W_j\cap W_{j'}$. If $\tau_{u'}\in\hat T_P$, then $\tau_{u'}x_k\in W_k\cap Kw$, which is $0$ by (iii), so $u'\in K_k$; and then $\tau_{u'}(x_j+x_{j'})=-\Psi(\rho_0u')_0-\tau_{u'}x_k=-\Psi(\rho_0u')_0$ lies in $W_0\cap Kw=0$, so $u'\in K_0$. Hence $u'\in\ell_{0k}$ and $\tau_{u'}\in KP$. If $J=\{0,j\}$ with $\{k,l\}=\{1,2,3\}\setminus\{j\}$, then $P=w\otimes x_j^*$ with $w\in W_0\cap W_j$, and $\tau_{u'}\in\hat T_P$ forces $\tau_{u'}x_k,\tau_{u'}x_l\in Kw$, hence in $W_k\cap Kw=0$ and $W_l\cap Kw=0$, so $u'\in K_k\cap K_l=\ell_{kl}$ and $\tau_{u'}\in KP$.

(3) We bound the kernel of $\kappa^1_\tau$ in \eqref{C:eq:koszul}. The equation $\tau_{\beta'}x_1=\tau_{\alpha'}x_2$ means $(\rho_1\beta')_1-(\rho_2\alpha')_2=\Delta(w_3)$ for a unique $w_3$, which lies in $\ell_{03}$ and satisfies $\beta'-w_3\in K_1$ and $\alpha'+w_3\in K_2$. Likewise the other two components give unique $w_2\in\ell_{02}$ with $\gamma'-w_2\in K_1$, $\alpha'+w_2\in K_3$, and $w_1\in\ell_{01}$ with $\gamma'-w_1\in K_2$, $\beta'+w_1\in K_3$. The map $\ker\kappa^1_\tau\to\ell_{01}\times\ell_{02}\times\ell_{03}$, $(\alpha',\beta',\gamma')\mapsto(w_1,w_2,w_3)$, is linear, and its kernel consists of triples with $\alpha'\in K_2\cap K_3$, $\beta'\in K_1\cap K_3$, $\gamma'\in K_1\cap K_2$, a space of dimension $3$. So $\dim\ker\kappa^1_\tau\le6$ and $\rk\kappa^1_\tau\ge3(2m+1)-6=3b$; since the target has dimension $3b$, equality holds. Then \eqref{C:eq:koszul} gives $\bR(T_\tau)\ge(3+6m-3)/2=3m$, and $3m>2m+2$ for $m\ge3$. Conclude as in Theorem~\ref{thm:counterexample14}.

(4) $\rk\tau^{x_i}=\rk\rho_i=m$ for $i=1,2,3$ by (i), and $\rk\tau^{x_1+x_2+x_3}=\rk\rho_0=m$. The total is $4m=r+b$, and Theorem~\ref{thm:S} applies.
\end{proof}

Non-principality in (3) also follows from (2) and Lemma~\ref{lem:collision}, since $6\le r$. For $m=2$ the construction gives $n=6$ with six points, which is $r+1$, and over $\CC$ the module is principal by \cite[Theorem~1.4]{JLP23}, as in every case with $n\le6$.

\begin{corollary}\label{C:cor:unsound}
The implication ``$A(\tau)$ smoothable $\Rightarrow$ $M(\tau)$ principal'' fails for nondegenerate $\tau$ of minimal format, already in length $14$, and also for $\tau$ whose rank-one scheme $\Sigma(\tau)$ is finite and reduced of length $r-1$. For these $\tau$ every $L\in\cY^{\rm sm}(\tau)$ meets $U$. Consequently non-smoothability of $A(\tau)$ cannot be derived from non-principality of $M(\tau)$ alone, nor from the hypothesis of Lemma~\ref{lem:collision} (a finite reduced rank-one scheme with at most $r$ points) alone, and the nested statement of Theorem~\ref{thm:nested} does not descend to the Hilbert scheme along $\tau\mapsto A(\tau)$ in general.
\end{corollary}

\begin{proof}
Theorems~\ref{thm:counterexample14} and~\ref{thm:counterexample-collision} for $m=3$, where $6=r-1$, together with Corollary~\ref{C:cor:socle}.
\end{proof}

\begin{remark}\label{C:rem:hard-instances}
Corollary~\ref{C:cor:unsound} does not decide whether $A(\tau)$ is smoothable on the no-instances produced by the reduction of Theorem~\ref{thm:main-hard}, which are padded by zero summands; by Lemma~\ref{C:lem:idealization}(5) their idealizations are fibre products $A(\tau')\times_KK[w]/(w)^2$. If $U_0$ is spanned by matrices of rank one, then the tensor $\tau$ has rank at most $r$, and Lemma~\ref{C:lem:P-basic}(2), applied to the tuple $\tau^\natural$ of format $(r,b)$, shows that the module $N$ over $K[x_1,\dots,x_a]$ is principal, whether or not $M$ is; so the $N$-face of Remark~\ref{C:rem:mirror} is not excluded by principality of $N$, and a proof that these idealizations are non-smoothable would have to exclude the condition of Theorem~\ref{thm:S} and its limits by properties of the map $x\mapsto\tau^x$, which the rank-one scheme of $\PP(U_0)$ does not see.
\end{remark}

\subsection{Binding tensors and smoothability}\label{C:sec:binding}

For $T\in V_1\otimes V_2\otimes V_3$ with $\dim V_i=n$ and $\xi\in V_1^*$, write $T(\xi)\in V_2\otimes V_3=\Hom(V_2^*,V_3)$, and similarly for contractions in the other factors. $T$ is $1_A$-generic if $T(\alpha)$ is invertible for some $\alpha\in V_1^*$. A binding tensor (Section~\ref{sec:prelim}, \cite{JLP23}) is $1$-generic in two of the three factors; after permuting the factors we assume that $T(\alpha)$ and $T(\beta)\in V_1\otimes V_3$ are invertible for some $\alpha\in V_1^*$, $\beta\in V_2^*$. For $1_A$-generic $T$ put $E(T)=\{T(\xi)T(\alpha)^{-1}:\xi\in V_1^*\}\subseteq\End(V_3)$. The structure tensor of an algebra $R$ is $T_R\in R^*\otimes R^*\otimes R$, $T_R(x,y)=xy$; it is binding, with $T_R(1)=\mathrm{Id}$ in both of the first two factors, and $E(T_R)=\{L_x:x\in R\}$ is the algebra of multiplication operators.

\begin{lemma}\label{C:lem:strassen}
Let $T$ be $1_A$-generic with $T(\alpha)$ invertible and $\xi\mapsto T(\xi)$ injective. If $\bR(T)=n$, there are $O$ and an $O$-subalgebra $\mathcal E\subseteq\End_O(V_3\otimes O)$, free of rank $n$, such that $\mathcal E\otimes F$ is conjugate to the diagonal algebra and $\mathcal E\otimes K\to\End(V_3)$ is an algebra isomorphism onto $E(T)$. In particular $E(T)$ is commutative and closed under composition.
\end{lemma}

\begin{proof}
By Lemma~\ref{C:lem:arc} there is $\tilde T\in V_1\otimes V_2\otimes V_3\otimes O$ reducing to $T$ with $\tilde T=\sum_{i=1}^nv_{1i}\otimes v_{2i}\otimes v_{3i}$ over $F$. Since $\tilde T(\alpha)$ reduces to $T(\alpha)$, it is invertible over $O$, and over $F$ this forces $(v_{3i})$ to be a basis and $\xi_i(\alpha)\ne0$ where $\xi_i=v_{1i}$. Then $\tilde T(\xi)\tilde T(\alpha)^{-1}v_{3j}=(v_{1j}(\xi)/v_{1j}(\alpha))v_{3j}$, so $\mathcal E=\{\tilde T(\xi)\tilde T(\alpha)^{-1}:\xi\in V_1^*\otimes O\}$ has $\mathcal E\otimes F$ inside the diagonal algebra $D_F$ of the basis $(v_{3j})$. The reduction of $\xi\mapsto\tilde T(\xi)\tilde T(\alpha)^{-1}$ is injective, so $\mathcal E$ is saturated of rank $n$, $\mathcal E\otimes F=D_F$, and $\mathcal E=D_F\cap\End_O(V_3\otimes O)$ is a subalgebra whose reduction is $E(T)$.
\end{proof}

This is the commutativity part of Strassen's equations and the first step of \cite[Theorem~3.2]{BL16}; we include the proof because it gives the next two statements in every characteristic.

\begin{proposition}[{\cite[Corollary~3.3]{BL16}}]\label{C:prop:algebra-mbr}
An algebra $R$ of dimension $n$ is smoothable if and only if $\bR(T_R)=n$.
\end{proposition}

\begin{proof}
If $\mathcal R$ is an $O$-smoothing, $T_{\mathcal R}$ is over $F$ isomorphic to the structure tensor of $F^n$, which has rank $n$, and it reduces to $T_R$; so $\bR(T_R)\le n$, and $\bR(T_R)\ge\rk T_R(1)=n$. Conversely, Lemma~\ref{C:lem:strassen} with $\alpha=1$ gives an $O$-algebra $\mathcal E$ with $\mathcal E\otimes F\cong F^n$ and $\mathcal E\otimes K\cong E(T_R)\cong R$, an $O$-smoothing.
\end{proof}

\begin{lemma}[{\cite[Proposition~2.3]{JLP23}}]\label{C:lem:binding-alg}
Let $T$ be binding, with witnesses $\alpha$ and $\beta$, and suppose $E(T)$ is commutative. Then $E(T)$ is an $n$-dimensional unital subalgebra of $\End(V_3)$, and $T\cong T_{E(T)}$.
\end{lemma}

\begin{proof}
Write $X_\xi=T(\xi)T(\alpha)^{-1}$ and $c_0=T(\alpha)\beta\in V_3$. Then $X_\xi c_0=T(\xi)\beta=T(\beta)\xi$, and $T(\beta)\colon V_1^*\to V_3$ is bijective. So $\xi\mapsto X_\xi$ is injective, $\dim E(T)=n$, and $X\mapsto Xc_0$ is a bijection $E(T)\to V_3$. For $X,Y\in E(T)$ let $Z\in E(T)$ be the element with $Zc_0=XYc_0$. For every $W\in E(T)$, commutativity gives $XYWc_0=WXYc_0=WZc_0=ZWc_0$, so $XY=Z$ on $E(T)c_0=V_3$. Thus $E(T)$ is a subalgebra, unital since $X_\alpha=\mathrm{Id}$. The bilinear map $(\xi,\eta)\mapsto T(\xi)\eta$ on $V_1^*\times V_2^*$ becomes, after the isomorphisms $\xi\mapsto X_\xi$, $\eta\mapsto$ the $W$ with $Wc_0=T(\alpha)\eta$, and $V_3\cong E(T)$, $c\mapsto$ the $Z$ with $Zc_0=c$, the map $(X_\xi,W)\mapsto X_\xi W$.
\end{proof}

Fix an algebraically closed $K$, with inputs over its prime field encoded in binary. Let $\mathrm{BMBR}_K$ be the problem: given a binding tensor $T$ together with witnesses $\alpha,\beta$, decide whether $\bR(T)=n$ over $K$. Let $\mathrm{SMOOTH}_K$ be the problem: given the structure constants of an algebra, decide whether it is smoothable over $K$.

\begin{theorem}\label{thm:binding-equiv}
$\mathrm{BMBR}_K$ and $\mathrm{SMOOTH}_K$ are polynomial-time many-one equivalent, for every algebraically closed field $K$.
\end{theorem}

\begin{proof}
$\mathrm{SMOOTH}_K\le\mathrm{BMBR}_K$: send $R$ to $T_R$ with witnesses $1,1$, and apply Proposition~\ref{C:prop:algebra-mbr}.

$\mathrm{BMBR}_K\le\mathrm{SMOOTH}_K$: binding tensors are concise, so $\xi\mapsto T(\xi)$ is injective. Compute a basis $X_{\xi_1},\dots,X_{\xi_n}$ of $E(T)$ and test whether its elements commute; all of this is linear algebra over the prime field. If they do not commute, $\bR(T)>n$ by Lemma~\ref{C:lem:strassen}, and the reduction outputs the fixed algebra $N_0=K[w_1,\dots,w_4]/J$ with $J=(w_1^2,w_1w_2,w_2^2,w_3^2,w_3w_4,w_4^2,w_1w_4+w_2w_3)$, which has Hilbert function $(1,4,3)$ and integer structure constants. Its point of $\Hilb^8(\AAA^4)$ has tangent space of dimension $25<32$ in every characteristic \cite[Proposition~5.1, Remark~5.2]{CEVV09}, so it is not on the $32$-dimensional component $\Hilb^8_{\rm sm}(\AAA^4)$, and $N_0$ is not smoothable by Lemma~\ref{C:lem:hilb-compare}. If they commute, Lemma~\ref{C:lem:binding-alg} gives $T\cong T_{E(T)}$, and the reduction outputs the structure constants of $E(T)$ in the basis $X_{\xi_i}$, computed by solving $X_{\xi_i}X_{\xi_j}=\sum_kc_{ij}^kX_{\xi_k}$. Since $\bR$ is invariant under isomorphism, Proposition~\ref{C:prop:algebra-mbr} shows that $\bR(T)=n$ if and only if $E(T)$ is smoothable.
\end{proof}

The tensors $T_\tau$ of the hardness theorem are $1_A$-generic but, when $a,b\ge2$, not binding (Section~\ref{sec:prelim}). So Theorem~\ref{thm:binding-equiv} concerns a disjoint class, and NP-hardness on binding tensors is equivalent to NP-hardness of smoothability, which is open. We now show that the obstruction used for the no-instances is empty on binding tensors.

\begin{lemma}[length obstruction]\label{C:lem:length-n}
Let $T$ be $1_A$-generic with $T(\alpha)$ invertible and $\xi\mapsto T(\xi)$ injective, and let $X_T=\PP(E(T))\cap\PP(\mathcal D_1)\subseteq\PP(\End V_3)$, where $\mathcal D_1$ is the cone of endomorphisms of rank at most one. If $\bR(T)=n$, then $X_T$ contains a closed subscheme of length $n$ that is a flat limit of $n$ reduced points. In particular, if $X_T$ is finite of length less than $n$, then $\bR(T)>n$.
\end{lemma}

\begin{proof}
In Lemma~\ref{C:lem:strassen}, the rank-one elements of the diagonal algebra $\mathcal E\otimes F$ are the multiples of its $n$ primitive idempotents, and $\PP(\mathcal E\otimes F)\cap\PP(\mathcal D_1)$ is the reduced scheme of these $n$ points (in diagonal coordinates it is cut out by the products $d_id_j$, $i\ne j$). The Hilbert scheme of $n$ points of $\PP(\End V_3)$ is proper, so this $F$-point extends to a flat family over $O$; its special fibre has length $n$ and lies in the closed sets $\PP(\mathcal D_1)$ and $\PP(\mathcal E\otimes K)=\PP(E(T))$.
\end{proof}

For $T=T_\tau$ one has $X_T\cong\Sigma(\tau)$, because $c\,\mathrm{Id}+\iota(\varphi)$ is invertible for $c\ne0$; Lemma~\ref{lem:collision} is a sharper form of this obstruction. For binding tensors it never applies.

\begin{lemma}\label{C:lem:rankone-LA}
Let $R=\prod_jR_j$ with $(R_j,\mathfrak m_j)$ local, and $X_R=\PP(E(T_R))\cap\PP(\mathcal D_1)$, identified with a subscheme of $\PP(R)$ via $x\mapsto L_x$.
\begin{enumerate}
\item $L_x$ has rank one if and only if $x$ lies in a single factor $R_j$ and either $R_j=K$, or $0\ne x\in\soc R_j=(0:\mathfrak m_j)$. So $(X_R)_{\rm red}=\bigsqcup_j\PP(\soc R_j)$, with $\soc K=K$.
\item The Zariski tangent space of $X_R$ at $[x]$, $x\in\soc R_j$, is $\{y\in R_j:y\mathfrak m_j\subseteq Kx\}/Kx$, which is nonzero if $R_j\ne K$. Hence $X_R$ is finite and reduced only if $R\cong K^n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\rk L_x=\dim xR=\sum_j\dim x_jR_j$, so rank one forces a single nonzero component $x=x_j$. A unit of $R_j$ gives rank $\dim R_j$. If $x\in\mathfrak m_j$ and $xR_j=Kx$, suppose $xy=cx$ with $y\in\mathfrak m_j$ and $c\ne0$; then $x=x(c^{-1}y)^k\in x\mathfrak m_j^k=0$ for large $k$, a contradiction; so $x\mathfrak m_j=0$. Conversely $xR=Kx$ for $x\in\soc R_j$. (2) $\mathcal D_1$ is smooth at a rank-one point $P$ with tangent space $\{Y:Y(\ker P)\subseteq\im P\}$, and its ideal is radical. Here $\ker L_x=\mathfrak m_j\times\prod_{i\ne j}R_i$ and $\im L_x=Kx$, and $L_y(\ker L_x)\subseteq Kx$ forces $y\in R_j$ and $y\mathfrak m_j\subseteq Kx$. If $\dim\soc R_j\ge2$ any $y\in\soc R_j\setminus Kx$ works. Otherwise let $k$ be maximal with $\mathfrak m_j^k\ne0$; if $R_j\ne K$ then $k\ge1$, $\mathfrak m_j^k=\soc R_j=Kx$, and any $y\in\mathfrak m_j^{k-1}\setminus\mathfrak m_j^k$ works.
\end{proof}

\begin{theorem}\label{C:thm:dichotomy}
For every algebra $R$ of dimension $n$, either $X_R$ has positive dimension, or $R$ is Gorenstein and there is a closed embedding $\Spec R\hookrightarrow X_R$. In both cases $X_R$ contains closed subschemes of length $n$.
\end{theorem}

\begin{proof}
If some factor $R_j$ has $\dim\soc R_j\ge2$, then $\PP(\soc R_j)\subseteq X_R$ is positive-dimensional. Otherwise every factor is local Gorenstein, so there is $\varphi\in R^*$ with $(x,y)\mapsto\varphi(xy)$ nondegenerate. Let $(x_i)$ be a basis and $(x_i^\vee)$ the dual basis with $\varphi(x_ix_j^\vee)=\delta_{ij}$, and $\Delta=\sum_ix_i\otimes x_i^\vee\in R\otimes R$; we regard the second factor as a coefficient ring $R'=R$. Expanding $ax_i=\sum_j\varphi(ax_ix_j^\vee)x_j$ and $ax_j^\vee=\sum_i\varphi(x_iax_j^\vee)x_i^\vee$ shows $(a\otimes1)\Delta=(1\otimes a)\Delta$ for all $a\in R$. Hence for $c=\sum_kx_k\otimes r_k$ we get $\Delta c=(1\otimes\textstyle\sum_kx_kr_k)\Delta$, so the $R'$-linear operator $L_\Delta$ has image in $R'\Delta$, and all its $2\times2$ minors vanish. The coordinates of $\Delta$ are $x_1^\vee,\dots,x_n^\vee$, which span $R'$ and so generate the unit ideal. Thus $\Delta$ defines a morphism $f\colon\Spec R\to X_R\subseteq\PP(R)$. On $\Spec R_j$ some coordinate is a unit $u$ of $R_j$, and the affine coordinates $x_i^\vee/u$ span $R_j$, so they generate it as an algebra and $f|_{\Spec R_j}$ is a closed embedding into an affine chart. The closed point of $\Spec R_j$ maps to $w_j=(\mathrm{id}\otimes\pi_j)\Delta$, with $\pi_j$ the residue map, and $aw_j=\pi_j(a)w_j$ for all $a$, so $w_j\in\soc R_j$. Distinct $j$ give distinct points, so $f$ is injective and a closed embedding.
\end{proof}

\begin{corollary}\label{C:cor:slice-void}
On a binding tensor $T$ the length obstruction of Lemma~\ref{C:lem:length-n}, of which Lemma~\ref{lem:collision} is a sharper form on the tensors $T_\tau$, can certify $\bR(T)>n$ only if $E(T)$ is not commutative, which the $A$-Strassen equations already detect in polynomial time: if $E(T)$ is commutative, then $T\cong T_R$ and $X_T\cong X_R$ contains subschemes of length $n$. When $R$ is Gorenstein, the subscheme $f(\Spec R)$ of Theorem~\ref{C:thm:dichotomy} spans $\PP(R)$, and it is a flat limit of reduced points exactly when $R$ is smoothable; so testing the scheme-theoretic refinement of the obstruction on this subscheme is testing smoothability itself.
\end{corollary}

\begin{proof}
If $E(T)$ is commutative, Lemma~\ref{C:lem:binding-alg} gives $T\cong T_R$ with $R=E(T)$, and $E(T)$ is conjugate to $E(T_R)$, so $X_T\cong X_R$. If $X_R$ is positive-dimensional it is not finite; otherwise Theorem~\ref{C:thm:dichotomy} gives a subscheme of length $n$, so $X_T$ is not finite of length less than $n$. The last sentence is Lemma~\ref{C:lem:hilb-compare} for the scheme $f(\Spec R)\cong\Spec R$, which lies in an affine chart because $K$ is infinite; it spans $\PP(R)$ because its coordinates $x_i^\vee$ are linearly independent.
\end{proof}

\subsection{Cubic forms and Gorenstein algebras}\label{C:sec:cubic}

A symmetric tensor $G\in V^*\otimes V^*\otimes V^*$, $\dim V=n$, has symmetric border rank $\bR_{\rm s}(G)$, the least $q$ with $G$ in the closure of the sums of $q$ tensors $c\,\lambda\otimes\lambda\otimes\lambda$ with $c\in K$, $\lambda\in V^*$. In characteristic $0$ or greater than $3$ symmetric tensors are cubic forms, and $\bR_{\rm s}$ is the border Waring rank.

\begin{proposition}\label{C:prop:cubic}
Let $G\in V^*\otimes V^*\otimes V^*$ be symmetric, and suppose $\beta=G(\ell,\cdot,\cdot)$ is nondegenerate for some $\ell\in V$. Define $x\circ y$ by $\beta(x\circ y,z)=G(x,y,z)$. The following are equivalent: (1) $\bR(G)=n$; (2) $\bR_{\rm s}(G)=n$; (3) $\circ$ is associative and $(V,\circ)$ is a smoothable algebra. In that case $(V,\circ)$ is Gorenstein with unit $\ell$, and $G(x,y,z)=\varphi(x\circ y\circ z)$ for $\varphi=\beta(\cdot,\ell)$. Conversely, for every algebra $R$ with $\varphi\in R^*$ such that $\varphi(xy)$ is nondegenerate, $G(x,y,z)=\varphi(xyz)$ is such a tensor with $\ell=1$ and $(V,\circ)=R$; so $R$ is smoothable if and only if $\bR_{\rm s}(G)=n$.
\end{proposition}

\begin{proof}
$\circ$ is commutative, and $\ell\circ y=y$ since $\beta(\ell\circ y,z)=G(\ell,y,z)=\beta(y,z)$. The operators $L_x\colon y\mapsto x\circ y$ are conjugate by $\beta$ to $G(x)G(\ell)^{-1}$, so $E(G)$ is conjugate to $\{L_x\}$. (1)$\Rightarrow$(3): $G$ is $1_A$-generic and concise, so by Lemma~\ref{C:lem:strassen} the $L_x$ commute, that is $x\circ(y\circ z)=y\circ(x\circ z)$; with commutativity, $(x\circ y)\circ z=z\circ(x\circ y)=x\circ(z\circ y)=x\circ(y\circ z)$. So $R=(V,\circ)$ is an algebra, $\beta(x\circ y,z)$ is symmetric, $\beta$ is invariant, and $R$ is Gorenstein with $\varphi(x\circ y\circ z)=\beta(x\circ y,z\circ\ell)=G(x,y,z)$. Since $G$ is obtained from $T_R$ by the isomorphism $\beta\colon V\to V^*$ on the third factor, $\bR(T_R)=n$ and $R$ is smoothable by Proposition~\ref{C:prop:algebra-mbr}. (3)$\Rightarrow$(2): let $\mathcal R$ be an $O$-smoothing and $\tilde\varphi\in\mathcal R^*$ a lift of $\varphi$. Over $F$, in the basis of idempotents $e_i$ with dual basis $e_i^*$, $\tilde\varphi(xyz)=\sum_i\tilde\varphi(e_i)\,e_i^*(x)e_i^*(y)e_i^*(z)$, a sum of $n$ symmetric rank-one tensors reducing to $G$. (2)$\Rightarrow$(1): a symmetric decomposition is a decomposition, and $\bR(G)\ge\rk G(\ell)=n$. The converse statement is the same computation: $\beta(x\circ y,z)=\varphi(xyz)=\beta(xy,z)$ gives $x\circ y=xy$.
\end{proof}

A symmetric $1_A$-generic tensor is $1$-generic in all three factors, hence binding. So the square-zero hardness class has no symmetric counterpart, and minimal symmetric border rank of such tensors is the Gorenstein case of Theorem~\ref{thm:binding-equiv}: on inputs $(G,\ell)$ for which $\circ$ is associative, a condition checkable in polynomial time, the problem is polynomial-time equivalent to smoothability of Gorenstein algebras given with a nondegenerate functional. We did not find an explicit non-smoothable Gorenstein algebra valid in every characteristic to serve as a fixed no-instance for the non-associative inputs.

The idealization can be pushed into the Gorenstein world by Macaulay's trivial extension $G(R)=R\ltimes R^*$, where $R^*$ is the dual module; it is Gorenstein, with nondegenerate functional $(x,f)\mapsto f(1)$.

\begin{proposition}\label{C:prop:trivext}
\begin{enumerate}
\item If $R$ is smoothable, so is $G(R)$.
\item Let $R=\bigoplus_{w=0}^dR_w$ be positively graded with $R_0=K$. Then $R$ is smoothable if and only if some $L$ with $(G(R),L)$ a smoothable pair, $\dim L=\dim R$, satisfies $L\cap\soc R=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) If $\mathcal R$ is an $O$-smoothing, $\mathcal R\ltimes\mathcal R^*$ is free, reduces to $G(R)$, and over $F$ is $(F[\varepsilon]/\varepsilon^2)^N$ with $\mathcal R^*\otimes F\mapsto(\varepsilon)^N$. As in Proposition~\ref{C:prop:easy}, $(G(R),R^*)$ is a smoothable pair. (2) If $R$ is smoothable, $L=R^*$ works by (1), and $R^*\cap R=0$. Conversely, give $R_w$ weight $w$ and $(R_w)^*$ weight $c-w$ with $c>2d$; this is an algebra grading of $G(R)$ in which $R$ has the weights below $c-d$ and $R^*$ the weights from $c-d$ on. If $L\cap\soc R=0$ then $L\cap R=0$, because $L\cap R$ is an ideal of the local algebra $R$ and a nonzero one meets the socle. The limit of $L$ under the weight action as the parameter tends to $\infty$ is $\bigoplus_w\mathrm{pr}_w(L\cap G(R)_{\le w})$, as in Lemma~\ref{C:lem:torus}(3), and it has no component of weight below $c-d$; so it is $R^*$, and $(G(R),R^*)$ is a smoothable pair. The quotient of an $O$-smoothing of $(G(R),R^*)$ by its ideal is an $O$-smoothing of $G(R)/R^*\cong R$.
\end{proof}

With Proposition~\ref{C:prop:easy} and Proposition~\ref{C:prop:cubic} we obtain the chain: $M(\tau)$ principal $\Rightarrow$ $A(\tau)$ smoothable $\Rightarrow$ $G(A(\tau))$ smoothable $\Rightarrow$ the symmetric tensor $\varphi(xyz)$ of $G(A(\tau))$ has minimal symmetric border rank, in $4n$ variables. Corollary~\ref{C:cor:unsound} shows that the first arrow cannot be reversed in general; by Proposition~\ref{C:prop:trivext}(2) reversing the second is again a socle-avoidance statement, now for $\soc A(\tau)\supseteq M_1$.

Finally, by Lemma~\ref{C:lem:products}(1), smoothability is closed under the conjunction $R_1\times R_2$ for free, so a reduction from an NP-hard problem to smoothability must supply an existential mechanism; for border rank it is the choice of the approximating decomposition. We do not know an algebra construction that is smoothable if and only if one of two given algebras is.
% Section 10 (writer D): equations of the minimal border rank locus
\section{Equations of the minimal border rank locus}\label{sec:equations}

\providecommand{\Kb}{\overline{K}}
\providecommand{\FFb}{\overline{\FF}}
\providecommand{\cK}{\mathcal K}
\providecommand{\cC}{\mathcal C}
\providecommand{\cX}{\mathcal X}
\providecommand{\cY}{\mathcal Y}
\providecommand{\Diag}{\mathrm{Diag}}
\providecommand{\Dom}{\operatorname{Dom}}
\providecommand{\coRP}{\mathrm{coRP}}
\providecommand{\BPP}{\mathrm{BPP}}

This section asks what the hardness theorem says about equations. Lower bounds for border rank are proved by exhibiting an equation of $V_n$ that does not vanish at the tensor in question, and the geometric complexity programme looks for such equations among representation-theoretic objects. On the square-zero class the $A$-Strassen and $A$-End-closed equations vanish identically, and over $\CC$ so do all Strassen, End-closed and $111$-equations (Lemma~\ref{A:lem:Ttau} and \S\ref{A:ssec:equations}), while membership in $V_n$ is NP-hard (Theorem~\ref{thm:main-hard}). We draw four kinds of consequences. Conditionally on standard complexity hypotheses, there are no small separating equations (Theorem~\ref{thm:barrier-concise}), no polynomial family of small equations or rank tests completes the $111$-equations (Theorem~\ref{thm:no-small-equations}), and no polynomial-time certificate of non-smoothability or non-principality can work on all no-instances (Theorem~\ref{thm:certificate-barrier}). Unconditionally, an explicit concise $111$-abundant tensor needs separating equations of degree $2^{\Omega(\sqrt n)}$ in a single coordinate, and no occurrence or multiplicity obstruction of smaller degree separates its orbit closure from $V_n$ (Theorems~\ref{thm:unconditional-degree} and~\ref{D:thm:gct}). Section~\ref{D:ssec:not} records what does not follow.

\subsection{Conventions}\label{D:ssec:conv}

Throughout, $K$ is algebraically closed with prime field $\FF\in\{\QQ,\FF_p\}$. Let $X\subseteq K^N$ be closed. An \emph{equation} of $X$ is a nonzero polynomial vanishing on $X$; it \emph{separates} a point $z\notin X$ if it does not vanish at $z$. A \emph{circuit} is a constant-free arithmetic circuit with gates $+,-,\times$ and the constant $1$; its size is its number of gates. It computes a polynomial with integer coefficients, which we read over $\FF$. An integer of bit length $\ell$ costs $O(\ell)$ gates, so circuits with integer constants written in binary are covered. A \emph{division circuit} may also use gates $\div$; it is \emph{admissible} if no division gate divides by the zero rational function, and then it computes a rational map $\Phi$ whose \emph{domain} $\Dom\Phi$ is the set of points at which no divisor of a division gate vanishes. $\Dom\Phi$ is a nonempty Zariski open set.

All varieties below are defined over $\FF$: $V_n$ (\S\ref{A:ssec:border}), the principal component $Z_{r,n}$ (\S\ref{A:ssec:principal}) and the varieties constructed from them. Every point $z\notin X$ with coordinates in $\FF$ is separated by an equation with coefficients in $\FF$, hence by some circuit; the question is how large it must be. A decision procedure runs in the bit model (\S\ref{A:ssec:complexity}).

\paragraph{The hardness input.} We use the reduction of Theorem~\ref{thm:main-hard} as a black box. For our $K$ it is a deterministic polynomial-time map $x\mapsto\tau_x$ from an NP-complete language $L=L_K$ to square-zero data in minimal format whose entries lie in $\FF$, given as integers, such that
\[
x\in L\iff T_{\tau_x}\in V_{n(x)}(K)\iff\iota(\tau_x)\in Z_{r(x),n(x)}(K),
\]
the second equivalence being \eqref{A:eq:Ttau-principal}. We may and do assume each $\tau_x$ concise in its support $\Hom(K^{N_0},K^{N_1})$ (\S\ref{A:ssec:squarezero}). The size $n(x)$ is at most a polynomial in $|x|$. Every output is concise, $1_A$-generic, satisfies the $A$-Strassen and $A$-End-closed equations, is not binding once $a,b\ge2$, and over $\CC$ is $111$-sharp (Lemma~\ref{A:lem:Ttau} and \cite[Props.~1.2 and~3.2]{JLP23}).
\subsection{The barrier lemma}\label{D:ssec:barrier}

\begin{definition}\label{D:def:ratgen}
A \emph{rationally generated family} over $\FF$ is a family of closed sets $X_m\subseteq K^{p(m)}$, indexed by $m$ in $\NN$ or in $\NN^j$ and with $p$ polynomial, together with a deterministic polynomial-time algorithm that on input $1^m$ outputs an admissible division circuit $\Phi_m:K^{t(m)}\dashrightarrow K^{p(m)}$ with $X_m=\overline{\Phi_m(\Dom\Phi_m)}$.
\end{definition}

When no division gates are used this is the notion of a \emph{uniformly generated} family of Bl\"aser, Ikenmeyer, Lysikov, Pandey and Schreyer \cite[Def.~8.12]{BIL+19}. The divisions allow orbit closures under $\GL$-actions such as conjugation.

\begin{lemma}[identity testing]\label{D:lem:pit}
There is a randomized polynomial-time algorithm that, given a circuit $N$ of size $s$ in $v$ variables and, optionally, a point $z\in\ZZ^v$ of bit length $\ell$, decides whether $N\equiv0$ as a polynomial over $\FF$, respectively whether $N(z)=0$ in $\FF$, with one-sided error: a zero is never reported nonzero, and a nonzero is reported zero with probability at most $1/6$.
\end{lemma}

\begin{proof}
The polynomial computed by $N$ has degree at most $2^s$. \emph{Values, $\FF=\FF_p$:} evaluate gate by gate modulo $p$; this is exact. \emph{Values, $\FF=\QQ$:} put $\mu=\max(2,|z_1|,\dots,|z_v|)$. By induction along a topological order of the gates, the $i$-th gate has absolute value at most $\mu^{2^i}$ (sums and products of numbers bounded by $\mu^{2^{i-1}}\ge2$ are bounded by $\mu^{2^i}$), so $|N(z)|\le2^{B}$ with $B=2^s(\ell+1)$, and a nonzero $N(z)$ has at most $B$ prime divisors. Choose $X$ with $\pi(X)\ge2B$ and $\pi(X)\ge X/(2\ln X)$ (Chebyshev's bound); $\log X=O(s+\log\ell)$ suffices. For $m$ uniform in $\{1,\dots,X\}$, computing $N(z)\bmod m$ gate by gate, the probability that $m$ is a prime not dividing $N(z)$ is at least $(\pi(X)-B)/X\ge1/(4\ln X)$. Report ``nonzero'' if any of $O(\log X)$ independent trials gives a nonzero residue. \emph{Identity, $\FF=\QQ$:} if $N\not\equiv0$, a point $z$ uniform in $\{1,\dots,2^{s+3}\}^v$ has $N(z)\ne0$ with probability at least $7/8$ by the Schwartz--Zippel lemma \cite{Sch80,Zip79}; then test $N(z)\ne0$ as above. \emph{Identity, $\FF=\FF_p$:} let $e=s+3$, pick a monic $\varphi\in\FF_p[y]$ of degree $e$ uniformly, and evaluate $N$ at a uniform point of $R^v$, $R=\FF_p[y]/(\varphi)$. A zero polynomial gives zero in every commutative $\FF_p$-algebra. If $\varphi$ is irreducible, which happens with probability at least $1/(2e)$ by Gauss's count of irreducible polynomials, $R$ is a field with $p^e\ge2^{s+3}$ elements and Schwartz--Zippel gives a nonzero value with probability at least $7/8$. Report ``nonzero'' if any of $O(e)$ independent trials does. In all cases the error is one-sided and is reduced below $1/6$ by repetition.
\end{proof}

\begin{lemma}[barrier lemma]\label{lem:barrier}
Let $(X_m)$ be rationally generated over $\FF$. Let $L$ be a language with a polynomial-time map $x\mapsto(m(x),z_x)$, where $m(x)$ is bounded by a polynomial in $|x|$ and $z_x\in\ZZ^{p(m(x))}$ is read in $\FF$, such that $x\in L\iff z_x\in X_{m(x)}$. Suppose there is a polynomial $s$ such that for all but finitely many $x\notin L$ some equation of $X_{m(x)}$ computed by a circuit of size at most $s(|x|)$ separates $z_x$. Then the complement of $L$ lies in $\MA$. In particular, if $L$ is NP-hard, then $\coNP\subseteq\MA$.
\end{lemma}

\begin{proof}
\emph{Composition.} Let $C$ be a circuit in $p(m)$ variables and $\Phi=\Phi_m$. Replace every gate $g$ of the division circuit $C\circ\Phi$ by a pair $(N_g,D_g)$ of circuits: inputs and $1$ become $(u_i,1)$ and $(1,1)$; $g=g'\pm g''$ becomes $(N'D''\pm N''D',D'D'')$; $g=g'g''$ becomes $(N'N'',D'D'')$; $g=g'/g''$ becomes $(N'D'',D'N'')$. By induction, $D_g$ is not the zero polynomial (for a division gate, $N''\not\equiv0$ because $\Phi$ is admissible and $C$ has no divisions), and at every $u\in\Dom\Phi$ we have $D_g(u)\ne0$ and $N_g(u)/D_g(u)=g(u)$. Let $(N,D)$ be the pair of the output gate. Its size is $O(|C|+|\Phi|)$, and we claim
\begin{equation}\label{D:eq:vanish}
C \text{ vanishes on } X_m \iff N\equiv0 .
\end{equation}
If $N\equiv0$, then $C(\Phi(u))=0$ for $u\in\Dom\Phi$, so $C$ vanishes on the dense subset $\Phi(\Dom\Phi)$ of $X_m$, hence on $X_m$. Conversely, if $C$ vanishes on $X_m$, then $N(u)=0$ for every $u$ in the nonempty open set $\Dom\Phi$ of the irreducible space $K^{t(m)}$, so $N\equiv0$.

\emph{Protocol.} On input $x$, Merlin sends a circuit $C$ of size at most $s(|x|)$ in $p(m(x))$ variables. Arthur computes $\Phi_{m(x)}$ and $(N,D)$, and accepts if and only if the algorithm of Lemma~\ref{D:lem:pit} reports $N\equiv0$ and reports $C(z_x)\ne0$. Everything is polynomial in $|x|$.

If $x\notin L$ is not one of the finitely many exceptions, Merlin sends the promised separating equation. Then $N\equiv0$ by \eqref{D:eq:vanish}, which is reported with certainty, and $C(z_x)\ne0$ is reported with probability at least $5/6$. If $x\in L$ and $C$ is arbitrary, either $N\equiv0$, in which case $C$ vanishes on $X_m\ni z_x$, so $C(z_x)=0$ and Arthur rejects with certainty; or $N\not\equiv0$, which is reported with probability at least $5/6$, and Arthur rejects. The finitely many exceptions are decided by table lookup. This is an $\MA$ protocol for the complement of $L$. If $L$ is NP-hard, its complement is coNP-hard under many-one reductions, and $\MA$ is closed under them.
\end{proof}

\begin{remark}\label{D:rem:barrier}
(1) Lemma~\ref{lem:barrier} is the argument of \cite[Thm.~8.13]{BIL+19} (proof read), which follows Bl\"aser, Ikenmeyer, Jindal and Lysikov \cite[Thm.~4]{BIJL18}. There the conclusion is stated as $\coNP\subseteq\exists\mathrm{BPP}$, a class that \cite[p.~2]{BIJL18} notes is contained in $\MA$; the hypothesis there is that \emph{every} $X_m$ is cut out by equations of polynomial circuit size (\cite[Def.~8.11]{BIL+19}). Our version allows rational parametrizations and positive characteristic, and it only asks for separating equations at the points $z_x$ with $x\notin L$, which is what makes Theorem~\ref{thm:barrier-concise} a statement about specific concise tensors.
(2) By Boppana, H\aa stad and Zachos \cite{BHZ87}, $\coNP\subseteq\MA\subseteq\mathrm{AM}$ implies that the polynomial hierarchy collapses to $\Sigma_2^p$. So every statement below conditional on $\coNP\not\subseteq\MA$ holds if the hierarchy does not collapse to its second level.
(3) The lemma, and everything deduced from it below, concerns constant-free circuits, equivalently circuits with rational (in characteristic $p$: prime-field) constants of polynomial bit length. Circuits with other constants are not covered.
\end{remark}

\subsection{Three rationally generated varieties and the barrier on the square-zero class}\label{D:ssec:three}

\paragraph{(i) The minimal border rank locus.} $V_n$ is the closure of the image of $\sigma_n$ (\S\ref{A:ssec:border}), a polynomial map computed by a circuit of size $O(n^4)$ that is produced in polynomial time.

\paragraph{(ii) The principal component.} $Z_{r,n}$ is the closure of the image of $\Phi(g,D_1,\dots,D_r)=(gD_kg^{-1})_k$, $D_k$ diagonal. Compute $g^{-1}$ by Gaussian elimination without pivoting on the symbolic matrix $g$: the pivots are ratios of leading principal minors, which are nonzero polynomials, so the division circuit is admissible and has size $O(n^3+rn^3)$. Its domain contains the dense open set of $g$ with nonzero leading principal minors, whose image is dense in the image of $\GL_n\times(K^n)^r$, which in turn is dense in $Z_{r,n}$.

\paragraph{(iii) The circuit-span variety.} Fix $N_0,N_1,r$ with $N_0+N_1\le r+1=:n$, and index sets $R=\{1,\dots,N_1\}$ and $C=\{n-N_0+1,\dots,n\}$, which are disjoint. For $H\in K^{n\times n}$, with rows indexed by $1,\dots,n$ and columns by $0,\dots,r$, $A\in K^{N_1\times N_1}$, $B\in K^{N_0\times N_0}$ and $M\in K^{r\times r}$ put $X=A\,H_{R,\bullet}$ (the rows of $H$ in $R$) and $W=B\,\bigl((H^{-1})_{\bullet,C}\bigr)^{\mathsf T}$, with columns $x_0,\dots,x_r$ and $w_0,\dots,w_r$, and
\[
\Psi(H,A,B,M)=\Bigl(\sum_{i=1}^{r}M_{ki}\,x_iw_i^{\mathsf T}\Bigr)_{k=1}^{r}\in\Hom(K^{N_0},K^{N_1})^r .
\]
Since $H_{R,\bullet}(H^{-1})_{\bullet,C}=\mathrm{Id}_{R,C}=0$, we have $XW^{\mathsf T}=0$, that is $\sum_{i=0}^rx_iw_i^{\mathsf T}=0$. Computing $H^{-1}$ by Gaussian elimination without pivoting, as in (ii), makes $\Psi$ an admissible division circuit whose domain is a dense open subset of $\{\det H\ne0\}$. Let $Y_{N_0,N_1,r}$ be the closure of $\Psi(\Dom\Psi)$, equivalently of $\Psi(\{\det H\ne0\})$; it is rationally generated. Let $S\subseteq\Hom(K^{N_0},K^{N_1})^r$ be the set of linearly independent tuples whose span is a concise space spanned by a circuit, i.e.\ lies in $\cC_{r+1}(N_0,N_1)$ and is concise (\S\ref{A:ssec:squarezero}).

\begin{lemma}\label{D:lem:Y}
(a) $S\subseteq\Psi(\{\det H\ne0\})\subseteq Y_{N_0,N_1,r}\subseteq\{\sigma:\ T_\sigma\in V_n\}$, where $T_\sigma=e_0\otimes\mathrm{Id}+\sum_ke_k\otimes\iota(\sigma_k)$ in minimal format.
(b) For linearly independent concise $\tau$: $\tau\in Y_{N_0,N_1,r}\iff T_\tau\in V_n$.
\end{lemma}

\begin{proof}
(a) \emph{$S$ lies in the image.} Let $\tau\in S$ and let its span be spanned by the circuit $x_iw_i^{\mathsf T}$, $0\le i\le r$, normalized so that $\sum_ix_iw_i^{\mathsf T}=0$. Conciseness means that the $x_i$ span $K^{N_1}$ and the $w_i$ span $K^{N_0}$ (\S\ref{A:ssec:squarezero}), so $X$ and $W$ have full row ranks $N_1$, $N_0$, and the rows $\omega_1,\dots,\omega_{N_0}$ of $W$ are orthogonal to the rows of $X$ for the standard bilinear form on $K^n$. Choose $h_c$, $c\in C$, with $h_c\cdot\omega_{c'}=\delta_{cc'}$ (possible as the $\omega$'s are independent), and a basis of a complement of $\operatorname{row}(X)$ inside $\{\omega_1,\dots,\omega_{N_0}\}^{\perp}$, which has dimension $n-N_0-N_1$. Let $H$ have the rows of $X$ in the positions $R$, the $h_c$ in the positions $C$, and the complement basis elsewhere. If a combination of these rows vanishes, pairing with $\omega_{c}$ kills the coefficient of $h_c$, and the remaining rows are independent; so $H$ is invertible. Moreover $H\omega_c^{\mathsf T}=e_c$, so the columns of $H^{-1}$ in $C$ are the $\omega_c^{\mathsf T}$. Thus $\Psi(H,\mathrm{Id},\mathrm{Id},M)$ produces exactly these $x_i,w_i$. The products $x_iw_i^{\mathsf T}$, $1\le i\le r$, form a basis of the span, and $M$ is the matrix expressing $\tau$ in it.

\emph{The image lies in the border rank locus.} The set $\{\sigma:\ T_\sigma\in V_n\}$ is closed, since $\sigma\mapsto T_\sigma$ is affine-linear. It therefore suffices to show $T_\sigma\in V_n$ for $\sigma=\Psi(H,A,B,M)$ with $H,A,B$ invertible, whose image is dense in $Y_{N_0,N_1,r}$. Order the basis of $K^n$ so that $\iota$ places $\Hom(K^{N_0},K^{N_1})$ in the rows $R$ and columns $C$; a permutation of this basis does not affect membership in $V_n$ or in $Z_{r,n}$. Let $D_k=\Diag(0,M_{k1},\dots,M_{kr})$. Then the $(R,C)$-block of $HD_kH^{-1}$ is $\sum_iM_{ki}H_{R,i}(H^{-1})_{i,C}$, and $x_iw_i^{\mathsf T}=A\,H_{R,i}(H^{-1})_{i,C}\,B^{\mathsf T}$, so $\sigma_k=A\,(HD_kH^{-1})_{R,C}\,B^{\mathsf T}$. Let $G$ be block-diagonal, equal to $A$ on $R$, to $B^{-\mathsf T}$ on $C$ and to the identity elsewhere, and let $\Delta_t$ be diagonal with entries $t^{-1}$ on $R$, $t$ on $C$ and $1$ elsewhere. For any matrix $Y$ the entries of $t^2\Delta_tY\Delta_t^{-1}$ are $Y_{RC}$ on $R\times C$ and $t^{e}Y_{jk}$ with $e\ge1$ elsewhere. Hence, as $t\to0$, the simultaneously diagonalizable tuples $\bigl(t^2\,G\Delta_tHD_kH^{-1}\Delta_t^{-1}G^{-1}\bigr)_k$ converge to $(\iota(A(HD_kH^{-1})_{R,C}B^{\mathsf T}))_k=\iota(\sigma)$. Here convergence means that the tuple is a polynomial in $t$ with value $\iota(\sigma)$ at $t=0$, so $\iota(\sigma)\in Z_{r,n}$, and $T_\sigma=T_{\iota(\sigma)}$ has border rank at most $n$ by Lemma~\ref{C:lem:principal-basic}(3), that is $T_\sigma\in V_n$. (Lemma~\ref{C:lem:principal-basic}(3) needs neither conciseness nor independence of the $\sigma_k$, which may fail on the image of $\Psi$.)

(b) ($\Rightarrow$) is (a). ($\Leftarrow$) Let $U_0=\spn\tau$. By Theorem~\ref{thm:criterion}, $U_0\in\overline{\cC_{r+1}}$. The set $G^\circ$ of concise $r$-spaces is open in the Grassmannian and contains $U_0$, so $U_0\in\overline{\cC_{r+1}\cap G^\circ}$. Let $\pi$ send an independent tuple to its span. It is a principal $\GL_r$-bundle, trivial over the standard affine charts, hence an open map, and for an open continuous map $\pi^{-1}(\overline{Q})=\overline{\pi^{-1}(Q)}$. With $Q=\cC_{r+1}\cap G^\circ$ we have $\pi^{-1}(Q)=S$, so $\tau\in\overline S\subseteq Y_{N_0,N_1,r}$ by (a).
\end{proof}

\begin{theorem}[barrier on the concise square-zero class]\label{thm:barrier-concise}
Let $K$ be algebraically closed, assume $\coNP\not\subseteq\MA$, and let $x\mapsto\tau_x$ be the reduction of Theorem~\ref{thm:main-hard}. For every polynomial $s$ there are infinitely many $x\notin L$, giving infinitely many distinct tensors $T=T_{\tau_x}\notin V_n$ (concise, $1_A$-generic, satisfying the $A$-Strassen, $A$-End-closed and, over $\CC$, the $111$-equations), such that:
\begin{enumerate}
\item every equation of $V_n$ separating $T$ has circuit size greater than $s(n)$;
\item every equation of the principal component $Z_{r,n}$ separating $\iota(\tau_x)$ has circuit size greater than $s(n)$;
\item every equation of $Y_{N_0,N_1,r}$ separating $\tau_x$ has circuit size greater than $s(n)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Each of the three families is rationally generated (\S\ref{D:ssec:three}, indexed by $n$, by $(r,n)$, and by $(N_0,N_1,r)$), and by the hardness input, \eqref{A:eq:Ttau-principal} and Lemma~\ref{D:lem:Y}(b), $x\in L$ if and only if the point $T_{\tau_x}$, $\iota(\tau_x)$, respectively $\tau_x$, lies in the corresponding variety. Fix one of the three statements and suppose that only finitely many $x\notin L$ violate it. Let $n(x)\le p(|x|)$ with $p$ increasing, and $s$ increasing without loss of generality. Then for all but finitely many $x\notin L$ there is a separating equation of size at most $s(n(x))\le s(p(|x|))$, and Lemma~\ref{lem:barrier} gives $\coNP\subseteq\MA$. So infinitely many $x\notin L$ satisfy the statement. They give infinitely many distinct points: if they gave only finitely many, each would have a separating circuit of size at most some $c_0$; the argument applied to $s+c_0$ gives infinitely many $x\notin L$ whose points have no separating circuit of size at most $s(n(x))+c_0$, so these points are new, and they satisfy the statement for $s$, a contradiction. The properties in parentheses are Lemma~\ref{A:lem:Ttau} with \cite[Props.~1.2, 3.2]{JLP23}.
\end{proof}

Statement~3 is the strongest. If $f$ is an equation of $V_n$ or of $Z_{r,n}$ separating $T_{\tau_x}$ or $\iota(\tau_x)$, then $\sigma\mapsto f(T_\sigma)$, respectively $\sigma\mapsto f(\iota(\sigma))$, vanishes on $Y_{N_0,N_1,r}$ by Lemma~\ref{D:lem:Y}(a) and \eqref{A:eq:Ttau-principal}, is nonzero at $\tau_x$, and has circuit size $|f|+O(n^3)$. So no small equation of the minimal border rank locus separates these instances even after restriction to the $rN_0N_1$ coordinates of the corner. The theorem names no instance; it asserts that small separating equations fail somewhere on an explicit class. Degree plays no role in it.

\begin{corollary}[smoothable algebras, conditionally]\label{D:cor:smooth}
Suppose some deterministic polynomial-time reduction maps an NP-complete language to smoothability of algebras given by integer structure constants (equivalently, by Theorem~\ref{thm:binding-equiv}, to minimal border rank of concise binding tensors). Unless $\coNP\subseteq\MA$, for every polynomial $s$ infinitely many non-smoothable output algebras of dimension $N$ have no separating equation of size at most $s(N)$ for the variety of smoothable algebras.
\end{corollary}

\begin{proof}
The variety of smoothable algebras is the closure of the $\GL_N$-orbit of the structure constants $\mu_N$ of $K^N$ \cite[Def.~2.3]{BL16}, the closure of the image of $g\mapsto g\cdot\mu_N$, $(g\cdot\mu)(x,y)=g\,\mu(g^{-1}x,g^{-1}y)$, which an admissible division circuit computes. Apply Lemma~\ref{lem:barrier} as in Theorem~\ref{thm:barrier-concise}.
\end{proof}

\subsection{Polynomially many equations, rank methods and certificates}\label{D:ssec:poly}

The barrier lemma needs that the separating equations vanish on all of $V_n$, and it bounds each equation separately. When the number of equations is also bounded, vanishing on $V_n$ is no longer needed, and the hypothesis $\coNP\not\subseteq\MA$ can be replaced by $\NP\not\subseteq\Ppoly$.

\begin{theorem}[no small set of equations or rank tests]\label{thm:no-small-equations}
Let $K$ be algebraically closed, $x\mapsto\tau_x$ the reduction of Theorem~\ref{thm:main-hard}, and $\cK_n$ the set of its outputs of size $n$. Let $\cX_n$ be $V_n$, or the border cactus locus $\kappa_n$, the Zariski closure of the union of the linear spans of finite subschemes of length at most $n$ of the Segre variety (as in Section~\ref{sec:hardness}); the no-instances have border cactus rank greater than $n$ by Theorem~\ref{thm:main-hard}.
\begin{enumerate}
\setcounter{enumi}{-1}
\item If membership of $T_{\tau_x}$ in $\cX_n$ could be refuted, for all but finitely many $x\notin L$, by certificates of polynomial length checkable in polynomial time (and never for $x\in L$), then $\NP=\coNP$.
\item If for every $n$ there are circuits $f_{n,1},\dots,f_{n,m}$ with $m$ and all sizes bounded by a polynomial in $n$ such that $\{f_{n,i}=0\ \forall i\}\cap\cK_n=\cX_n\cap\cK_n$, then $\NP\subseteq\Ppoly$, and hence the polynomial hierarchy collapses to $\Sigma_2^p$ \cite{KL80}. The $f_{n,i}$ need not vanish on $\cX_n$.
\item If moreover the $f_{n,i}$ are produced from $1^n$ in polynomial time, then $\NP\subseteq\coRP$ when $\FF=\QQ$, and $\mathrm P=\NP$ when $\FF=\FF_p$.
\item The conclusions of 1 and 2 hold, with $\mathrm P=\NP$ in every characteristic in 2, if the equations are replaced by rank conditions $\rk\,M_{n,i}(T)\le\rho_{n,i}$, where the $M_{n,i}$ are matrices of polynomial size whose entries are affine-linear forms in the coordinates of $T$ with integer coefficients of polynomial bit length.
\end{enumerate}
\end{theorem}

\begin{proof}
For $\cX_n=\kappa_n$ note that $V_n\subseteq\kappa_n$ and that no no-instance lies in $\kappa_n$, so $\kappa_n\cap\cK_n=V_n\cap\cK_n$ and both choices define the same subset of $\cK_n$. Statement 0 is immediate: the certificates would put the complement of the NP-complete $L$ in NP, up to finitely many exceptions.
1. Let $n(x)\le p(|x|)$. For inputs of length $\ell$ take as advice the circuits $f_{n,i}$ for all $n\le p(\ell)$, of polynomial total size. To decide $x\in L$, compute $T=T_{\tau_x}$ and test $f_{n,i}(T)=0$ for all $i$ with the value test of Lemma~\ref{D:lem:pit}. If $x\in L$, all values vanish and the answer is always correct; if $x\notin L$, some value is nonzero and is detected with probability at least $5/6$. So $L$, and with it $\NP$, lies in $\coRP/\mathrm{poly}\subseteq\mathrm{BPP}/\mathrm{poly}=\Ppoly$, the last equality by Adleman's amplification argument \cite{Adl78}.
2. Without advice the same algorithm puts $L$ in $\coRP$; in characteristic $p$ the evaluation is exact and deterministic.
3. A rank over $K$ of a matrix with entries in $\FF$ equals its rank over $\FF$, and is computed in deterministic polynomial time by Gaussian elimination, over $\QQ$ in the bit model because all intermediate entries are quotients of minors of the input. The entries of $M_{n,i}(T)$ are integers of polynomial bit length, so no randomness is needed.
\end{proof}

\begin{corollary}[the $111$-equations cannot be completed]\label{D:cor:111}
Over $\CC$, unless $\NP\subseteq\Ppoly$, there is no family of polynomially many equations of polynomial circuit size which together with the $A$-Strassen, $A$-End-closed and $111$-equations cuts out minimal border rank on concise $1_A$-generic $111$-abundant tensors in $\CC^n\otimes\CC^n\otimes\CC^n$ for all $n$. Unless $\coNP\subseteq\MA$, there is not even a family of equations of $V_n$, in any number, each of polynomial circuit size, that does so.
\end{corollary}

\begin{proof}
All outputs of the reduction are concise, $1_A$-generic and $111$-abundant, and the classical equations vanish on them identically (Lemma~\ref{A:lem:Ttau} and \cite[Props.~1.2, 3.2]{JLP23}). So adding them changes nothing on $\cK_n$, and Theorem~\ref{thm:no-small-equations}(1), respectively Theorem~\ref{thm:barrier-concise}, applies.
\end{proof}

By Jelisiejew, Landsberg and Pal \cite[Thm.~1.4]{JLP23}, for $n\le6$ the zero set of Strassen's and the End-closed equations is exactly the minimal border rank locus on concise $1_*$-generic tensors (only the $A$-versions being needed on $1_A$-generic ones), and this fails for $n=7$ \cite[\S1, after Thms.~1.4 and~1.6, and Example~5.9]{JLP23}. The corollary says that the failure cannot be repaired in a uniform way.

\paragraph{Rank methods.} A \emph{rank method} in the sense of Efremenko, Garg, Oliveira and Wigderson \cite{EGOW17} is a linear map $\mathcal L$ from tensors to matrices; it certifies $\bR(T)>q$ when $\rk\mathcal L(T)>q\cdot\max\{\rk\mathcal L(u\otimes v\otimes w)\}$. The Koszul--Young flattenings with a fixed parameter $p$ (see \cite[\S1.4.3]{JLP23}) are rank methods given by matrices of size polynomial in $n$ with entries linear in $T$ and coefficients $0,\pm1$. By Theorem~\ref{thm:no-small-equations}(3), no collection of rank methods of total polynomial size decides minimal border rank on $\cK_n$ unless $\NP\subseteq\Ppoly$, and no uniformly constructible one does unless $\mathrm P=\NP$.

\begin{proposition}[the known barriers do not apply on this class]\label{D:prop:known}
(a) Equations obtained from vector bundles by the construction of Landsberg and Ottaviani \cite{LO13} vanish on cactus varieties by Ga\l\k{a}zka's theorem \cite[Thm.~4]{Gal16}. The no-instances of Theorem~\ref{thm:main-hard} have border cactus rank greater than $n$, so this does not prevent such equations from separating them. (b) Efremenko, Garg, Oliveira and Wigderson prove that a rank method cannot certify more than $8n$ for any tensor in $K^n\otimes K^n\otimes K^n$ \cite[Thm.~4.4 with $d=3$]{EGOW17}: $\rk\mathcal L(T)\le 2^3\,n\cdot\max\rk\mathcal L(\text{rank one})$. Here only the bound $n+1$ is to be certified.
\end{proposition}

Both statements are immediate from the cited theorems (statements and, for \cite[Thm.~4.4]{EGOW17}, proof read). On the square-zero class the only reason we know why rank methods and small equations fail is therefore complexity-theoretic. The border cactus locus is covered by Theorem~\ref{thm:no-small-equations} but not by Lemma~\ref{lem:barrier}: we know no polynomial-size dense parametrization of $\kappa_n$, and so no way to verify in randomized polynomial time that a circuit vanishes on it.

\subsection{An unconditional degree bound}\label{D:ssec:degree}

The barrier above is conditional and says nothing about degree. Here we give an explicit concise $111$-abundant tensor whose separating equations all have exponential degree. It is a one-parameter family $P(t)$, affine-linear in $t$ and changing a single coordinate, such that $P(t)\in V_n$ exactly at the $2^k$-th roots of unity and $P(0)\notin V_n$.

\paragraph{A space with two rank-one points or none.} Fix $k\ge4$. Index the coordinates of $K^{k+3}$ by $0,1,\dots,k,z,\ast$, and for $t\in K$ let $W_0(t)$ be the space of symmetric matrices $M$ with $M_{\ast u}=M_{u\ast}=0$ for $u\ne\ast$ and
\begin{equation}\label{D:eq:diag}
M_{ii}=M_{0,i+1}\ (1\le i<k),\quad M_{kk}=M_{00},\quad M_{zz}=M_{0z},\quad M_{\ast\ast}=M_{01}+tM_{00}.
\end{equation}
The free coordinates are $M_{00}$ and the $s=\binom{k+2}{2}=(k+1)(k+2)/2$ entries $M_{uv}$, $u<v$, $u,v\in\{0,\dots,k,z\}$. Accordingly $W_0(t)$ has the basis $H(t)$, the matrix with $M_{00}=1$ and all other free entries $0$, which is $E_{00}+E_{kk}+tE_{\ast\ast}$, and the binary matrices $B_{uv}$ with $M_{uv}=1$ and all other free entries $0$. These have pairwise disjoint supports of at most three entries: $B_{0,i+1}$ contains $E_{ii}$ ($1\le i<k$), $B_{0z}$ contains $E_{zz}$, $B_{01}$ contains $E_{\ast\ast}$, and the other $B_{uv}$ are $E_{uv}+E_{vu}$. Order them as $B_1=B_{0z}$, then the $m=\binom{k+1}2\ge10$ matrices $B_{uv}$ with $u,v\le k$ as $B_2,\dots,B_{m+1}$, then $B_{m+1+i}=B_{iz}$ for $1\le i\le k$. Put
\[
C_i=B_i+B_{i+1}+B_{i+3}\qquad(1\le i\le s),
\]
omitting out-of-range terms. The $C_i$ are binary with at most nine ones and form a unitriangular change of basis of $\spn(B_i)$.

\begin{lemma}\label{D:lem:twopoints}
(a) A nonzero element of $W_0(t)$ has rank one if and only if it is a multiple of $xx^{\mathsf T}$ with $x_0=1$, $x_\ast=0$, $x_1=-t$, $x_{i+1}=x_i^2$ $(1\le i<k)$, $x_k^2=1$ and $x_z^2=x_z$. In particular $W_0(t)$ has no rank-one element unless $t^{2^k}=1$.
(b) Let $\zeta^{2^k}=1$ in $K=\CC$ and let $S_0,S_1$ be the two rank-one elements $xx^{\mathsf T}$ of (a) with $x_z=0,1$. Then $S_1-S_0=\sum_{i=1}^sc_iC_i$ with every $c_i\ne0$.
\end{lemma}

\begin{proof}
(a) A symmetric rank-one matrix $uv^{\mathsf T}$ has $v\parallel u$, so it is $c\,xx^{\mathsf T}$, in every characteristic. If $x_0=0$, the constraints give $x_i^2=0$ for $1\le i\le k$ (for $i=k$ from $x_k^2=x_0^2$), $x_z^2=0$ and $x_\ast^2=0$, so $x=0$. Normalize $x_0=1$. The vanishing of $M_{\ast0}=x_\ast$ gives $x_\ast=0$, and then \eqref{D:eq:diag} reads $0=x_1+t$, $x_i^2=x_{i+1}$, $x_k^2=1$, $x_z^2=x_z$. Conversely such $x$ satisfy all constraints. Then $x_k=(-t)^{2^{k-1}}=t^{2^{k-1}}$, so $x_k^2=1$ forces $t^{2^k}=1$.

(b) The matrices $S_0,S_1$ differ exactly in the entries $(0,z)$, $(z,z)$ (both by $1$) and $(i,z)$ for $1\le i\le k$ (by $x_i$, with $|x_i|=|\zeta|^{2^{i-1}}=1$). So $S_1-S_0=\sum_jd_jB_j$ with $d_1=1$, $d_j=0$ for $2\le j\le m+1$, and $|d_j|=1$ for $j>m+1$. Writing $\sum_jd_jB_j=\sum_ic_iC_i$ and comparing coefficients of $B_j$ gives $c_j=d_j-c_{j-1}-c_{j-3}$ with $c_j=0$ for $j\le0$. Let $a_j=0$ for $j\le0$, $a_1=1$, $a_j=a_{j-1}+a_{j-3}$ for $j\ge2$. The sequence $(e_h)=((-1)^{h-1}a_h)$ solves the recursion with input $d=\delta_1$, so by linearity $c_i=\sum_{j\le i}d_je_{i-j+1}$. The $a_j$ are nonnegative and nondecreasing for $j\ge1$, so $a_{j+3}=a_{j+2}+a_j\ge2a_j$ for $j\ge1$; grouping terms in triples from the top gives $\sum_{h=1}^{\mu}a_h\le3a_\mu(1+\tfrac12+\tfrac14+\cdots)=6a_\mu$. Since $d_j\ne0$ only for $j=1$ and $j\ge m+2\ge12$,
\[
|c_i|\ \ge\ a_i-\sum_{j=m+2}^{i}a_{i-j+1}\ \ge\ a_i-\sum_{h=1}^{i-11}a_h .
\]
For $i\le11$ the sum is empty and $|c_i|=a_i\ge1$. For $i\ge12$ it is at most $6a_{i-11}\le6a_{i-9}\le\tfrac68a_i$, because $a_i\ge2a_{i-3}\ge4a_{i-6}\ge8a_{i-9}$. So $c_i\ne0$.
\end{proof}

\paragraph{The lift.} We apply the lift lemma, Lemma~\ref{lem:lift}, over $\CC$ to the matrix space $A=W_0(t)$ of side $k+3$ and its subspace $K_0=\spn(C_1,\dots,C_s)$, which does not depend on $t$. Each $C_i$ is a sum of at most nine matrix units, which gives a factorization $C_i=L_iR_i^{\mathsf T}$ with binary $L_i,R_i$ of width $H=9$ (pad with zero columns); so we may take $p_0=19$ and $\ell=5p_0=95$ in Lemma~\ref{B:lem:rows}. The lemma produces $2\ell^2s$ rank-one matrices $B_{i,f}$ of side $N=k+3+3\ell s$, $1\le i\le s$, $f\in\mathcal F$, with binary entries by (L5); they depend only on the factorizations of the $C_i$, hence not on $t$. Put
\[
W(t)=W_0(t)+\spn\{B_{i,f}\}=\spn\bigl(H(t),\ B_{i,f}\ (1\le i\le s,\ f\in\mathcal F)\bigr),
\]
with $W_0(t)$ placed in the original block, the second equality by (L1). By (L2), $\dim W(t)=(s+1)+(2\ell^2-1)s=2\ell^2s+1$ for every $t$. So $H(t)$ and the $B_{i,f}$ form a basis $\tau(t)$ of $W(t)$; put $r=2\ell^2s+1$ and $n=r+1=2\ell^2s+2$. Then $2N=2(k+3)+6\ell s\le n$. Let $P(t)=T_{\tau(t)}$ in minimal format with $a=b=n/2\ge N$, the $N\times N$ matrices being padded by zeros as in \S\ref{A:ssec:squarezero}. Only one entry of $P(t)$ depends on $t$: the $(\ast,\ast)$ entry of the slice $\iota(H(t))$, which equals $t$. Put $P=P(0)$. It is binary; its slices are $\mathrm{Id}_n$, the rank-two matrix $\iota(E_{00}+E_{kk})$ and $n-2$ rank-one matrices.

\begin{theorem}[unconditional degree bound]\label{thm:unconditional-degree}
Let $k\ge4$, $K=\CC$ and $n=9025(k+1)(k+2)+2$, and let $P$ and the coordinate $y$ (the $(\ast,\ast)$ entry of the slice $\iota(H)$) be as above.
\begin{enumerate}
\item $P$ is concise, $1_A$-generic, not binding, satisfies the $A$-Strassen, $A$-End-closed and $111$-equations, and $P\notin V_n$.
\item Every polynomial $f$ vanishing on $V_n$ with $f(P)\ne0$ has degree at least $2^k$ in the variable $y$ alone, hence total degree at least $2^k\ge2^{\sqrt{n-2}/95-2}$. The same holds for every polynomial vanishing on $Z_{n-1,n}$ and not at $\iota(\tau(0))$.
\item The common zero set of the $111$-equations and of all equations of $V_n$ of degree less than $2^k$ contains $P\notin V_n$. So $V_n$ is not cut out, even set-theoretically and even on concise $1_A$-generic $111$-abundant tensors, by equations of degree below $2^{\Omega(\sqrt n)}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Note $n=2\ell^2s+2=9025(k+1)(k+2)+2$, and $(k+2)^2\ge(n-2)/9025$ gives the displayed form of $2^k$.

\emph{$P\notin V_n$.} At $t=0$ the space $W_0(0)$ has no rank-one element (Lemma~\ref{D:lem:twopoints}(a)), so its rank-one scheme is empty. By (L4), the rank-one scheme of $W(0)$ consists of the $2\ell^2s=r-1$ reduced points $[B_{i,f}]$. Restricting to the support (\S\ref{A:ssec:squarezero}) does not change the rank-one scheme, and Lemma~\ref{lem:collision} gives $P=T_{\tau(0)}\notin V_n$.

\emph{Membership at the roots.} Let $\zeta^{2^k}=1$. The elements $S_0,S_1$ of Lemma~\ref{D:lem:twopoints}, placed in the original block, lie in $W_0(\zeta)\subseteq W(\zeta)$. By Lemma~\ref{D:lem:twopoints}(b) and (L1),
\[
S_1-S_0-\sum_{i=1}^s\sum_{f\in\mathcal F}c_iJ_f\,B_{i,f}=0
\]
is a relation among $n=2+2\ell^2s$ rank-one matrices with no zero coefficient. They span $W(\zeta)$: the span contains every $B_{i,f}$, hence every $C_i$, and $S_0$, whose expansion in the basis $H(\zeta),B_j$ has coefficient $x_0^2=1$ on $H(\zeta)$; so it contains $H(\zeta)\oplus0$. As $\dim W(\zeta)=r=n-1$, the relation is unique up to scale, and these $n$ matrices form a circuit. After restricting to the support (\S\ref{A:ssec:squarezero}), Theorem~\ref{thm:criterion} gives $P(\zeta)\in V_n$.

\emph{Degree.} Let $f$ vanish on $V_n$ with $f(P)\ne0$. Since $P(t)=P+t\,E_y$, with $E_y$ the coordinate tensor of $y$, $g(t)=f(P(t))$ is a polynomial of degree at most $\deg_yf$. It vanishes at the $2^k$ distinct roots of $t^{2^k}-1$ and $g(0)=f(P)\ne0$, so $2^k\le\deg g\le\deg_yf$. For $Z_{n-1,n}$ argue in the same way with the tuple $\iota(\tau(t))$, which lies in $Z_{n-1,n}$ exactly when $P(t)\in V_n$ by \eqref{A:eq:Ttau-principal}.

\emph{The remaining properties.} Lemma~\ref{A:lem:Ttau} with $a=b\ge N\ge2$, and \cite[Props.~1.2, 3.2]{JLP23} for the $111$-equations. Part 3 follows from part 2, because the $111$-equations vanish at $P$.
\end{proof}

The bound is along the explicit sequence $n=9025(k+1)(k+2)+2$, $k\ge4$, of the theorem, and conciseness prevents padding to other $n$. For $n=7$ the $111$-equations already fail to characterize minimal border rank \cite{JLP23}; the theorem says that equations of all degrees below $2^{\Omega(\sqrt n)}$ do not repair this on tensors of the same kind.

\paragraph{Obstructions in geometric complexity theory.} Let $G=\GL_n^3$ act on $S=\CC[\CC^n\otimes\CC^n\otimes\CC^n]$. For $G$-stable closed cones $\cY,\cX$ with $\cY\not\subseteq\cX$, a \emph{multiplicity obstruction} of degree $d$ is an irreducible $G$-module $\lambda$ whose multiplicity in $\CC[\cY]_d$ exceeds its multiplicity in $\CC[\cX]_d$; it is an \emph{occurrence obstruction} if the latter multiplicity is $0$. Either kind proves $\cY\not\subseteq\cX$.

\begin{theorem}\label{D:thm:gct}
With $P$ as in Theorem~\ref{thm:unconditional-degree}, let $\cX=V_n$ and $\cY=\overline{G\cdot P}$. Then $\cY\not\subseteq\cX$, and there is no multiplicity obstruction, hence no occurrence obstruction, of degree $d<2^k$. The same holds for $Z_{n-1,n}$ and the closure of the $\GL_n$-conjugation orbit of $\iota(\tau(0))$.
\end{theorem}

\begin{proof}
Let $d<2^k$ and $f\in I(\cX)_d$. If $f\notin I(\cY)$, then $f(gP)\ne0$ for some $g\in G$, because $G\cdot P$ is dense in $\cY$. As $\cX$ is $G$-stable, $f\circ g$ is an equation of $\cX$ of degree $d$ separating $P$, contradicting Theorem~\ref{thm:unconditional-degree}(2). Hence $I(\cX)_d\subseteq I(\cY)_d$, and $\CC[\cY]_d=S_d/I(\cY)_d$ is a $G$-equivariant quotient of $\CC[\cX]_d=S_d/I(\cX)_d$. By complete reducibility of rational $G$-modules, no multiplicity increases. The commuting version is identical, $Z_{n-1,n}$ being stable under simultaneous conjugation.
\end{proof}

So the unit tensor orbit closure, compared with a concise target and without any padding, needs obstructions of degree $2^{\Omega(\sqrt n)}$. On the concise square-zero class, neither the computational hardness of membership (Theorem~\ref{thm:main-hard}) nor the high degree of obstructions comes from padding. We draw no conclusion for determinant versus permanent.

\subsection{Certificates and smoothability}\label{D:ssec:cert}

A natural way to prove non-principality or non-smoothability is to compute a local invariant: a tangent space, the rank of a flattening, a fixed polynomial invariant. The next theorem says that no such invariant that is computable in polynomial time can be the whole soundness argument for an NP-hard family.

\begin{theorem}[certificate barrier]\label{thm:certificate-barrier}
Let $\Pi$ be a decision problem with yes-set $\Pi^+$, let $x\mapsto y_x$ be a deterministic polynomial-time reduction from an NP-hard language $L$ to $\Pi$, and let $c$ be a polynomial-time predicate that is sound, i.e.\ $c(y)\Rightarrow y\notin\Pi^+$. If $\mathrm P\ne\NP$, then $c(y_x)$ fails for infinitely many $x\notin L$. If $c$ is only an NP-predicate, the same holds if $\NP\ne\coNP$. In particular, assuming $\mathrm P\ne\NP$:
\begin{enumerate}
\item (principal component) For the reduction of Theorem~\ref{thm:main-hard}, infinitely many non-principal tuples $\iota(\tau_x)$ have a tangent space to the commuting scheme
\[
\{(Y_k):\ [\iota(\tau_{x,k}),Y_l]+[Y_k,\iota(\tau_{x,l})]=0\ \ \forall k<l\}
\]
of dimension at least $\dim Z_{r,n}=n^2+(r-1)n$, a bound that every principal tuple satisfies; and every uniformly constructible sound rank test as in Theorem~\ref{thm:no-small-equations}(3) fails on infinitely many no-instances.
\item (Quot and nested Hilbert schemes) The same holds for the reductions of Theorems~\ref{thm:quot} and~\ref{thm:nested} and every sound polynomial-time test for non-membership in the principal (smoothable) component.
\item (smoothability) If smoothability of algebras, equivalently minimal border rank of concise binding tensors (Theorem~\ref{thm:binding-equiv}), is NP-hard under a deterministic polynomial-time reduction, then every sound polynomial-time non-smoothability test fails on infinitely many no-instances of that reduction. This applies to the tangency flattening test $\rk\operatorname{tg}(\mu_A)>N(N-1)(N-2)$, equivalently to the tangent space test $\dim T_{[S\to A]}\Hilb_N(S)<DN$ for a presentation $S=\CC[x_1,\dots,x_D]\to A$ \cite[Thm.~3.6 and Cor.~4.8]{DJO+26}.
\end{enumerate}
\end{theorem}

\begin{proof}
For $x\in L$, $y_x\in\Pi^+$, so $c(y_x)$ is false by soundness. If $c(y_x)$ held for all but finitely many $x\notin L$, then $x\in L\iff\neg c(y_x)$ up to finitely many exceptions, a polynomial-time algorithm for $L$; with an NP-predicate, the complement of $L$ would lie in NP. It remains to check soundness and polynomial-time computability in 1 and 3.

1. The commuting scheme $C_{r,n}\subseteq\End(\CC^n)^r$ is defined by the entries of the commutators, and its Zariski tangent space at $X$ is the displayed kernel, a linear algebra computation over $\QQ$. The map $\GL_n\times(\CC^n)^r\to Z_{r,n}$, $(g,D)\mapsto(gD_kg^{-1})$, is dominant, and over a tuple $D$ whose first entry has distinct eigenvalues the fibre is $\{(gh,h^{-1}Dh): h\text{ monomial}\}$, of dimension $n$; so $\dim Z_{r,n}=n^2+rn-n$. If $X\in Z_{r,n}\subseteq C_{r,n}$, then $\dim T_XC_{r,n}\ge\dim T_XZ_{r,n}\ge\dim Z_{r,n}$, because $Z_{r,n}$ is irreducible. So ``$\dim T_X<n^2+(r-1)n$'' is a sound polynomial-time test. A rank test as in Theorem~\ref{thm:no-small-equations}(3) is polynomial-time, and sound by assumption.

3. The tangency flattening $\operatorname{tg}(T)=\operatorname{tg}(T,T)$ of \cite[Def.~3.5]{DJO+26} is obtained from $\mathrm{id}_A\otimes T\otimes T$ by a contraction and a flattening; it is a matrix of size polynomial in $N$ whose entries are quadratic in $T$, and it is computed in polynomial time from the structure constants. By \cite[Thm.~3.6]{DJO+26} (a result of Dole\v{z}\'alek and Micha\l{}ek), $\rk\operatorname{tg}(T)>N(N-1)(N-2)$ implies $\bR(T)>N$, so the test is sound for $T=\mu_A$, because a smoothable algebra has $\bR(\mu_A)=N$ \cite[Cor.~3.3]{BL16}. The equivalence with the tangent space test is \cite[Cor.~4.8]{DJO+26}.
\end{proof}

The theorem shows that a soundness proof for any encoding of smoothability, for instance the idealization route of Section~\ref{sec:hilbert}, must be global on infinitely many no-instances: non-smoothability there has to follow from the nonexistence of solutions of the source problem, as in the proof of Lemma~\ref{lem:collision}, and not from a polynomial-time computation at the algebra or at a single pair.

\subsection{What does not follow}\label{D:ssec:not}

\paragraph{Fixed explicit families.} Let $(T_m)$ be a polynomial-time uniform sequence of tensors, for instance matrix multiplication $\langle m,m,m\rangle$ or a padded permanent. Then
\[
\mathrm{BR}(T)=\{1^{\langle m,\rho\rangle}:\ \bR(T_m)\le\rho\}
\]
is a tally language ($\langle\cdot,\cdot\rangle$ a polynomial-time pairing).

\begin{proposition}\label{D:prop:tally}
If a tally language $S$ is NP-hard under deterministic polynomial-time many-one reductions, then $\mathrm P=\NP$.
\end{proposition}

\begin{proof}
This is Berman's theorem; we recall the proof. Let $\mathrm{SAT}\le_m S$ via $g$, with $|g(\varphi)|\le q(|\varphi|)$ for a polynomial $q$. Given a formula $\varphi$ in variables $v_1,\dots,v_N$, keep a list $\mathcal L_i$ of formulas obtained from $\varphi$ by substituting constants for $v_1,\dots,v_i$ and simplifying, so that each has length at most $|\varphi|$; start with $\mathcal L_0=\{\varphi\}$. Form $\mathcal L_{i+1}$ by substituting both values for $v_{i+1}$ in every member of $\mathcal L_i$, discarding every $\psi$ with $g(\psi)\notin1^*$ (such $\psi$ are unsatisfiable), and keeping one $\psi$ for each value of $g(\psi)\in\{1^j:j\le q(|\varphi|)\}$ (formulas with the same image are equisatisfiable). The invariant ``$\varphi$ is satisfiable iff some member of $\mathcal L_i$ is'' is preserved, and $|\mathcal L_i|\le q(|\varphi|)+1$. After $N$ steps the members are variable-free and are evaluated.
\end{proof}

Mahaney extended this to sparse sets \cite{Mah82}. So $\mathrm{BR}(T)$ is not NP-hard unless $\mathrm P=\NP$: hardness of minimal border rank on the square-zero class, or anywhere, transfers no hardness to one explicit sequence, which is the situation of geometric complexity theory (compare \cite[\S2.6]{BIL+19}). Likewise Theorems~\ref{thm:barrier-concise} and~\ref{thm:no-small-equations} concern some unnamed instances, and say nothing about a lower-bound proof for one explicit sequence. The matrix multiplication tensor is not in our class and not of minimal border rank for $m\ge2$: its space $E(T)=\{X\otimes\mathrm{Id}\}$ is not abelian, so it fails the $A$-Strassen equations.

\paragraph{Algebras of minimal border rank and $\omega$.} The hard instances are structure tensors of $n$-dimensional modules over $E=K\oplus N$, $N=\iota(U_0)$, $N^2=0$, $\dim E=n$, and they are not binding (Lemma~\ref{A:lem:Ttau}(3)). Bl\"aser and Lysikov identify binding tensors of minimal border rank with smoothable algebras \cite[Cor.~3.6]{BL16}. The algebra $E\cong K[y_1,\dots,y_r]/(y_1,\dots,y_r)^2$ is itself smoothable in every characteristic: the ideals $I_t=(y_iy_j\ (i\ne j),\ y_i(y_i-t))$ of the $r+1$ points $0,te_1,\dots,te_r$ all have quotient basis $1,y_1,\dots,y_r$, so they form a flat family with limit $(y)^2$. Hence the hardness lies in the module, not in the algebra, and gives nothing directly about smoothability; this is why Section~\ref{sec:hilbert} needs the idealization and why Corollary~\ref{D:cor:smooth} is only conditional.

For the exponent of matrix multiplication, Wojtala proves that for bounded $n$ one cannot prove $\omega=2$ by restrictions of powers of structure tensors of non-semisimple modules \cite[Thm.~1]{Woj21}. Our yes-instances are of this kind, so for each fixed $n$ they are irreversible, and the hardness concerns growing $n$ only. Jelisiejew, Landsberg and Pal point out that $1_A$-generic non-binding tensors of minimal border rank are new candidate inputs to the laser method, not known to be subject to the barriers for binding tensors \cite[\S1]{JLP23}. Theorem~\ref{thm:main-hard} makes recognizing minimal border rank among them NP-hard. This is a restatement, not a consequence for $\omega$.

\paragraph{Unconditional barriers.} Theorem~\ref{thm:barrier-concise} is conditional, and we know no unconditional version for $V_n$. The only unconditional statement of this section is about degree (Theorem~\ref{thm:unconditional-degree}), and it concerns one explicit sequence of tensors rather than the NP-hard family; whether the no-instances of Theorem~\ref{thm:main-hard} admit separating equations of polynomial degree is open.
\section{Open problems}\label{sec:open}

We list the questions left open, roughly in order of how much their answers would change the picture.

\begin{question}[smoothability]\label{q:smooth}
Is it NP-hard to decide whether a finite commutative algebra, given by rational structure constants, is smoothable? Equivalently, by Theorem~\ref{thm:binding-equiv}, is minimal border rank NP-hard on concise binding tensors?
\end{question}

Theorem~\ref{thm:nested} gives NP-hardness for nested pairs, and Theorems~\ref{thm:S}, \ref{thm:counterexample14} and~\ref{thm:counterexample-collision} show that the idealization $A(\tau)$ alone does not detect principality of $M(\tau)$ in general. Two questions remain. First, are the idealizations of the actual no-instances of Theorem~\ref{thm:main-hard}, which are padded, smoothable? A positive answer would close this route completely. Second, is there an encoding of square-zero modules into single algebras whose soundness can be proved? Theorem~\ref{thm:certificate-barrier} shows that, unless $\mathrm P=\NP$, a soundness proof cannot rest on any polynomial-time certificate of non-smoothability, such as a tangent-space or tangency-flattening computation, and must use the infeasibility of the source system. A polynomial-time construction $C(A,B)$ that is smoothable exactly when $A$ or $B$ is would complement the product, which is smoothable exactly when both factors are (Lemma~\ref{C:lem:products}), and would supply the existential mechanism that a reduction to smoothability needs.

\begin{question}[exact class]\label{q:class}
Is $\cMBR_\CC$ hard for Hilbert's Nullstellensatz, or does it lie in the class of the Nullstellensatz? A sufficient condition for the upper bound: is the approximation degree of concise square-zero tensors of minimal border rank bounded by a polynomial in $n$?
\end{question}

By Section~\ref{sec:class}, $\cMBR_\CC$ lies between dense projective feasibility and $\APS$, and a reduction from $\HN$ cannot be continuous in the coefficients. A polynomial bound on the approximation degree would place $\cMBR_\CC$ in the class of $\HN$ by Theorem~\ref{thm:degree-bounded}. Exact circuits have approximation degree at most two (Proposition~\ref{prop:degree2}), but the yes-instances of Theorem~\ref{thm:proj-feas} are only limits of circuits, and the proof gives no degree bound for them. A related question is whether the yes-set of the degree-bounded problem fails to be closed in some format. That would let $\cMBR_{\CC,h}$ escape the continuity obstruction of Proposition~\ref{prop:continuity}.

\begin{question}[few matrices]\label{q:four}
Is principal-component membership NP-hard for commuting quadruples, or for square-zero quadruples of format $(a,b)$ with $a,b$ growing? Are all square-zero triples principal?
\end{question}

By Theorem~\ref{thm:zerosum} the quadruple question is a four-slice tensor problem, and Proposition~\ref{prop:quadruples} shows that the class is not trivial. Membership depends only on the generated algebra (Lemma~\ref{C:lem:alg-inv}), and the algebra of the hard modules of Corollary~\ref{C:cor:commuting-hard} has embedding dimension $r$, so a reduction to few matrices cannot keep those modules. For triples, Theorem~\ref{thm:pairs-triples} leaves, up to transposition, the formats $a<b<2a$ with $b-a\ge2$. The first undecided format is $(3,5)$ in positive characteristic and $(4,7)$ in characteristic zero (Remark~\ref{C:rem:triples-open}). A positive answer for all triples would be consistent with the irreducibility results for commuting triples of small size \cite{JS21}.

\begin{question}[equations of high degree]\label{q:degree}
Do the no-instances of Theorem~\ref{thm:main-hard} have separating equations of degree polynomial in $n$?
\end{question}

A negative answer would give an unconditional superpolynomial degree bound on an NP-hard family, strengthening Theorem~\ref{thm:unconditional-degree}, which concerns a single sequence of tensors. A positive answer would show that the barrier of Theorem~\ref{thm:barrier-concise} is purely about circuit size.

\begin{question}[small fields and degree one]\label{q:small}
Is $\cMBR_{\FF_2,h}$ NP-hard? For $r\ge2$, can a tensor $T_\tau$ of minimal border rank with $U_0$ a circuit have approximation degree one?
\end{question}

Over $\FF_2$ both gadgets of Section~\ref{sec:hardness} fail: the only vector with all coordinates nonzero is the all-ones vector, and $\FF_2$ contains no primitive cube root of unity. For $r=1$ the tensor $T_\tau$ is the $W$-state, which has approximation degree one.

\begin{question}[the real version]\label{q:real}
What is the complexity of minimal Euclidean border rank over $\RR$ on the concise square-zero class? Is it complete for the existential theory of the reals?
\end{question}

Section~\ref{sec:hardness} shows that the real version is NP-hard. The natural route to $\exists\RR$-hardness passes through feasibility of homogeneous quadrics with a nonzero real solution, and it requires control of the complex zeros of the gadget, which the methods here do not provide.

\end{document}